\documentclass[11pt,a4paper]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,mathtools,amssymb,amsthm}
\usepackage{booktabs,array,xcolor}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\definecolor{ink}{HTML}{172F42}
\definecolor{sea}{HTML}{00675F}
\definecolor{muted}{HTML}{526673}
\usepackage[unicode,colorlinks=true,linkcolor=blue!60!black,citecolor=green!40!black,urlcolor=blue!60!black,
  bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=2,
  pdftitle={Repairing a random assignment after simultaneous failures: cost and disruption},
  pdfauthor={Jack Kenter},
  pdfsubject={Random assignment with simultaneous failures of optimal pairs},
  pdfkeywords={random assignment, recourse, near-optimal matching, sensitivity analysis}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}

\newcommand{\1}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\op}{o_{\Pp}}
\newcommand{\Op}{O_{\Pp}}
\newcommand{\pto}{\xrightarrow{\Pp}}

\newcommand{\iid}{\mathrm{iid}}

\newcommand{\good}{\mathcal U}

\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\allowdisplaybreaks[2]
\title[Repairing a random assignment]{Repairing a random assignment after simultaneous failures: cost and disruption}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\date{21 December 2026. Preprint, not peer-reviewed.}
\begin{document}
\raggedbottom
\begin{abstract}
In the minimum assignment of an $n\times n$ matrix of independent
rate-one exponential costs, forbid $k$ uniformly sampled winning
pairs simultaneously. How many rows change partners in the cheapest
repair, and how much does it cost to change fewer?
Write $p=k/n$, $h=p^{-1/2}$ and $H=\log(e/p)$.
If $k\to\infty$ and $p\to0$, the cheapest repair changes order
$\sqrt{nk}$ rows with high probability. In this regime, allowing a
fixed fraction $\varepsilon>0$ more on the cost \emph{increase}
reduces the minimum count to $(9/(4\pi^2\varepsilon)+o_{\Pp}(1))kH^2$.
For every $1\le k=o(n)$, including a single failure, the least
premium over the cheapest repair under a cap of $\lfloor kL\rfloor$
changes is asymptotic in probability to
\[
                      \frac{3p}{2L}\log^2(h/L)
\]
uniformly on interior windows $H\ll L\ll h$.
At the least premium, almost every changed row was untouched by
the cheapest unconstrained repair. For an allowance of $c$ times
that premium, with $c>1$ fixed, we determine the exponential
growth rate of the number of distinct sets of these new rows.
A fee per change gives asymptotically tight bounds on the minimum
premium under a row cap and the minimum count under a budget.
Choosing the cheapest repair reveals information about unused
entries. We count all sufficiently cheap candidates instead and
control the law of each outside search up to its stopping time.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction and main results}\label{sec:intro}

A minimum-cost assignment can be cheap to repair but expensive to
preserve. If one winning pair fails, a swap may suffice to restore
feasibility. Minimizing cost instead can replace partners along a
long cycle. With several failures even the cycles are chosen jointly:
two repairs that are cheap separately may need the same intermediate
row. We ask how many changes the least expensive repair makes and
how the answer changes when one can spend slightly more.

The relevant budget is a fraction of the \emph{increment} over the
original optimum. For instance, if the original plan cost 100 and
the cheapest legal replacement costs 101, a five percent allowance
permits a total of 101.05. Both optima use the same array.

\subsection{Model and results}
For $n\ge2$ write $[n]=\{1,\ldots,n\}$. Let
$(Y_{ij})_{i,j\in[n]}$ be independent exponential random variables
of mean one. Set $C(\tau)=\sum_i Y_{i,\tau(i)}$ for a permutation
$\tau$, and let $\sigma$ minimize $C$. Given the array, sample a
uniform $k$-subset $F$ of the rows. Equivalently sample the row set
independently of the array. Forbid the cells $(i,\sigma(i))$ for
$i\in F$ simultaneously. A legal repair $\tau$ is a permutation
avoiding all these cells. Write
\[
 D(\tau)=C(\tau)-C(\sigma),\qquad
 R(\tau)=\#\{i:\tau(i)\ne\sigma(i)\}.
\]
A cyclic shift of all winning columns is legal when $n\ge2$. Almost
surely all permutation costs are distinct. Let $D_0,R_0$ denote
the two statistics of the cheapest legal repair, called the
\emph{ordinary repair}. For every legal plan write $E=D-D_0$ and put
\begin{equation}\label{eq:cap}
 \Delta(L)=\min_{R\le\lfloor kL\rfloor} E,\qquad
 r(b)=\min_{E\le b}R,\qquad R_\varepsilon=r(\varepsilon D_0).
\end{equation}
The minima in \eqref{eq:cap} are over legal repairs; an empty
minimum is infinite. The failures count towards $R$. The cap concerns the
whole plan, not each cycle. A budget $b$ in $r(b)$ is an absolute
premium, whereas $\varepsilon$ is a fraction of the realized bill.

Throughout, $1\le k=k(n)=o(n)$ is deterministic. Write
\[
 p=k/n,\quad h=p^{-1/2},\quad H=\log(e/p),\quad
 \widehat R=\frac{R_0}{kh},\qquad \widehat D=\frac{D_0}{p}.
\]
Probability includes the array and sample. High probability means
probability tending to one, not confidence arbitrarily close to
one with constants chosen for that confidence. We write
$a_n\ll b_n$ for $a_n/b_n\to0$, and $\sim$ for convergence of ratios
to one, in probability for random quantities unless specified.
Relative limits require finite positive denominators with high
probability, simultaneously over the stated range. Set undefined
ratios to zero on the exceptional event.

\begin{theorem}[The ordinary scale]\label{thm:ordinary}
$\widehat D,1/\widehat D$ are tight, and $\widehat D\pto\pi^2/6$ if $k\to\infty$.
For each fixed $A\ge0$ and $\eta>0$ there are $0<c<C<\infty$
such that, with limiting lower probability at least $1-\eta$,
\begin{equation}\label{eq:band}
 c\sqrt{nk}\le R\le C\sqrt{nk}
 \quad\text{for every repair with }\ E\le A p^{3/2}.
\end{equation}
When $k\to\infty$, constants depending only on $A$ suffice with high
probability. In particular $\widehat R,1/\widehat R$ are tight for all sparse samples.
\end{theorem}

The assertion covers the optimizer and every repair within the
specified premium. It does not identify a limiting coefficient,
nor does it give fixed high-probability multiples for one failure.

\begin{theorem}[Premium for a shorter repair]\label{thm:interior}
For any deterministic $v,s\to\infty$, on nonempty windows,
\begin{equation}\label{eq:interior}
 \sup_{vH\le L\le h/s}
 \left|\frac{\Delta(L)}{b(L)}-1\right|\pto0,
 \qquad b(L)=\frac{3p}{2L}\log^2(h/L).
\end{equation}
The supremum includes real $L$. In particular the result holds
for $k=1$ and for arbitrarily slow divergence of the endpoint ratios.
\end{theorem}

The coefficient $3/2$ applies to the premium, not the whole bill.
The theorem makes no assertion at fixed multiples of $H$ or $h$.
For example at $L=tH^2$ the premium has the same order as the
ordinary bill, while at $L=\sqrt h$ it is much smaller.

\begin{corollary}[Financial allowances and the count threshold]\label{cor:budget}
For every $1\le k=o(n)$, uniformly for $\varepsilon$ in compact
subintervals of $(0,\infty)$,
\begin{equation}\label{eq:budget}
 \widehat D\,\frac{R_\varepsilon}{kH^2}\pto\frac{3}{8\varepsilon}.
 \qquad
 \text{If also } k\to\infty,\quad
 \frac{R_\varepsilon}{kH^2}\pto\frac{9}{4\pi^2\varepsilon}.
\end{equation}
For every sparse sample $R_\varepsilon/R_0\pto0$. Moreover, for a
deterministic total row cap $M_n\ge0$,
\begin{equation}\label{eq:captight}
       \frac{\Delta(M_n/k)}{D_0}\pto0
       \quad\Longleftrightarrow\quad
       \frac{M_n}{kH^2}\longrightarrow\infty .
\end{equation}
\end{corollary}
\begin{proof}
Uniformly on positive compact intervals of $t$,
$\log(h/(tH^2))=(H-1)/2-2\log H-\log t$, hence
$\Delta(tH^2)/p=3/(8t)+\op(1)$. Localize $\widehat D$ to a positive
compact interval at arbitrary fixed confidence. For fixed
$0<\delta<1$ test $t_\pm=(1\pm\delta)3/(8\varepsilon \widehat D)$.
The smaller cap fails the budget and the larger passes, with an
error tending to zero on the localization event, by uniformity.
There is no independence assumption on $\widehat D$. Use the exact
equivalence $R_\varepsilon\le\lfloor ktH^2\rfloor$ iff
$\Delta(tH^2)\le\varepsilon D_0$. Remove localization and let
$\delta\downarrow0$. The growing-sample constant and comparison
with $R_0$ follow from Theorem~\ref{thm:ordinary} and $H^2/h\to0$.

For \eqref{eq:captight}, if $M_n/(kH^2)\to\infty$, for each fixed $\varepsilon>0$
the tightness of $R_\varepsilon/(kH^2)$ gives
$R_\varepsilon\le M_n$ with high probability. Conversely if
$M_n\le tkH^2$ on a subsequence for fixed $t>0$, then
$\Delta(M_n/k)/p\ge\Delta(tH^2)/p\pto3/(8t)>0$ there.
Tightness of $\widehat D$ rules out a vanishing relative premium.
\end{proof}

\head{Which rows change?}
Let $S_0$ be the rows changed by the ordinary repair and
$X(\tau)=\{i\notin S_0:\tau(i)\ne\sigma(i)\}$ the new rows
used by a legal repair $\tau$.

\begin{theorem}[New rows and the cost of limiting them]\label{thm:geometry}
Uniformly on the windows of Theorem~\ref{thm:interior}, for fixed $0<x\le1$,
\[
 \min\{E(\tau): R(\tau)\le kL,\ |X(\tau)|\le xkL\}\sim b(L)/x .
\]
For fixed $c>1$ let $N_c^{\rm ext}(L)$ count the distinct sets
$X(\tau)$ with $R(\tau)\le kL$ and $E(\tau)\le c\,b(L)$. Then uniformly
on the same windows,
\[
 \frac{\log(1+N_c^{\rm ext}(L))}{k\log(h/L)}\pto 2(\sqrt c-1).
\]
\end{theorem}

Thus almost every row changed by a cheapest capped repair is new.
Limiting new rows to half the cap doubles the leading premium.

\head{Prices and finite budgets.}
At $n=16{,}384$, $k=128$, $h/H=1.93\ldots$ gives no scale separation.
For $\varepsilon=0.05$ the leading count in \eqref{eq:budget}
exceeds $n$ ($19{,}986$). Finite certificates instead bound the mean
saving relative to $R_0$ on 32 instances at $29.99$--$30.31\%$
(rounded outwards; Section~\ref{sec:finite}).

\subsection{Relation to earlier work}
\head{Prices of a failure.}
The mean optimal assignment cost is $\sum_{j\le n}j^{-2}$
\cite{LW,NPS}. Aldous \cite{Aldous} identifies the limiting cost
and winning-edge law and proves asymptotic essential uniqueness.
Each single exclusion costs the Vickrey payment less the edge cost.
For total payment $V$, Chebolu, Frieze, Melsted and Sorkin
\cite[Theorem~4]{CFMS} give $\E V\sim2\E C(\sigma)$, hence
$\E[V-C(\sigma)]/n\sim\pi^2/(6n)$ for one uniform failure.
Janson and Sorkin \cite[Remark~8.4]{JS} distinguish deleting an item
from losing only its cheapest Poisson copy. Neither summing individual
prices nor independently deleting entries models a joint reoptimization
with precisely the chosen bans.

\head{Geometry of near optima.}
Penalizing old edges to find different low-cost solutions goes back
to Aldous and Percus \cite{AP} and Pagnani, Parisi and Rati\'eville
\cite{PPR}. Related numerical studies concern low-energy loops
\cite{HM} and cutting a random selected edge in spatial dimer
models \cite{dimer}. Resampling coordinates and counting well-separated
near optima \cite[\S3.5]{CR} ask different questions from specifying
the lost winners and controlling a sublinear number of changes.

Paper~I \cite{Kenter} considers freely chosen changes with a
\emph{lower} quota. Here the failures are prescribed and we
impose an \emph{upper} quota. Kenter \cite{Kenter} and D'Ambrosio \cite{DA} obtained
the cubic-order bounds and the same leading coefficient (size
limit first) simultaneously and independently. Paper~I gives
a relative equivalent throughout the moving window above the
square-root scale. The cubic coefficient does not enter our
results. Even granting $D_0=\Op(p)$, comparison
with a free lower price of order $(R/n)^3$ would give only
$R_0=\Op(np^{1/3})$, larger than the scale in
\eqref{eq:band} by a factor of order $p^{-1/6}$.

For feasibility, in \cite[Lemma~8.1]{Kenter} remove the failed winners and forbid
the original permutation on newly inserted edges. At deficiency $r$
the augmenting path inserts $O(\log(en/r))$ edges of cost at most
$O(\log(en/r)/n)$ each. Summing the linear and squared logarithms
separately gives $R=O(kH)$ and $D=O(pH^2)$ on one event of high
probability, even for adversarial failures. The same orders follow
independently from the proof of \cite[Lemma~6]{DA}. The expansion
argument has antecedents in \cite[\S3.3]{Wastlund12};
\cite[Lemma~3.2, (21)]{Shkrob} explicitly gives both orders
for completion without a prescribed forbidden matching. That
distinction matters here: unrestricted completion may simply
restore the failed pairs. These comparisons are not inputs to
our proofs. In particular $kH^2$ is not a threshold for feasibility.
It concerns preservation of the \emph{first-order repair cost}.

We adapt the coordinates \cite[\S3]{Kenter}, path contraction
\cite[\S4.2, pp.~13--14]{Kenter} and disjoint paths
\cite[\S5.3]{Kenter} of Paper~I. Compare the parallel rooted
representation, exploration and paths of \cite[\S\S2--3, 5]{DA}.
We give the proofs here. In particular we need a stopped comparison
with joint payment and parent observations, not a fresh tree law
conditional on a repair having won.

\head{Constrained optimization.}
With $\sigma$ fixed, overlap at least $n-\lfloor kL\rfloor$
gives an incremental assignment \cite{SAO}, \cite[\S4]{Fischer}. Lagrangian
bounds are classical \cite{Aggarwal,LV}. Unlike random problems
with independent side costs or colors \cite{FPST,FT,BFP}, our
change indicator depends on the optimum of the same matrix.
Section~\ref{sec:pricing} measures error against the premium or
count, not the total cost. Simultaneous allowable perturbations
are studied in \cite{Michael}; we need an increase large enough
to cancel nearly all the ordinary repair bill.

\clearpage
\subsection{Proof strategy and the coefficient}

\head{Centering.}
Raise the failed winning prices without dislodging the optimum.
Every legal excess falls by the same amount. Section~\ref{sec:shift}
finds the largest safe increase; only $\Op(p^{3/2})$ of the ordinary
bill remains.

\head{Counting.}
A fixed plan moving $m$ rows covers all failures with probability at most
$(m/n)^k$. Count all plans passing a price test, not just the winner.
Lemma~\ref{lem:completion} charges every search observation, even a rejected trial.

\head{Why the reciprocal of $2/3$?}
Alternate free paths and paid jumps. From the biased end of a long
comparison walk, a uniform destination is eligible with probability
$\gamma=2/3+o(1)$ by \eqref{eq:elig}. Allocating $m$ positions
and scaled money $B$ among $j$ jumps suggests weights
$(\gamma m B)^j/(j!)^2$, hence growth like $\exp(2\sqrt{\gamma m B})$.
At $m\le kL$ a translation of width $1/L$ costs $(CL)^k$,
leaving $C^k(L/h)^{2k}$ after coverage. Balancing exponents gives
\[
       \sqrt{\gamma kL B}=k\log(h/L),\qquad
       B/n=\gamma^{-1}(p/L)\log^2(h/L).
\]
Section~\ref{sec:count} sums over all lengths, including short climbs.
For construction, width $1/h$ and $m=O(kh)$ cancel the translation
cost up to $\exp(O(k))$. Section~\ref{sec:build} reconnects the pieces
by growing exits, finding entrances and solving a square assignment.

\head{Proof map.}
Read Sections~\ref{sec:shift}--\ref{sec:build} first with the chart
and Proposition~\ref{prop:center} as inputs.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Chart and centering &
 \ref{app:chart} $\to$ \S\ref{sec:selection};
 \quad \S\ref{sec:selection}, \ref{app:chart}--\ref{app:dynamic} $\to$
 Proposition~\ref{prop:center} \\
Ordinary count &
 \S\S\ref{sec:shift}--\ref{sec:count} $\to$ Theorem~\ref{thm:ordinary}\\
Shorter repairs &
 Exclusion (\S\ref{sec:count}) + construction (\S\ref{sec:build})
 $\to$ Theorem~\ref{thm:interior} $\to$ Corollary~\ref{cor:budget}\\
New rows &
 \ref{app:many} (multiplicity) + \ref{app:exterior} (overlap)
 $\to$ Theorem~\ref{thm:geometry}\\
Prices and switches &
 Theorems~\ref{thm:ordinary}--\ref{thm:interior} $\to$ \S\ref{sec:pricing};
 switching also uses \ref{app:exterior}; computation in \ref{app:computation}\\
\bottomrule
\end{tabular}
\end{center}
\noindent\begin{minipage}{\linewidth}
\small
\noindent\textbf{Notation.}\par\smallskip
\noindent\begin{tabular}{@{}p{.21\linewidth}p{.74\linewidth}@{}}
\toprule
$F,\ k,\ p$ & Failed rows, their number, and $k/n$.\\
$h,\ H,\ u$ & $1/\sqrt p$, $\log(e/p)$ and $\log(h/L)$.\\
$D,\ R;\ D_0,R_0$ & Extra cost and count; subscript zero denotes the ordinary repair.\\
$E,\ \Delta(L),\ b(L)$ & Premium $D-D_0$, its minimum at cap $kL$, and its equivalent.\\
$r(b),R_\varepsilon$ & Least count at premium budget $b$ or $\varepsilon D_0$.\\
$\widehat R,\widehat D$ & $R_0/(kh)$ and $D_0/p$.\\
$P_i,\ G_i$ & Winning price and single-ban increment, multiplied by $n$.\\
$Q_F,\ W$ & Sum of scaled quotes and maximum matched discount.\\
$U,\ o,\ T$ & Ranked potentials, root rank and tree directed to the root.\\
$\kappa_i,\ K,\ \pi$ & Eligible prefix size, comparison kernel and stationary law.\\
$w_i,\ \mu;\ s_i,\ y_i$ & Prefix survival from 1, its mean; $K(i,1)$ and $ns_i$.\\
$S,\ m,\ j$ & Moved set of a candidate, its size and its number of jumps.\\
$S_0,\ X(\tau)$ & Ordinary moved set and rows moved by $\tau$ outside $S_0$.\\
$V(f),E_f,R_f$ & Priced minimum, real premium and count at fee $f$.\\
\midrule
$\mathsf Q,\mathsf T,Z$ & Comparison law, weighted chart measure and density bound (\S\ref{sec:selection}).\\
$r,\ell,b'$ & Walk scale, block length and feeder depth (\S\ref{sec:build}).\\
$J,g,K_*$ & Batch depth, growth factor and truncation (\S\ref{sec:build}).\\
$L_A,w,d$ & Reference cap per failure, $\log(h/L_A)$ and shared runs (\ref{app:exterior}).\\
$\mathsf J,\mathsf P,\mathsf G$ & Jump kernel, step weights and weighted path sum (\ref{app:exterior}).\\
\bottomrule
\end{tabular}

\medskip
\noindent Logarithms are natural. Statements and decisions use raw
prices; scaled prices in proofs are $n$ times as large.
Constants $c,C$ may change; subscripts indicate dependence.
\end{minipage}\par

\section{Centering the repair cost by translation}\label{sec:shift}

Until Section~\ref{sec:pricing} we do probability calculations in
\emph{scaled} units: the price of a repair is $nD$. Align the
winning columns by $X_{ij}=Y_{i,\sigma(j)}$. The original optimum
is now the diagonal. Directed arc $i\to j$, $i\ne j$, has length
$n(X_{ij}-X_{ii})$. All simple cycles have positive length almost
surely. Choose a uniform independent physical root. Take $U_i$
to be minus the shortest distance from $i$ to this root, centered
by subtracting the average. Then
\[
 c_{ij}=n(X_{ij}-X_{ii})+U_i-U_j\ge0 .
\]
Cycle sums do not change. Let $d(i,j)$ be shortest distance for
these reduced costs with $d(i,i)=0$. Let $G_i$ be the minimum
cost of a \emph{nonempty} return through $i$ using off-diagonal
arcs. Deleting loops elsewhere shows that $G_i$ is the extra scaled
cost of forbidding winner $i$ alone. Neither $G_i$ nor a permutation
cost depends on the root. The directed distances can depend on it.

\subsection{Comparison with individual exclusion prices}
Put $Q_F=\sum_{i\in F}G_i$. On two copies of $F$ put weight
$(G_j-d(i,j))_+$ on pair $(i,j)$ when $i\ne j$, zero otherwise.
Let $W$ be the maximum weight of a partial matching: tails must be
distinct and heads must be distinct, but a head may be a tail.
Cutting every moved cycle of a legal repair at its failed labels gives
one piece ending at each $j\in F$. From a different $i$ it costs at
least $d(i,j)$; a return from $j$ costs at least $G_j$. Uncut cycles
have nonnegative cost. Thus
\begin{equation}\label{eq:lowerbill}
                  nD\ge Q_F-W .
\end{equation}

\begin{proposition}[Comparison with separate quotes]\label{prop:center}
For every $\eta>0$ there is a constant $C$ such that the event
\begin{equation}\label{eq:loc}
 \mathcal A_C=\{Q_F\le Ck,\quad W+(nD_0-Q_F)_+\le Ck/h\}
\end{equation}
has limiting lower probability at least $1-\eta$. If $k\to\infty$ a
fixed $C$ suffices with high probability. Moreover $\widehat D$ and $1/\widehat D$
are tight and $\widehat D\pto\pi^2/6$ for $k\to\infty$.
\end{proposition}

Appendices~\ref{app:regions}--\ref{app:dynamic} prove this proposition
independently of Theorems~\ref{thm:ordinary} and~\ref{thm:interior}.
Given the proposition, their proofs in
Sections~\ref{sec:selection}--\ref{sec:build} need only Appendix~\ref{app:chart}.
The estimates have different origins. A directed discount is rare
because a price translation forces its target onto a shortest path.
For fixed constants we control matchings of such discounts rather than
all pairwise discounts. To bound the opposite sign we compare the two
costs while individual prices expire, then pass from lost prices to
lost cells. An $o_{\Pp}(k)$ bound alone would be insufficient.

\subsection{A deterministic assignment on failed labels}
The sum of individual quotes need not be safe. In the raw square
with rows $(1,2),(2,1)$, banning either diagonal costs two and
banning both still costs two. Raising both winning costs by two
would make the swap preferable.

Call a nonnegative vector $(t_i)_{i\in F}$ \emph{safe} if increasing
the corresponding scaled diagonal costs by $t_i$ leaves the diagonal
optimal, allowing equality. Consider the $k$ by $k$ matrix
\[
 M_{ij}=\begin{cases}d(i,j),&i\ne j,\\G_i,&i=j,\end{cases}
 \qquad i,j\in F .
\]
Its diagonal is not zero.
\begin{lemma}[Safe increase]\label{lem:safe}
If $S$ is the minimum assignment value in $M$, then
\[
 Q_F-W\le S=\max_{\text{safe }t}\sum_{i\in F}t_i
              \le \min(Q_F,nD_0).
\]
A maximizing vector can be chosen measurably.
\end{lemma}
\begin{proof}
Relative to the diagonal of $M$ the savings of any assignment are
at most $W$. Safety is equivalent to requiring every physical simple
cycle of length at least two to cover the raises at its failed
vertices. Decompose a closed walk of off-diagonal arcs into simple
cycles and sum: this counts departures with multiplicity.
Expand a minimizing assignment of $M$
into closed walks by concatenating shortest routes, including
nontrivial returns for fixed points. Each failed label contributes
at least one departure. A route passing through another failed label
can only add to the charge, since all raises are nonnegative.
Thus every safe total is at most $S$.
Also $S\le Q_F$ by the diagonal test.

For a minimizing bijection $\gamma$ choose assignment duals
$a_i+b_j\le M_{ij}$, tight on $(i,\gamma(i))$. For an explicit
choice take the lexicographically first minimizer and shortest
labels $b_j$ from a new source with zero arcs to all columns, with
arcs $\gamma(i)\to j$ of length $M_{ij}-M_{i,\gamma(i)}$.
No negative cycle is possible by optimality. Put
$a_i=M_{i,\gamma(i)}-b_{\gamma(i)}$. These are measurable.
Set $T_i=(a_i+b_i)_+$. Cut a physical cycle only at its strictly
positive raises. One cut costs at least $G_i\ge T_i$; with several,
each segment $i\to j$ costs at least $a_i+b_j$. Summing proves safety.
The total is at least $\sum_i(a_i+b_i)=S$, hence equals $S$.
Every legal repair covers all the increases, so $S\le nD_0$.
\end{proof}

\begin{example}[A shared intermediate row]\label{ex:shared}
In scaled units let the physical price array and failed set be
\[
 nX=\begin{pmatrix}0&m&1\\m&0&1\\1&1&0\end{pmatrix},
 \qquad m>2,\qquad F=\{1,2\}.
\]
Each failed row can return for two via row three. The two distances
between failed labels sum to four as well, so the auxiliary
assignment has value four. A legal repair costs at least
$\min(2m,m+2)=m+2$, attained by a three-cycle. The third row cannot
serve twice. Thus the auxiliary assignment computes the safe increase,
not a collection of compatible routes.
\end{example}

\subsection{An integral comparison for the shifted array}
Fix $0<\delta\le1$. On $\mathcal A_C$ use the product set
\begin{equation}\label{eq:box}
 t_i\in(T_i-\delta,T_i)\ \ (T_i>\delta),\qquad
 t_i=0\ \ (T_i\le\delta).
\end{equation}
Every such translation preserves the old optimizer strictly: cycles
meeting a positive actual raise have strict slack, and the others
are unchanged. Legal permutations use none of the translated
coordinates. Their raw totals are unchanged and their scaled
\emph{excesses} all fall by $\sum_i t_i$. In particular the ordinary
repair and all premium differences are unchanged, and its image
excess satisfies
\begin{equation}\label{eq:imagebill}
 nD'_0=nD_0-\sum_i t_i\le Ck/h+k\delta .
\end{equation}

\begin{lemma}[Translation bound]\label{lem:translate}
Let $\mathcal B$ be any event of the original array, sample and old
auxiliary root. Suppose that on $\mathcal B\cap\mathcal A_C$ every
translation in \eqref{eq:box} implies a physical test $\mathcal I$
on the image array and the same sampled rows. Then
\begin{equation}\label{eq:translate}
 \Pp(\mathcal B\cap\mathcal A_C)
       \le (C'/\delta)^k\,\Pp_{\iid}(\mathcal I),
\end{equation}
where $C'$ depends on $C$ only. On the right the array is a new
independent exponential square and the sample is independent of it.
\end{lemma}
\begin{proof}
At each coordinate use the measure $\delta_0+dt/\delta$ on
$[0,\infty)$, with $\delta_0$ unit mass at zero and Lebesgue part
on $(0,\infty)$. The box has product mass one, even if some
coordinates are zero. It lies in $\sum_i t_i\le Ck$, of product
mass at most $e^{Ck}(1+1/\delta)^k$ by integrating $e^{-\sum_i t_i}$.
Insert the box integral and use Tonelli. Index $t$ by physical rows,
not by ranks, which may change. For \emph{fixed} $F$, old root and
$t$, translate on each winning chamber by adding $t_i/n$ to
$(i,\sigma(i))$. The Jacobian is one and the ratio of old to new densities is
$\exp(\sum_i t_i/n)\le e^{Ck/n}$. The images of different chambers
are disjoint since the image winner still identifies the chamber.
Discard all inverse restrictions after extracting the density bound.
Integrate out the old root, then the sample and simplex. This gives
\eqref{eq:translate}.
\end{proof}

This is not a statement about the conditional law of a shifted
matrix. The new independent root used below is drawn only in the
experiment on the right of \eqref{eq:translate}. The price of the
comparison, $(C'/\delta)^k$, would be prohibitive without the
probability that a candidate covers every sampled row.

\section{A weighted comparison for adaptive explorations}\label{sec:selection}

Knowing which repair won also tells us something about unused
cells: no legal swap using them could have lowered the bill. Resampling
those prices as if we had not looked at the winner can therefore
bias a proposed improvement. We take a first moment over \emph{all} plans
that pass a coarse test, including plans which are not optimal.
For one fixed plan we charge its internal jumps and test the outside
routes. The outside test still involves a dependent random tree.
We give the comparison for its entire stopped history.

\subsection{The rooted tree and the independent comparison walk}
Work on the right of \eqref{eq:translate}. Appendix~\ref{app:chart}
derives the following law. Choose a fresh independent uniform
physical root and rank rows and aligned columns together by
decreasing $U$. The root \emph{rank} $o$ need not be uniform.
Given $U$, draw independent scaled payments $P_i$ by
\eqref{a:payments}. Row $i$ has eligible prefix
$[\kappa_i]=\{v:U_v>U_i-P_i\}$, with $\kappa_i\ge i$.
In the actual chart the joint mass of a tree $T$ directed to $o$
and its root, given these data, is
\begin{equation}\label{eq:joint}
             \frac{n}{\kappa_o}
             \prod_{i\ne o}\frac{\1_{\{T(i)\le\kappa_i\}}}{\kappa_i}.
\end{equation}
The tree edges are free. Every other off-diagonal arc has reduced
cost $\xi_{iv}+[U_i-U_v-P_i]_+$, with independent exponentials
$\xi_{iv}$ of mean $n$ given the structure. We may sample these
residuals on \emph{all} ordered pairs independently of the structure,
ignoring dummy values on the tree and diagonal.

In the comparison experiment a row packet consists of a payment
and a uniform parent in the resulting prefix. Packets are independent
given $U$. A fresh walk uses a new packet even on a revisit. Write
\[
 w_v=\Pp(\kappa_1\ge v\mid U),\qquad
 K(i,v)=\E[\1_{\{v\le\kappa_i\}}/\kappa_i\mid U],\qquad
 s_i=K(i,1),\qquad \mu=n^{-1}\sum_v w_v .
\]
By \eqref{a:kernel},
\begin{equation}\label{eq:walk}
 \frac{w_v}{n}\le K(i,v)\le\min(s_i,s_v),\quad
 s_i\ge1/n,\quad
 \pi_i=\frac{w_i}{n\mu},\quad \pi_i K(i,v)=\pi_v K(v,i).
\end{equation}
The common part $\mu\pi$ of the rows contracts total variation
by $1-\mu$ per step. Write $\good$ for the spacing event in
\eqref{a:good}, with a small fixed tolerance to be specified. In
particular $\mu\ge1/3$ there for large $n$.

\subsection{From physical permutations to paths}
An existence test will ask for a legal permutation with specified
size and cost properties. It can also require that \emph{no}
competitor of a specified cost and size exists. These properties
are physical: they do not refer to the new root. On the event
choose one witness measurably, for instance the lexicographically
first, \emph{before} choosing the new root. If $S$ is its moved set
and $m=|S|$, insert the weight
\begin{equation}\label{eq:root}
                 \frac nm\1_{\{o\in S\}} .
\end{equation}
Its conditional mean over the physical root is one. On $\good^c$
bound it by $n/k=h^2$ and drop the event. This costs at most
$Ch^2 e^{-cn/h}$ \emph{once per test}, by \eqref{a:good}.
For both widths below, $1/\delta\le h$, this remains negligible
after \eqref{eq:translate}, even for $O(H)$ tests:
$k\log(C'h)=o(n/h)$. On $\good$ replace the weighted indicator
of this witness by the sum over all qualifying permutations. From
now on we impose no selection rule and in particular no minimality
condition on the permutation being explored.

Each moved cycle must contain an off-tree jump. Removing the $j\ge1$
jump edges leaves $j$ vertex-disjoint directed tree paths, called
climbs, of positive vertex lengths totaling $m$. A bijection wires the
$j$ ends to the $j$ starts by jumps. A physical permutation on a given tree
has exactly $j!$ orders of its climbs. We sum over all orders with
weight $1/j!$; this cancels the number of wirings in a uniform
bound. If the test requires absence of a competitor, a construction
must fail for \emph{every} order and every choice of its auxiliary
randomness. Thus we can still average over orders, even if our
algorithm treats them differently. For example, suppose the moved
set forms a single cycle with the two jumps shown here:
\[
 \underbrace{4\to1}_{\text{first climb}}
 \xrightarrow{\text{jump}}
 \underbrace{5\to3\to2}_{\text{second climb}}
 \xrightarrow{\text{jump}}4 .
\]
Only $1$ and $2$ can have positive root weight:
each other moved row already has a prescribed parent.

Fix the lengths, wiring and $k$ marked positions for the failures.
Generate the starts uniformly and independently, with a factor
$n^j$ for summing their labels, and take comparison steps within
climbs. First require distinct labels and genuine off-tree,
off-diagonal jumps. Given structure their distinct residuals have
joint density at most $n^{-j}$, so a scaled cost cap $B$ costs at
most $(B/n)^j/j!$ by simplex volume. This extraction is valid
\emph{before} relaxing jump restrictions and only when the further
test needs no residuals of these internal cells. One may now drop
the restrictions for an upper bound. A different, weighted
extraction will be used in Section~\ref{sec:count}.

The sample remains uniform conditional on the chart. Its weight
summed over positional choices is
$\binom mk/\binom nk\le(m/n)^k$. A condition such as one mark in
each cycle can be imposed on positions alone. Thus the elementary
factor at $(m,j)$, before tree completion and any further test, is
\begin{equation}\label{eq:code}
          (m/n)^k\binom{m-1}{j-1}\frac{B^j}{j!}.
\end{equation}
The binomial counts positive compositions. We use uniform bounds
on additional expectations for each choice in this average, or
sum those expectations explicitly over lengths.

\subsection{The cost of completing an adaptive history}
\head{Admissible observations.}
Fix a positional code. Let $\mathcal O_0$ be generated by $U$,
the starts, the marked positions and the packets seen while
following the climbs. On a distinct code freeze the resulting
set $S$ of labels. No packet is read at a climb end.
For $t\ge0$ the decision to stop, or the next operation and its
arguments, must be $\mathcal O_t$-measurable. Append the result to
obtain $\mathcal O_{t+1}$. The allowed operations are:
\begin{itemize}
\item reveal a fresh auxiliary random variable, or inspect outside
clock data on cells not in $S\times S$, without testing whether a
clock is a dummy;
\item at a previously unqueried $i\notin S$, reveal the pair
$(P_i,\text{parent of }i)$ as one packet.
\end{itemize}
Here outside clocks include independent dummy clocks, so their
underlying random tape is independent of the chart. Keep all
observations, including failed searches, rejected proposals and
unexpanded reservations. Stop at a bounded stopping time (the bound
may depend on $n$). A reservation may be expanded later, once.
The rule sees neither the root nor unqueried tree arrows, future
payments or any optimality test. In the weighted chart the root
lies in $S$, so every outside query has a parent.

\begin{lemma}[Stopped completion]\label{lem:completion}
Fix positive lengths, wiring and marked positions. Let $\mathsf Q$
be the law of uniform starts, fresh comparison packets, outside
clocks and auxiliary randomness, given $U$. Write $\mathsf T$ for the finite
measure obtained from the true chart as follows: average uniformly
over the same starting labels, follow tree arrows within climbs,
retain only codes with all $m$ labels distinct and every prescribed
arrow present, and weight by \eqref{eq:root}. Apply the same query
rule under both measures. Integrate out the actual root and all
unobserved data.
The mark probability and the cost of the internal clocks are
accounted for separately.

Let $V$ be the union of the code labels and all discoveries, including
rejected draws, reservations and \emph{both} ends of queried arrows.
Let $\mathcal E$ be the set of climb ends and $\mathcal P_a$ the
climb ending at $a$. Write $y_i=ns_i$ and $y_*=\max_{a\in\mathcal E}y_a$.
On the stopped history $\mathsf T$ is absolutely continuous with
respect to $\mathsf Q$, with
\begin{equation}\label{eq:Z}
 \frac{d\mathsf T}{d\mathsf Q}\le
 Z:=\frac1{m\mu}\left[
   \sum_{a\in\mathcal E}y_a\sum_{v\in\mathcal P_a}y_v
       +y_*\sum_{v\in V\setminus S}y_v\right].
\end{equation}
Use positions for the climb sums on a repeated code. The comparison
does not normalize $\mathsf T$ by the chance of successful completion.

For the moment bound suppose, in addition, that the code and at
most $N$ further label draws cover $V$, with $N$ deterministic.
Under $\mathsf Q$ each such draw must have probability at most
$C s_v$ of taking value $v$ given $U$ and the past, before any
filtering. In particular a previously unseen query tail needs such
a draw; expanding an already discovered label does not. Then,
averaging over spacings as well, for each fixed $q>1$,
\begin{equation}\label{eq:Znorm}
 \|\1_{\good}Z\|_q\le C_q(1+(N/m)\log(ej)).
\end{equation}
In particular a history test of probability at most $e^{-x}$ on
good spacings costs at most $C(1+(N/m)\log(ej))e^{-x/2}$ in addition
to \eqref{eq:code}.
\end{lemma}

\begin{proof}
Condition on $U$. Fix the auxiliary tape, so queries and stopping
are deterministic functions of the revealed history. For each
discrete branch $g$ fix the starts, the ordered packet rows $I_g$
and their observed parents $v_i$. Let $D_g$ be the set of payment
values leading to precisely this branch, including the decision
to stop. Write $\nu_i$ for the conditional payment law and
$\kappa_i(t)$ for the prefix size at payment $t$. On a distinct
code the comparison mass on this branch is
\[
 d\mathsf Q_g=n^{-j}\1_{D_g}
      \prod_{i\in I_g}\left[\nu_i(dt_i)
      \frac{\1_{\{v_i\le\kappa_i(t_i)\}}}{\kappa_i(t_i)}\right] .
\]
By
\eqref{eq:joint} the very same product occurs in the chart:
at each decision the same history gives the same action, so
$\1_{D_g}$ tests no unobserved variable. Repeated codes and
exposed directed cycles have true mass zero. Otherwise these
arrows form a forest directed to terminals, including singleton
terminals. Only a climb end can be the moved root.

Contract this forest. For terminals $i,b$ let $C_b$ be the
component terminating at $b$ and set
$\bar K(i,b)=\sum_{v\in C_b}K(i,v)$. Choosing an outgoing arrow at
a nonroot terminal now selects a component; arrows within its
own component cannot be in a completing tree. For putative root
$a\in\mathcal E$, integration of its factor gives $ns_a$.
Draw independent successors with matrix $\bar K$ on the terminals.
Write $\tau_a$ for the probability that all other terminals reach
$a$, ignoring its own arrow. This is the remaining completion weight.
We claim
\begin{equation}\label{eq:regeneration}
 \mu\sum_b\tau_b\le1,\qquad
 \tau_a=\sum_b\tau_b\bar K(b,a)\le\mu^{-1}\sum_{v\in C_a}s_v .
\end{equation}
For the equality, $\tau_a$ is the probability that the full map has
just one cycle and it contains $a$. Partition by the predecessor $b$
of $a$ on that cycle, allowing $b=a$.

For the first bound every row dominates the common mass
$d_b=\sum_{v\in C_b}w_v/n$, of total $\mu$. Independently at each
terminal use $d/\mu$ with probability $\mu$, otherwise the residual
law. Let $\mathcal R$ be the set using the common law. As $a$'s own arrow is
irrelevant to reaching it, $\mu\sum_a\tau_a$ is the expected number
of $a\in\mathcal R$ reached by all others. Condition on $\mathcal R$ and all arrows
outside it. If $\mathcal R$ is empty or there is a cycle outside $\mathcal R$, the
number is zero. Otherwise follow each arrow from $\mathcal R$ until it next
hits $\mathcal R$. The resulting successors on $\mathcal R$ are independent with the
same distribution $\pi^*$. The expected number of possible roots is
then one: in the map-to-marked-tree bijection of
Appendix~\ref{app:chart}, with all arrows permitted, the targets
of the map are the targets of the tree plus the mark, as multisets.
Thus the map weight is the tree weight times the mark's $\pi^*$-mass.
Summing over marks and trees gives total tree weight one, also for
a singleton. This proves the first bound; use \eqref{eq:walk} for
the last one.

Each $C_a$ for $a\in\mathcal E$ contains exactly its own climb
among code vertices. All other vertices in these disjoint components
are in $V\setminus S$ since their outgoing arrows were queried.
Thus for every such branch the joint-mass identity and bound are
\[
 d\mathsf T_g=d\mathsf Q_g\,\frac nm
          \sum_{a\in\mathcal E}ns_a\,\tau_a \ \le\ Z\,d\mathsf Q_g .
\]
Sum over branches and integrate the common auxiliary tape.
Restricting to the stopped observations preserves the bound since
$Z$ is observable there. We integrated all completions, without
dividing by their probability. In particular an actual tree arrow
need not have conditional law $K$ given the preceding queries.

For the norm, restore the randomness of the auxiliary variables.
Here the past means the information actually revealed, not the
entire sequence of future clocks and proposals. Count labels with
multiplicity and pad unused draws by independent uniform ones.
After dropping distinctness, keep
the score expression with positions in place of sets. Each start
or fresh transition has the stated envelope by \eqref{eq:walk}.
For any such label $v_*$, before opening its packet or filtering
its proposal, the averaged $2q$-moment of $ns_{v_*}$ on $\good$
is bounded by
\[
 C\,\E\left[n^{-1}\sum_v (ns_v)^{2q+1}\right]=O_q(1)
\]
by \eqref{a:moments}. The first sum in \eqref{eq:Z} contains just
$m$ products, each bounded in $L^q$ by H\"older. For the second,
the exponential domination in Appendix~\ref{app:chart} gives
$\E e^{y_{v_*}/2}\le C\,\E[n^{-1}\sum_v y_v e^{y_v/2}]\le C'$.
The union bound over $j$ ends gives
$\Pp(y_*>t)\le\min(1,C'j e^{-t/2})$, hence
$\|y_*\|_{2q}\le C_q\log(ej)$. Apply H\"older to this maximum
and the sum over at most $N$ extra draws. This gives
\eqref{eq:Znorm}; the last assertion is Cauchy--Schwarz.
\end{proof}

In particular, the bound $K(i,v)\le s_v$ is used \emph{before}
seeing the payment at $i$. A parent given a small payment can have
much larger mass than this. Likewise the bound on a proposal is
used at generation, not conditional on retaining the proposal.
These distinctions will matter when finding routes outside a plan.

\begin{remark}[Why query tails count]
Suppose we could name an unseen row for free. Take $m=j=2$ with
two uniform starts wired as a swap. On distinct starts, query rank
one if it is not already present. Only the random parent would be
charged, and it satisfies the envelope. But $1\in V$ and
$Z\ge ns_1/2$ on this event, since every score $y_v\ge1$.
By the uniform order statistics in
Appendix~\ref{app:chart}, $\Pp(\kappa_1\ge v)=\E w_v=(n+1-v)/n$.
Hence $\E[ns_1]=\sum_{v=1}^n1/v$. Excluding bad spacings costs at
most $n\Pp(\good^c)=o(1)$, and distinctness of the two starts is
independent of $U$. Even the first moment of $\1_{\good}Z$ would
therefore be unbounded with just one charged draw.
\end{remark}

\head{The resulting first-moment bound.}
For clarity, suppose absence of a competitor forces a history test
$\mathcal J$ to fail for each valid code. Set the failure indicator
to zero on a repeated \emph{code}: such a code contributes nothing
to the original count. In contrast a rejected draw during a search
from a valid code remains part of its history. For the physical
existence event $\mathcal I$, insert \eqref{eq:root} \emph{before}
splitting on $\good$: the spacings depend on the chosen root. The
root-weighted contribution on $\good$ is bounded by
\begin{equation}\label{eq:sumlaw}
 \sum_{m,j}\left(\frac mn\right)^k
 \binom{m-1}{j-1}\frac{B^j}{j!}
 \sup_{\rm codes}\E_{\mathsf Q,U}
   [\1_{\good}Z\,\1_{\{\mathcal J\ {\rm fails}\}}] .
\end{equation}
The supremum is over the positional specifications at $(m,j)$,
not over realized labels. One may retain the average rather than
the supremum. Indeed on a genuine candidate the implication to
failure holds pointwise; integrate its internal residuals with
the simplex bound, drop the jump restrictions, then use
\eqref{eq:Z}. For several sufficient tests use the sum of their
failure bounds. A test requiring the full tree, rather than a
stopped history, must first be reduced to such a bound or be
estimated conditional on completed structure. We do both in
Section~\ref{sec:build}.

\section{Counting repairs under cost and size constraints}\label{sec:count}

\subsection{The upper bound on ordinary disruption}
Work on $\mathcal A_C$ and apply Lemma~\ref{lem:translate} with
$\delta=1/h$. Every repair with $E\le A p^{3/2}=A p/h$ has image price at
most $B=C_1 k/h$ by \eqref{eq:imagebill}, where $C_1=C+1+A$.
On $\good$ every fresh transition and uniform start contains a
fixed positive fraction of the uniform law on the first
$\lfloor n/2\rfloor$ labels, by \eqref{eq:walk}. Use independent
mixture coins. Except with probability $e^{-cm}$ at least $cm$
positions are such independent uniform draws. Their distinctness
alone has probability at most $C e^{-c'm^2/n}$ by multiplying
the successive fractions of unused labels. This test is on the
unrestricted sequence of draws, not a walk conditioned to be simple.

Take $zkh\le m<2zkh$, $z\ge1$. Apply \eqref{eq:Znorm} with
$N=0$ and Cauchy--Schwarz to the distinctness test. Sum
$\binom{m-1}{j-1}$ over this band by bounding the cumulative sum
by $(2zkh)^j/j!$. Since $m/n\le 2z/h$, the good-spacing part of
\eqref{eq:translate} is bounded by
\[
 C(C_2z)^k e^{-c z^2 k}\sum_{j\ge1}\frac{(C_3 z k^2)^j}{(j!)^2}
 \le C(C_2 z)^k\exp\{C_4 k\sqrt z-c z^2 k\}.
\]
Use $\sum_{j\ge0}x^j/(j!)^2\le e^{2\sqrt x}$ by expanding
the square of the exponential series. Sum on dyadic bands starting
at a large constant $z_0$; the bad-spacing exception can be taken
once for their union. The resulting error vanishes for growing $k$
with $z_0$ sufficiently large, and is arbitrarily small for general
$k$ by increasing $z_0$. This proves the upper side of
\eqref{eq:band}, subject to Proposition~\ref{prop:center}.

\subsection{A weighted count that keeps eligibility}
A residual alone always gives a price lower bound. To find the
coefficient we must also charge for the fact that the head of a
jump might not be eligible. At price parameter $\lambda>0$ the
residual Laplace factor is $(1+n\lambda)^{-1}\le1/(n\lambda)$.
Define, for endpoint $i$ wired to start $v$,
\[
 f_{iv}(t)=e^{-\lambda[U_i-U_v-t]_+},\qquad
 a_{iv}=\E[f_{iv}(P_i)\mid U].
\]
The density of $P_i$ is at most one. Integrating on either side
of $U_i-U_v$ yields
\[
 \frac{w_{\max(i,v)}}{w_i}\le a_{iv}
       \le \frac{w_{\max(i,v)}}{w_i}+\lambda^{-1}.
\]
Write $\eta_0$ for the tolerance in \eqref{a:good}. On $\good$,
for a stationary endpoint and an independent uniform destination,
the mean eligibility is
\begin{equation}\label{eq:elig}
 \frac1n\sum_{i,v}\pi_i\,\Pp(\kappa_i\ge v\mid U)
 =\frac{\sum_{i,v} w_{\max(i,v)}}{n^2\mu}
 =\frac23+O(\eta_0+1/n).
\end{equation}
The numerator divided by $n^2$ approximates
$\int_0^1 2x(1-x)\,dx=1/3$ and $\mu$ approximates $1/2$.
Using a uniform \emph{endpoint} as well would miss this bias.

\head{The endpoint tilt.}
First impose distinctness and the off-tree jump restrictions for
the residual bound; drop the latter restrictions after extracting
it. For each fixed distinct code multiply the endpoint payment
law by $f_{iv}/a_{iv}$, taking $a_{iv}$ outside the integral.
Only ends are tilted and none supplies a prescribed tree arrow.
Since $f_{iv}$ is increasing, the tilted prefix is stochastically
larger, also after conditioning on covering any rank $b$. Thus
the integrated root weight is at most $ns_i$. With tildes for
the tilted law at fixed $U$, the new parent kernel satisfies
\[
 \widetilde K(i,b)\ge \widetilde{\Pp}(\kappa_i\ge b)/n
      \ge \Pp(\kappa_i\ge b\mid U)/n \ge w_b/n .
\]
Here we use $1/\kappa_i\ge1/n$, not monotonicity of the kernel.
Its entry at $b$ is at most $s_b$: coverage has probability at
most one and the
conditional mean of $1/\kappa_i$ on coverage is at most the
untilted conditional mean $s_{\max(i,b)}\le s_b$ by
\eqref{a:kernel}. The completion calculation therefore still gives
\eqref{eq:Z} with the \emph{original} scores. We can now relax
distinctness. The comparison walks themselves were not tilted.

\begin{lemma}[Two simultaneous cutoffs]\label{lem:two}
Fix $a>2/3$. For all sufficiently large $n$, sufficiently small
fixed spacing tolerance, $\theta>0$ sufficiently small and
$\lambda=a/\theta$, the good-spacing contribution to the root-weighted existence test
in the independent image with $m\le M$ and scaled cost at most
$B$ is bounded by
\begin{equation}\label{eq:lap}
                  C_a(M/n)^k e^{\theta M+\lambda B}.
\end{equation}
\end{lemma}
\begin{proof}
Use $e^{\theta(M-m)+\lambda(B-\mathrm{cost})}$ on the event.
After extracting coverage at most $(M/n)^k$, sum unrestricted
positive lengths with weights $e^{-\theta\ell}$. Equivalently
draw independent geometric lengths with this mass normalized by
$S_\theta=1/(e^\theta-1)$, paying $S_\theta^j$. First fix $U$
and all lengths. Write
\[
 b_*=\frac1n\sum_{i,v}\pi_i a_{iv},\qquad
 b_\ell=b_*+(1-\mu)^{\ell-1},\qquad
 H_3=\frac1n\sum_i y_i^3,\quad y_i=ns_i.
\]
For a climb of length $\ell$, conditional on all starts, its mean
end factor for assigned destination $v$ is at most
$\sum_i\pi_i a_{iv}+(1-\mu)^{\ell-1}$ by \eqref{eq:walk}, even for
a jump back to its own start. Averaging the destination gives
$b_\ell$. Notice $b_\ell\ge\mu$: the eligibility probability
for destination $v$ from any row is at least $w_v$.

To keep the completion weight \eqref{eq:Z} without losing any
power of the eligibility product, consider its term for climb $r$.
Omit the end factor of $r$ and the factor wired to its start
(possibly the same factor); both are at most one. No remaining
factor uses climb $r$ or its start. Its score product has mean
at most $\ell_r H_3$, since at each position the label has mass
at most $s_v$ at $v$, and $2xy\le x^2+y^2$. Integrate the
other walks given their starts, then average the starts: each
remaining destination occurs only once. Restore the omitted
$b_\ell$'s at cost at most $\mu^{-2}$. Summing
$\sum_r\ell_r/m=1$ now bounds the weighted mean by
\[
                \mu^{-3} H_3\prod_{r=1}^j b_{\ell_r}.
\]
This estimate uses the separate climbs in \eqref{eq:Z}, with $N=0$.

On $\good$ the prefactor has bounded expectation by \eqref{a:moments}.
By \eqref{eq:elig}, averaging a geometric length gives
$\E_\ell b_\ell\le 2/3+C(\eta_0+n^{-1}+\lambda^{-1}+\theta)$.
Choose the parameters to put this below a fixed $a'<a$.
The $n^j$ starts cancel $n^{-j}$ from the residuals, and orders
cancel wirings. The remaining sum is at most
\[
   C\sum_{j\ge1}\left(\frac{a'}{\lambda(e^\theta-1)}\right)^j
   \le C\sum_{j\ge1}(a'/a)^j .
\]
This proves \eqref{eq:lap}.
\end{proof}

\subsection{The lower bounds}
Set $u=\log(h/L)$ and take $0<b_0<b_1<3/2$.
On $\mathcal A_C$ a repair under the cap with
$E\le b_0 p u^2/L$ has, after translating at width $\delta=1/L$,
\[
 m\le M=kL,\qquad nD'\le Ck/h+k/L+b_0ku^2/L
                         \le B=b_1ku^2/L
\]
for sufficiently large $u$, $L\ge1$. Take
$2/3<a<1/b_1$ and
$\theta=\sqrt{ab_1}\,u/L$, $\lambda=\sqrt{a/b_1}\,L/u$.
For $u/L$ sufficiently small, \eqref{eq:translate} and
\eqref{eq:lap} give, apart from the spacing exception,
\begin{equation}\label{eq:lowererr}
 C_a(C')^k\exp\{-2(1-\sqrt{ab_1})ku\}.
\end{equation}
Indeed $(C'L)^k(M/n)^k=(C')^k e^{-2ku}$.
This gives the lower estimate for Theorem~\ref{thm:interior};
we sum over real caps at the end of Section~\ref{sec:build}.

For the other side of \eqref{eq:band} use just one test,
$L=h e^{-u}$, with $u$ a sufficiently large \emph{fixed} constant.
Then $\theta\to0$ and $b_0 u^2 e^u>A$, so even the entire band
$E\le A p/h$ is excluded below this cap. Choose $u$ after
localization: \eqref{eq:lowererr} tends to zero for growing $k$
and can be made arbitrarily small uniformly in $k\ge1$.
Together with Proposition~\ref{prop:center} and the large-support
bound this proves Theorem~\ref{thm:ordinary}. This use of a
one-sided estimate at fixed $u$ does not extend the equivalent
\eqref{eq:interior} to that regime.

\section{Construction of a repair under both constraints}\label{sec:build}

Cut a candidate repair at its failed rows. We leave short intervals
alone. In a long interval we retain a prefix and a suffix and replace
the middle. The key freedom is that a prefix need not reconnect to
\emph{its own} suffix. We can split even a single long interval into
several lists, keep the edges between lists, and join the outgoing
ends to the incoming ends by any bijection (Figure~\ref{fig:assembly}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,
  site/.style={circle,draw=ink,minimum size=19pt,inner sep=1pt},
  endpt/.style={site,fill=ink,text=white},
  old/.style={->,draw=ink,line width=.75pt},
  new/.style={->,draw=sea,line width=1.05pt},
  tag/.style={font=\footnotesize,text=muted,inner sep=2pt}]
  \node[endpt] (A) at (0,2) {$i$};
  \node[site] (S1) at (3.5,2) {$s_1$};
  \node[site] (T1) at (8.4,2) {$t_1$};
  \node[site] (B1) at (11.9,2) {$b$};
  \node[site] (B2) at (11.9,0) {$a$};
  \node[site] (S2) at (8.4,0) {$s_2$};
  \node[site] (T2) at (3.5,0) {$t_2$};
  \node[endpt] (Z) at (0,0) {$j$};
  \draw[old] (A) -- node[tag,above]{prefix 1} (S1);
  \draw[old] (T1) -- node[tag,above]{suffix 1} (B1);
  \draw[old] (B2) -- node[tag,below]{prefix 2} (S2);
  \draw[old] (T2) -- node[tag,below]{suffix 2} (Z);
  \draw[old] (Z) -- node[tag,right]{intact} (A);
  \draw[old] (B1) -- node[tag,left]{kept} (B2);
  \draw[->,draw=muted,densely dashed] (S1) -- node[tag,above]{discarded} (T1);
  \draw[->,draw=muted,densely dashed] (S2) -- node[tag,below]{discarded} (T2);
  \draw[new] (S1) -- node[tag,right,text=sea]{route 1} (T2);
  \draw[new] (S2) -- node[tag,left,text=sea]{route 2} (T1);
\end{tikzpicture}
\caption{A cycle with failures $i,j$. Split the long interval from
$i$ to $j$ at the edge $b\to a$ and keep that edge. The new routes
$s_1\to t_2$ and $s_2\to t_1$ replace the dashed segments. The result
has two cycles, one containing no failure. Both are legal.}
\label{fig:assembly}
\end{figure}

Each outgoing end will have many possible exits, and each incoming
end many possible entrances. We grow the exits by a stopped search.
Entrance sets depend on the whole tree, so we test their size
indirectly using independent starting points. Only then do we open
the prices linking exits to entrances and solve one square assignment.

\subsection{The bad-candidate estimate}
Fix $\epsilon>0$. For now take one cap with $u=\log(h/L)\to\infty$
and $L/H\to\infty$. By Theorem~\ref{thm:ordinary} we can localize
to $\mathcal A_C$ and $c_*kh\le R_0\le C_0kh$ at arbitrarily high
fixed confidence. In particular $R_0>kL$ eventually on this event.
Use translation width $1/h$. A violation of the desired upper bound
produces, for every admissible shift, a candidate in the image with
\begin{equation}\label{eq:candidate}
 S\supseteq F,\quad kL<m=|S|\le M_0=C_0kh,\quad
 nD'\le B_*=(C+1)k/h ,
\end{equation}
every moved cycle meeting $F$, and admitting \emph{no} legal
permutation with at most $\lfloor kL\rfloor$ changes costing at most
its own scaled price plus $(3/2+\epsilon)ku^2/L$. Indeed the ordinary
repair has no removable cycle, and all legal price differences are
invariant. We test for such a bad candidate without requiring it to
minimize anything. In particular the comparison is against the
candidate's \emph{actual} price, not the upper cutoff $B_*$.

The following estimate is the main constructive step. A contribution
at $(m,j)$ means the corresponding part of the good-spacing,
root-weighted first moment of Section~\ref{sec:selection}.

\begin{proposition}[Reconnection estimate]\label{prop:reconnect}
For fixed $A>0$ and $r=\lfloor L/u\rfloor$, the contribution of bad
candidates with $kL<m\le M_0$ moved rows and $j$ jumps is at most
\begin{equation}\label{eq:reconnect}
 C_A\left(\frac mn\right)^k\binom{m-1}{j-1}\frac{B_*^j}{j!}
               j\left(1+\frac{n}{rm}\right)e^{-Aku/2}
\end{equation}
for sufficiently large $u,L/H$ and small fixed spacing tolerance.
The thresholds and constants may depend on $A,\epsilon,C,C_0$.
No optimality restriction is placed on the candidates.
\end{proposition}

We prove Proposition~\ref{prop:reconnect} in the following subsections,
finishing in Section~\ref{sec:sum}, then sum over sizes and caps.
Fix a positional code as in Section~\ref{sec:selection}.
Use independent Poisson processes on ordered cells, with rates
$(1-\rho)/n,\rho/(2n),\rho/(2n)$, called growth, launch and closing
colors. The first point of their superposition realizes the original
residual. Include dummy clocks on diagonal and tree cells.
Only distinct-label eligible links are used; a tree offer can
only overpay zero. The following separation
is important:
\begin{itemize}
\item The candidate uses the full minimum on its jumps, all in
$S\times S$. We never test these clocks again.
\item Launches have heads outside $S$; growth has tails outside
$S$. The trial rules use the indicated color only, never checking
whether a proposed link is a tree edge.
\item Closing cells have both labels outside $S$. We choose the
source and target sets without opening any of their closing clocks.
\end{itemize}
Any unused color can only improve the price actually paid. Thus
no thinning penalty is charged to the retained candidate bill.

More explicitly, fix the labelled code and condition on the full
structure $\mathcal H=(U,P,o,T)$, but not on any price test.
Let $\mathcal V$ be structural validity (including distinctness
and genuine jumps), and $\mathcal F$ failure of the construction
below. Its decisions and its two sufficient budget tests use
only $\mathcal H$, outside clocks and auxiliary randomness; they
do not read the candidate's bill. Write $J_0$ for the $j$ jump
cells. On $\mathcal V$, badness implies both $\mathcal F$ and
$\sum_{e\in J_0}\xi_e\le B_*$. Hence
\[
 \Pp(\mathcal V,\ \text{bad}\mid\mathcal H)
 \le \1_{\mathcal V}\,\frac{(B_*/n)^j}{j!}
                         \Pp(\mathcal F\mid\mathcal H).
\]
It is the two \emph{necessary events on the right} that use disjoint
clock sets. Badness itself can depend on every entry. We integrate
over structure using Lemma~\ref{lem:completion}, not the conditional
law given badness.

Fix an integer $q_0\ge5$ (five suffices here). It sets the minimum
number of blocks in a list. Choose fixed positive constants with
\begin{equation}\label{eq:slack}
 \alpha+2q_0\tau<1,\quad \beta<3/2+\epsilon/4,\quad
 (1-\rho)(2/3-3\eta)\alpha\beta>1,\quad
 0<\delta_0<\min(\eta,1/8).
\end{equation}
This is possible by taking $\alpha$ near one and $\beta$ just
above $3/2$. Take the spacing tolerance sufficiently small in
terms of $\eta$. Put
\[
 r=\lfloor L/u\rfloor,\qquad \ell=\lfloor\tau L\rfloor,\qquad
 d=\lceil u^{3/2}e^{2u}\rceil .
\]
Here $r$ is a path scale, distinct from the budget function $r(b)$.
Both $r,u\to\infty$ and $\ell/r\sim\tau u$.
\head{Order of choices.}
Fix the localization constants, $\epsilon$ and the desired error
exponent $A$ first. Choose $q_0$, then $\alpha,\beta$, then
$\rho,\eta,\tau,\delta_0$ and the spacing tolerance to give
\eqref{eq:slack}. Fix the burn-in, the batch depth $J$ and then
the truncation $K_*$ in Lemma~\ref{lem:batch}. Next choose the
restart budget $M_A$ and finally the feeder fraction $\eta'$.
Only then take the matrix limit. Shrinking $\eta'$ worsens the
closing-price constant, but its tail exponent has order $ku^{3/2}$,
more than the required $Aku$. Unless stated otherwise the target
$C_Ae^{-Aku}$ is under the comparison law on $\good$, before
paying for completion.

\subsection{Collision and rank estimates}
Call ranks at least $\lceil n/3\rceil$ high and ranks at most
$\lfloor n/3\rfloor$ low. Since $U$ decreases with rank and
$\kappa_i\ge i$, high-to-low links are eligible without any
payment test.
For a uniform start or a start uniform on low ranks, an unrestricted
fresh walk of $b$ steps hits a specified set of size $a_0$, a
previous label of that walk, or a heavy label ($ns_i>10\log(eh)$)
with probability at most
\begin{equation}\label{eq:collision}
 C\left(\frac{b+1}{h}+\frac{(b+1)a_0}{n}
                         +\frac{(b+1)^2}{n}\right)
 \qquad\text{on }\good .
\end{equation}
Indeed every step hits a heavy label with probability at most $1/h$
by \eqref{eq:walk} and \eqref{a:good}, up to a constant for the
start. Killed upon encountering one, each marginal is at most
$C/n$ per label: for step one use $K(i,j)\le s_i$ and
$\sum_i s_i=O(1)$, and for subsequent steps use the two-step
bound $\sum_{\rm light} s_i^2\le C/n$. This bound also controls
repeat pairs of lag at least two. For consecutive repeats average
$K(i,i)\le s_i$ against the marginal. Union bounds give
\eqref{eq:collision}. The same estimate, with a changed constant,
holds from a prescribed unqueried label of rank at least
$\delta_0 n$ exempt from the initial forbidden-set test. Its first
transition is bounded by $1/(\delta_0 n)$ since $\kappa_i\ge i$;
this handles also its self-hit. Killing is for this estimate only,
not a modification of the first-hit law.

Each uniform start and each fresh transition has conditional
probability bounded below of being high, and likewise of having
$w_i\ge1/4$, by the common part in \eqref{eq:walk}. For example
one can test ranks in $[n/3,n/2]$. Thus a prescribed list of $t$
such positions has fewer than $ct$ successes with probability
at most $e^{-c't}$ for small $c$. Throughout, these conditional
lower tails follow by iteration of
$\E(e^{-x I}\mid\mathcal F)\le\exp[-(1-e^{-x})a]$ for an indicator
of conditional mean at least $a$. Positional tests are made on the
unrestricted code, never conditional on distinctness.

\subsection{Making enough long lists}\label{sec:lists}
A repeated code contributes zero to the failure count. Prepare
routes only on distinct codes passing the positional tests below.
To bound failures of those tests, drop the distinctness indicator
and count positions with multiplicity on the unrestricted walks.

Cut the moved cycles at all failures. There are $k$ intervals,
each from one failure to the next, possibly back to the same one.
Their disjoint interiors have sizes $m_i$ with $\sum_i m_i=m-k$.
The intervals may be very uneven: a single one could hold almost
all the rows. We need a closing assignment of order $k$, even then.

Give interval $i$ capacity $q_i=\lfloor m_i/(q_0\ell)\rfloor$.
Since $m>kL$ and $2q_0\tau<1$, eventually
\[
 \sum_i q_i\ge\frac{m-k}{q_0\ell}-k>k .
\]
Keep zero-capacity intervals intact. Give each other interval one
list and distribute the remaining lists up to capacity in code
order, making exactly $k$ lists. In each such interior use
$q_0\ell$ consecutive vertices per list except the last, which
takes the rest. Keep every edge between lists. This partition uses
positions alone, before seeing any labels.

Divide each list into full blocks of $\ell$ vertices and a final
remainder shorter than $\ell$. A good source block has at least
$c\ell$ high labels. Use the first such block in each list that
has one. In the comparison count the total length, in blocks,
of the initial runs of bad blocks is less than $k$ except at cost
$e^{-\Omega(k\ell)}$. Otherwise prescribe $k$ bad blocks from those
runs. There are at most $\binom{2k}{k}$ allocations among $k$
lists. For each, the preceding indicator bound applies to the
$k\ell$ fixed positions. Similarly, outside the same order of error,
every union of $k$ full blocks prescribed in \emph{final} runs
has total $w$-weight at least $c_0 k\ell$ for small fixed $c_0>0$.
This second test is on weights, not yet on the ability to land.

Prepare a search for \emph{every} source so obtained, at most $k$,
before deciding which lists to open.

\subsection{Growth at the sharp price}
A seed is a reserved label outside $S$ of rank at least
$\lceil\delta_0 n\rceil$, with its packet still unopened.
The past below is the history of this search. Outside $S$ we
inspect a row's outgoing growth clocks only after opening its
packet. Under the comparison law both are therefore fresh at each
seed. This need not hold for arbitrary histories allowed by
Lemma~\ref{lem:completion}: learning that no growth point with tail
outside $S$ occurs by price $\beta J/r$ would force zero output.

\begin{lemma}[Bounded batch]\label{lem:batch}
Suppose the past is this search's own history, with $o(n/r)$ labels
frozen, including reservations.
There are fixed integers $J,K_*$ such that, with $g=\lceil e^{2J}\rceil$,
a batch from any seed yields $Y_*$ fresh distinct seeds satisfying,
under the comparison law on $\good$ for all sufficiently large $r,u$,
\[
 0\le Y_*\le K_*,\qquad
 \E(Y_*\mid U,\text{past})\ge2g .
\]
Each has a route from the given seed of at most $\alpha Jr$ edges
and scaled cost at most $\beta J/r$. A batch uses at most $C_J r$
label draws including abandoned branches (with $K_*$ fixed).
\end{lemma}
\begin{proof}
First unfold with new independent packets and growth clocks even
on repeated rows. At a node generate one free walk with up to
$\lfloor\alpha Jr\rfloor$ departure positions, drawing payment
and parent jointly. At position $t$ one can follow $t-1$ free
arrows and take a jump. Generate all growth points priced at most
$\beta J/r$ there. Given the Poisson count, draw independent
uniform head labels with replacement and independent uniform prices
on $[0,\beta J/r]$, before filtering. Use only heads in
the departure prefix with rank at least $\lceil\delta_0 n\rceil$.
Give each accepted child a fresh continuation up to a total of
$J$ jumps. Count at depth $J$ only routes meeting both total caps.
A single walk at a node serves all its departure positions; we add
expectations, not independent success probabilities.

For an unfolded walk starting at $x$, the mean number of eligible
proposals to $y$ at departure $t$ per unit price is
\begin{equation}\label{eq:onejump}
 M_t(x,y)=\frac{1-\rho}{n}\1_{\{y\ge\lceil\delta_0 n\rceil\}}
 \sum_i K^{t-1}(x,i)\Pp(\kappa_i\ge y\mid U).
\end{equation}
The payment at the departure is fresh given its rank. After a fixed
burn-in $t\ge t_0$ every row sum is at least $(1-\rho)(2/3-2\eta)$:
use \eqref{eq:elig}, the mixing error $(1-\mu)^{t-1}$, and the
loss of at most $\delta_0$ in eligible fraction from the rank cutoff.
For prescribed $t_1,\ldots,t_J$, the mean route count per unit
$J$-dimensional price volume is
$(M_{t_1}\cdots M_{t_J}\mathbf1)(x)$. This follows by conditioning
on each generation and adding the child expectations, without
requiring independent siblings. Sum over $t_i\ge t_0$ with
$\sum_i t_i\le\lfloor\alpha Jr\rfloor$ and integrate prices over
their simplex. The expected output is at least
\begin{equation}\label{eq:batchmean}
 \binom{\lfloor\alpha Jr\rfloor-J(t_0-1)}{J}
       [(1-\rho)(2/3-2\eta)]^J\frac{(\beta J/r)^J}{J!}.
\end{equation}
For fixed $J$ this tends to
$[(1-\rho)(2/3-2\eta)\alpha\beta]^J J^{2J}/(J!)^2$.
By \eqref{eq:slack} and $\log J!=J\log J-J+O(\log J)$ choose
$J$ so the limit exceeds $4g$. The two factorials, for lengths
and for prices, are both essential.

At each node the number of all proposals is dominated by a Poisson
variable of mean $\alpha\beta J^2$. Iterating at fixed depth gives
a uniformly bounded second moment for the total count, including
rejected proposals. Abort with zero output on exceeding a fixed
total $K_*$, stopping before drawing excess heads. By the second
moment the loss in expectation is less than $g/2$ for large $K_*$.

To implement this experiment, couple each new row to the next
fresh packet and its independent growth clocks on first use.
Generate its walk before testing proposals; reserve new heads
before expanding any of them. Freeze even rejected draws and
truncated ends. Apart from beginning at a designated seed, abort
on the first contact with a reserved or previously seen label.
Up to that contact every queried row is new, and no clock from
that row was previously used for growth. Thus the truncated
unfolding and the stopped search agree up to the abort. For each
of the bounded number of walks, \eqref{eq:collision} bounds the
loss probability by $O_J(r/h+r^2/n+r|\mathrm{frozen}|/n)=o(1)$
uniformly. Each uniform proposal collides with probability $o(1)$
as well. Apply these
bounds to unrestricted draws up to first collision, not after
conditioning on passing the count cutoff. The bounded output
therefore loses $o(1)$ in mean. This proves the claim. On success
routes may share initial segments within one search only.
\end{proof}

\subsection{Shortages, restarts and the launch bill}
Launch from a source by taking the least launch-color point from
its high labels to still available ranks in
$[\lceil\delta_0 n\rceil,\lfloor n/3\rfloor]$. Reserve the resulting
seed. Open only the minimizing cell and price.

Start each search with one launch. Prescribe the frontier sizes
\[
 j_t=\min\{\lceil e^{2Jt}\rceil,2d\},\quad 0\le t\le b_*,
 \qquad b_*=\left\lceil\frac{\log(2d)}{2J}\right\rceil .
\]
In particular $Jb_*=u+\tfrac34\log u+O_J(1)$; we round the
frontier sizes, not the base of the exponential.
At each transition $0\le t<b_*$ run one batch per seed in the
frontier of size $j_t$, in succession. Keep up to $j_{t+1}\le g j_t$
outputs in discovery order, filling any deficit by direct launches
from the \emph{original} source. Freeze unused branches too.
At the final frontier of $2d$ seeds, try from each a free walk
of $r$ vertices, looking for a collision-free walk with at least
$cr$ high exits. If fewer than $d$ succeed, launch directly and
retry until there are $d$ successes, giving at least $cdr$ distinct
high exits per source, subject to the following stop.

\head{Deterministic budget.}
Charge one unit for each initial launch and $gj_t$ whenever a
frontier of size $j_t$ falls short, even by one. For a shortage
of final walks charge $d$ and then one per extra attempt. Stop
before any charge would exceed the remaining global budget of
$\lceil M_Aku\rceil$ units. This bounds all actual launches.

For any fixed $M_A$, the number frozen through this phase is at most
\[
 m+O_{A,J}(kdr+kur)=o(n/r).
\]
Indeed the frontier sizes through $2d$ sum to $O_J(d)$ per source,
with $O_J(r)$ draws per batch and at most $r$ per final walk or
retry. Here $kdr^2/n\sim u^{-1/2}$, $kur^2/n\sim e^{-2u}/u$ and
$mr/n=O(e^{-u}/u)$. Thus Lemma~\ref{lem:batch} applies up to the
stop, without conditioning on survival. By \eqref{eq:collision}
and the rank bound on the $r-1$ new positions, each final walk
also succeeds conditionally with probability at least $3/4$.

\head{Probability of stopping.}
Since $e^{-y/K_*}\le1-(1-e^{-1})y/K_*$ for $0\le y\le K_*$,
iteration of Lemma~\ref{lem:batch} bounds the shortage probability
by $\exp[-(1-2/e)gj_t/K_*]$. Thus the charge has a uniformly
bounded conditional exponential moment at some fixed $t'>0$.

Among $2d$ final walks a shortage has probability at most $e^{-cd}$
by binomial domination. Given a shortage, the extra attempts are
dominated by a sum of $d$ geometric waiting
times with success probability $3/4$ (counting the success).
Thus the conditional exponential moment of this charge is at most
$1+e^{-cd}(e^{t'}\E e^{t'\mathrm{Geom}(3/4)})^d=O(1)$ for small $t'$.

Count the triggering charge in the tail estimate, padding later
stages by zeros and an interrupted retry sequence by successes.
There are $O_J(ku)$ stages since
$Jb_*=u+O_J(\log u)$. Iteration of the conditional moment bounds
and Markov's inequality make the stop probability at most $e^{-Aku}$
for large fixed $M_A$.

\head{Price of launches.}
For each source the candidate sets only shrink and the previous
minimizer leaves the set. Other sources use disjoint tails; no
other test uses the unopened launch prices. There are still order
$n$ allowed heads. By memorylessness the head is uniform among
them and the new minimum \emph{increment} over the previous minimum
at that source (initially zero) is conditionally exponential of
rate at least $c_\rho\ell$.
Only one branch per used source will survive, so its launch price
is at most the sum of \emph{all} increments at that source.
With unused increments set to zero, the total exceeds
$\epsilon ku^2/(8L)$ with probability at most
\[
 2^{\lceil M_Aku\rceil}
       \exp[-c_\rho\ell\epsilon ku^2/(16L)]\le e^{-Aku}
\]
eventually, by the exponential moment at $c_\rho\ell/2$.
For any selected exit the route after its launch has length and
scaled cost bounded respectively by
\begin{equation}\label{eq:forward}
           \alpha Jr b_*+r,\qquad \beta Jb_*/r.
\end{equation}
A late direct seed only shortens this route. The many unselected
alternatives consume discoveries but no edges of the final repair.

\subsection{Finding large, disjoint sets of entrances}
Let $D_f$ contain exactly the labels frozen thus far, including
$S$ and the entire forward search. In the
actual tree, for a block $I\subset D_f$ its basin consists of low
labels outside $D_f$ whose first hit of $D_f$ along free arrows
is in $I$ within $b'=\lfloor\eta' r\rfloor$ steps. The small
constant $\eta'>0$ is chosen below. Call a full block good for
landing if it has at least $c_1 b'\ell$ such
starts. The basins of disjoint blocks are disjoint. More strongly,
feeders to different blocks cannot meet before landing: after a
meeting their first frozen hit would be the same.

\begin{lemma}[First-hit test]\label{lem:basin}
On $\good$, consider successful forward preparation and a union
$I$ of $k$ designated disjoint blocks with
$\sum_{i\in I}w_i\ge c_0|I|$, $|I|=k\ell$. The mass of these
histories with a basin of size less than $c_1 b'|I|$ costs at most
\[
 C_{\eta'}j(1+n/(rm))\exp(-c|I|/b')
\]
in the count after \eqref{eq:code}. Here $c,c_1>0$ can be fixed
independently of small $\eta'$. The designation is measurable at
the end of the forward search in the filtration of
Section~\ref{sec:selection}; it cannot use unexposed tree arrows,
basin sizes or the probes below.
\end{lemma}
\begin{proof}
For this test alone take $N_0=\lfloor c_2 n/(b')^2\rfloor$
independent uniform-low starts, with small fixed $c_2>0$.
Reject starts already frozen. Stop a probe on $D_f$, an earlier
probe, a repeat, or after $b'$ transitions, freezing all new labels
including truncated ends. A first hit on $I$ wins, even if an
earlier probe ended at the same target. The temporary probe
freezes do not redefine the basin.

In the comparison experiment the avoidance set at a launch has
size at most $|D_f|+2c_2n/b'$. By \eqref{eq:collision}, for
sufficiently small $c_2$, conditional on the history before that
launch the chance to reach each step still active is at least
$1/2$. Here $b'/h+(b')^2/n+b'|D_f|/n=o(1)$. At each active
transition the hazard into $I$ is at least $c_0|I|/n$ by
\eqref{eq:walk}, including any heavy targets. Summing disjoint
first hits gives conditional success probability at least
$c b'|I|/n$. Therefore fewer than $c_3|I|/b'$ successes costs
$e^{-c|I|/b'}$ by the indicator bound. There are
$O_{\eta'}(n/r)$ extra draws. Apply Lemma~\ref{lem:completion}
to the joint event of successful forward preparation, adequate
weight and low probe count, changing $c$ for the square root.

For the reverse comparison fix the \emph{whole true tree} and
forward history, before sampling the probe starts. Every success
must start in the true basin, even if many probes are rejected.
For a small basin the expected number starting there is at most
$C c_2 c_1 |I|/b'$. Choose $c_1$ small relative to $c_3/c_2$.
By Markov's inequality the low-count event then has probability
at least $1/2$. Hence the mass to be bounded is at most twice
the low-count mass already estimated. This last conditional
argument uses independent starts only, not fresh tree arrows.
\end{proof}

If the sum of terminal runs of bad landing blocks is at least
$k$, some allocation of $k$ blocks to list ends gives only bad
blocks. Enumerate all $\binom{2k-1}{k}$ weak compositions in
advance, omitting impossible ones. For each fixed allocation the
positional test gives adequate total weight. Basins add on disjoint
blocks, so its union has a small basin if all those blocks are bad.
Apply Lemma~\ref{lem:basin} to each union separately, with one probe
batch per summand, not all batches in one forest.
Since $\ell/b'\sim\tau u/\eta'$, take $\eta'$ small enough that even
after the union bound the exponential factor beats $e^{-Aku}$.
The probes bound the mass of a property of the tree; their auxiliary
freezes play no role in the eventual routes.

\subsection{The closing assignment and the degree constraints}
Open a list if and only if its first good source block strictly
precedes its last good landing block. Otherwise keep it whole.
If the initial and terminal bad runs have lengths $a_i,b_i$
in a list of $q$ full blocks, not opening implies
$a_i+b_i\ge q-1\ge q_0-1$, even if one kind of good block is
absent. Thus the number $k'$ of open lists satisfies
\begin{equation}\label{eq:openlists}
 (q_0-1)(k-k')\le\sum_i(a_i+b_i)<2k,\qquad k'>k/2 .
\end{equation}
For an open list keep the prefix through the chosen launch tail
and the suffix from the chosen landing. In either case we retain
at most $(a_i+b_i+3)\ell$ vertices, allowing two good blocks and
a remainder. All lists together cost at most $5k\ell$ vertices;
the untouched short interiors cost less than $q_0 k\ell$. Add $k$
for the failed labels.

The $k'$ sources and $k'$ destinations are now fixed given the tree
and preparation, before opening any closing clocks. For each ordered
pair take the cheapest closing-color point from the source's at least
$cdr$ high exits to the destination's at least $c_1 b'\ell$ low starts.
Every cell is eligible and off-diagonal, since the exits are frozen
and the starts are not. The rectangles are disjoint: different
sources have disjoint exits and different destinations disjoint
basins. This holds also for pairing a list to itself.

Conditional on structure and preparation, without imposing any
failure of the competitor test, these minima are independent
exponentials of rates at least $c_{\epsilon,A} d\ell r^2/n$:
the constant includes the chosen $\eta'$ in $b'$. No corresponding
closing point was tested, even on tree arcs where a dummy offer
suffices. Solve the full minimum-cost bijection on this square.
By entrywise coupling its price is stochastically bounded by
\begin{equation}\label{eq:closing}
    C_{\epsilon,A}\frac{n}{d\ell r^2}\mathsf C_{k'}
        \le C'_{\epsilon,A}\frac{k\sqrt u}{L}\mathsf C_{k'} ,
\end{equation}
where $\mathsf C_{k'}$ is the raw optimum of a fresh rate-one
square of size $k'$. By Lemma~\ref{lem:radial}, $k'\mathsf C_{k'}$
is dominated by $\mathrm{Gamma}(2k'-1,1)$. Using its exponential
moment at $1/2$, the probability of exceeding $\epsilon ku^2/(8L)$
in \eqref{eq:closing} is at most
$2^{2k'-1}e^{-c_{\epsilon,A} k'u^{3/2}}
 =e^{-\Omega_{\epsilon,A}(ku^{3/2})}$
by \eqref{eq:openlists}, also when $k=1$. For each fixed $A$ this
is at most $e^{-Aku}$ eventually. Conditional on the completed
tree and preparation this estimate is uniform. Multiply it by
the total mass of preparations, at most the unrestricted code
mass with $N=0$ in \eqref{eq:Znorm}.

\head{Degree check.}
Keep the edges of every intact interval and every unopened list.
On an open list replace the outgoing edge of the launch tail and
the incoming edge of the landing vertex. Retain the preceding
prefix edges and the following suffix edges. Strict block order
keeps the two parts disjoint, and the first and last vertices both
survive. Thus every inter-list edge survives even at two adjacent
openings. Each failure keeps its incoming and outgoing edges,
including consecutive failures and a one-failure return.

From each launch keep the branch to the assigned exit, its closing
edge and the feeder to the assigned landing. Search interiors are
disjoint across sources; within a search only one branch is used.
Feeders avoid all search vertices and $S$ until the first hit, and
feeders to different destinations are disjoint. Every used label
therefore has one predecessor and one successor. Fix every unused
label. This gives one legal permutation even when the new wiring
creates cycles without failures.

\head{Simultaneous budgets.}
By \eqref{eq:forward} the number of changed rows is at most
\[
  (q_0+5)k\ell+k+k(\alpha Jr b_*+r+b'+O(1))
            \le (2q_0\tau+\alpha+o(1))kL .
\]
The launch and closing endpoints account for only a bounded
rounding allowance per route. Since $2q_0\tau+\alpha<1$, this
integer count is within $\lfloor kL\rfloor$ eventually. Retained
reduced prices sum to at most the candidate bill by nonnegativity,
and feeder tree edges are free. On the very same event,
the additional scaled price is at most
\[
 k\beta J b_*/r+\epsilon ku^2/(4L)
      \le(\beta+\epsilon/4+o(1))ku^2/L
      <(3/2+\epsilon)ku^2/L .
\]
The second term pays both all selected launches and the closing
assignment. This contradicts badness of the candidate.

\subsection{Selection cost and uniformity over caps}\label{sec:sum}
Here is the accounting for Lemma~\ref{lem:completion}. Fix the
lengths, wiring and marks. Every outside row queried in preparation
or in a probe has already appeared as one of the following draws:
\begin{itemize}
\item a probe start or a growth proposal, uniform on low ranks or on
all ranks, respectively, before filtering;
\item a launch head, uniform on the remaining allowed set of size
at least $cn$ given the minima and choices revealed so far;
\item a parent, with mass at $v$ at most $s_v$ before the joint
payment and parent reveal.
\end{itemize}
Since $s_v\ge1/n$, these cover both ends of every query at the
required rates. Reservations are expanded without choosing a new
tail. Count all draws, including terminals, discards and failed
attempts. Each transferred test needs $O_A(n/r)$ additional draws,
including at most one probe
batch. The final choice of a feeder from a full basin is not a
fresh draw in this comparison.
Lemma~\ref{lem:completion}, the first-hit comparison and
\eqref{eq:closing} therefore bound the extra factor multiplying
\eqref{eq:code} by
\[
                C_A j(1+n/(rm)) e^{-Aku/2}.
\]
Here we used $\log(ej)\le j$ and may increase the initially requested
exponent by a fixed factor. We have summed failures of sufficient
constructions, not
sampled an outside environment conditional on a selected plan.
Substitution in \eqref{eq:sumlaw} with the two full-tree tests
handled as above proves \eqref{eq:reconnect}.

\head{Completion of the proof of Theorem~\ref{thm:interior}.}

For $k\ge1$, $m^k(1+n/(rm))$ is nondecreasing, including at $k=1$.
Replace it by its value at $M_0$. Sum the binomial in
\eqref{eq:code} over $m\le M_0$ using $M_0^j/j!$. The remaining
series $\sum_{j\ge1}j(M_0B_*)^j/(j!)^2$ is at most $e^{O(k)}$
since $M_0B_*=O(k^2)$. The coverage factor $(M_0/n)^k$ cancels
$h^k$ in \eqref{eq:translate}. Absorbing the translation cost on
bad spacings by reducing $c$, the original localized error per cap
is at most
\begin{equation}\label{eq:uppererr}
        e^{O(k)}\left[(1+h/r)e^{-Aku/2}+h^2e^{-cn/h}\right].
\end{equation}

Finally take a geometric grid of ratio $1+\xi$ on the window of
Theorem~\ref{thm:interior}, extended one step past each endpoint.
All estimates hold uniformly there: the minimum $u$ and the minimum
$L/H$ both diverge. The spacing terms summed over $O_\xi(H)$
points vanish. Since $\log(1+h/r)\le2u$ eventually, choose $A$
large and sum the first term of \eqref{eq:uppererr} and
\eqref{eq:lowererr} as geometric tails in $u$ starting at a
diverging value. This works even for $k=1$; multiplying the worst
error by the number of grid points need not work. Round down for
an upper bound on $\Delta$ and up for a lower bound. Across one
step the ratio of the larger to smaller comparison price is at most
$(1+\xi)(1+\log(1+\xi)/u_{\min})^2$. Choose the slack and mesh
small for any desired accuracy and then send the common localization
error to zero. This proves Theorem~\ref{thm:interior}.

\section{Linear prices and hard budgets}\label{sec:pricing}

In raw money, for a fee $f\ge0$ let
\[
 V(f)=\min_{\tau\ {\rm legal}}(E(\tau)+fR(\tau)),\qquad
 (E_f,R_f)=(E(\tau_f),R(\tau_f))
\]
for any minimizer $\tau_f$. Remove failed edges and surcharge each
changed row in an ordinary assignment. The fee is excluded from the
real repair bill, which is $D_0+E_f=D_0+V(f)-fR_f$.
We assess the classical multiplier bounds \cite{Aggarwal,LV}
relative to the small premium or count, not total assignment cost.

\subsection{The local trade-off}
Set $a=3/2$, $M=kL$, $u=\log(h/L)$,
$b=b(L)=ap u^2/L$ and $f_*=b/M$. An interior window means one
as in Theorem~\ref{thm:interior}.

\begin{proposition}[Every priced minimizer]\label{prop:local}
Uniformly on any interior window and for $\lambda$ in a fixed
compact subinterval of $(0,\infty)$, at $f=\lambda f_*$,
\begin{equation}\label{eq:priced}
 \frac{R_f}{M}=\frac1{\sqrt\lambda}+\op(1),\qquad
 \frac{E_f}{b}=\sqrt\lambda+\op(1),\qquad
 \frac{V(f)}b=2\sqrt\lambda+\op(1).
\end{equation}
The errors hold simultaneously for all choices at ties.
\end{proposition}
\begin{proof}
Enlarge the window by fixed endpoint factors. Uniformly for $t$
in any fixed positive compact interval,
\[
 \frac{\Delta(tL)}b=(1+\op(1))\frac{(1-\log(t)/u)^2}{t}
                    =\frac1t+\op(1).
\]
Testing $M$ gives $V(f)/b\le1+\lambda+\op(1)$. Monotonicity of
$\Delta$ excludes small $t=R_f/M$ and the fee alone excludes large
$t$, so with high probability all such ratios lie in a fixed
positive compact interval. At this random $t$ the objective divided
by $b$ is at least $1/t+\lambda t+\op(1)$; testing the capped
optimizer at $t=1/\sqrt\lambda$ gives at most $2\sqrt\lambda+\op(1)$.
Since
\[
 1/t+\lambda t-2\sqrt\lambda
       =\lambda(t-1/\sqrt\lambda)^2/t ,
\]
the count and value claims follow, then the real premium by
subtraction. We have not differentiated a random staircase.
\end{proof}

\subsection{The basic certificate}
On any instance, for $f>0$, an affordable plan $A$ and a plan $Z$
under the count cap give
\begin{equation}\label{eq:cert}
 \begin{aligned}
 \left\lceil (V(f)-b)/f\right\rceil &\le r(b)\le R_A
                                  &&(E_A\le b),\\
 V(f)-f\lfloor M\rfloor &\le\Delta(L)\le E_Z
                                  &&(R_Z\le\lfloor M\rfloor).
 \end{aligned}
\end{equation}
Test each constrained optimum in the priced problem. Any lower
bound on $V(f)$ suffices on the left (subtract $C(\sigma)+D_0$
from a total priced dual bound); the right requires feasible plans.

\begin{corollary}[Relative tightness]\label{cor:cert}
Uniformly on interior windows $r(b)/M\pto1$. For either constraint
take the supremum of the lower bounds in \eqref{eq:cert} over $f>0$
and the minimum over feasible priced witnesses. Each, divided by
the true constrained optimum, tends to one in probability, as does
the value of the fractional assignment relaxation with that constraint
divided by the same optimum.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:interior}, $0<\Delta(L)<\infty$ throughout the
window with high probability.
At $f_*$ the lower bounds divided by $M,b$, respectively, tend
to one by \eqref{eq:priced}. With high probability the priced plan
is affordable for fixed $0<\lambda<1$ and meets the count cap for
fixed $\lambda>1$. Let $\lambda$ approach one from each side.
Rounding is negligible since $\inf M\to\infty$.
A doubly stochastic matrix on allowed cells is a mixture of legal
permutations: the positive support satisfies Hall's condition by
the row and column sums; subtract the minimum weight along a
perfect matching, renormalize the remainder and iterate. The same
lower bounds before the ceiling hold for mixtures, and every
integral witness is feasible in the relaxation.
\end{proof}

\head{Monotonicity in the fee.}
For two distinct prices $f_1<f_2$, optimality gives
\[
 f_1(R_{f_1}-R_{f_2})\le E_{f_2}-E_{f_1}
                 \le f_2(R_{f_1}-R_{f_2}).
\]
Thus counts decrease weakly and premiums increase weakly, for
any choices of minimizers at the two fees.

\subsection{Prescribing a premium or a fee}
These equivalents hold uniformly, even for data-dependent choices
within deterministic intervals whose endpoints satisfy the indicated
strict separations.
\begin{align}
 r(pw)&\sim \frac{ak}{w}\log^2(wh)
                    &&(1/h\ll w\ll H), \label{eq:money}\\
 R_f&\sim \frac{k}{q}\log(qh),\qquad
 E_f\sim fR_f\sim apq\log(qh)
                    &&(k/n^2\ll f\ll1/n),\quad q=\sqrt{nf/a}.
                    \label{eq:fee}
\end{align}
For \eqref{eq:money} solve $b(L)=pw$ on $(0,h)$, where the left
side is strictly decreasing from infinity to zero. Then
$wh=a u^2e^u\to\infty$ gives $u\sim\log(wh)$, $L/h\to0$ and
$L=au^2/w$. If $w\le h^{-1/2}$, $L/H\to\infty$ directly; otherwise
$\log(wh)\ge\frac12\log h$ and $w=o(H)$ suffices. Apply
Corollary~\ref{cor:cert}. For \eqref{eq:fee} solve $f=f_*(L)$:
$qL=u$ and $qh=ue^u\to\infty$, so $u\sim\log(qh)$.
Again $L/h\to0$, and splitting at $q=h^{-1/2}$ gives $L/H\to\infty$
since $q=o(1)$. Apply Proposition~\ref{prop:local}.

For $1/h\ll\varepsilon\ll H$, including vanishing fractions, take
$w=\varepsilon\widehat D$ for an allowance $\varepsilon D_0$:
localize $\widehat D$ to a positive compact interval, apply uniformity
and remove localization. For fixed $\varepsilon>0$ the nominal
fee $f_*$ is asymptotic to $8(\varepsilon\widehat D)^2/(3nH^2)$.
This approximation does not replace the budget check.

\subsection{Policy cutoffs and the automatic fee}\label{sec:automatic}
\begin{theorem}[Policy cutoffs]\label{thm:cutoffs}
For every sparse sequence, including bounded $k$, and nonnegative
allowances and fees possibly chosen from the data,
\begin{align*}
 r(\varepsilon D_0)/R_0\pto0 &\quad\Longleftrightarrow\quad
                                      h\varepsilon\pto\infty,\\
 R_f/R_0\pto0 &\quad\Longleftrightarrow\quad n^2 f/k\pto\infty,\\
 E_f/D_0\pto0 &\quad\Longleftrightarrow\quad nH^2 f\pto0 .
\end{align*}
Thus for deterministic fees both priced fractions vanish precisely
when $k/n^2\ll f\ll1/(nH^2)$.
\end{theorem}
\begin{proof}
First consider deterministic policies. For sufficiency in the first
line decrease the allowance fraction to $\min(\varepsilon,1)$.
By \eqref{eq:money} the count divided by $kh$ vanishes since
$\log^2 z/z\to0$ for $z=h\widehat D\min(\varepsilon,1)\pto\infty$.
For the second line decrease the fee to $\min(f,1/(nh))$.
Then $qh\to\infty$ and $R_f/(kh)$ at the decreased fee is
asymptotic to $\log(qh)/(qh)\to0$. Use monotonicity and tightness
of $1/\widehat R$. Conversely if either right-hand quantity is bounded
above by $C$ along a subsequence, the corresponding premium is at
most $C\widehat D p/h$ or $C\widehat R p/h$, respectively, the latter because
$E_f\le fR_0$. Localize $\widehat R,\widehat D$ above and use the entire band
\eqref{eq:band} at arbitrarily high fixed confidence. Every such
repair changes at least a fixed positive fraction of $R_0$ there.

For the third line increase the fee to $\max(f,1/(nh))$ for
sufficiency. Then $qH\to0$ and $E_f/p\sim aq\log(qh)\to0$ at
the increased fee. Use tightness of $1/\widehat D$. Conversely at
$f=c/(nH^2)$, $c>0$ fixed, \eqref{eq:fee} gives
\[
 E_f/p\pto\sqrt{3c/8},\qquad
 R_f/(kH^2)\pto\sqrt{3/(8c)} .
\]
A larger fee cannot pay a smaller premium, and $\widehat D$ is tight.

For random policies, divergence in probability gives a deterministic
diverging lower bound with high probability (take successive integer
cutoffs with errors $1/j$); similarly use a vanishing upper bound
for convergence to zero. Halve positive lower bounds or double
upper ones to avoid ties at a common fee. Monotonicity and the
deterministic tests give sufficiency. If a required limit fails,
a fixed wrong-side cutoff occurs with probability bounded below
on a subsequence. Take localization and band errors together
below half that bound and intersect events; no independence is needed.
\end{proof}

For example $f=1/(nh)$ works without knowing the ordinary repair.

\head{What the automatic fee optimizes.}
To minimize the worse of the two fractions, put
\[
 x=E/D_0,\qquad y=R/R_0,\qquad
 T_{\rm bal}=\min_{\tau\ {\rm legal}}\max\{x(\tau),y(\tau)\}.
\]
At $f=D_0/R_0$, the priced solve minimizes their \emph{sum}.
Consequently, on any instance with $D_0>0$,
\begin{equation}\label{eq:balance}
 \frac{x_f+y_f}{2}=\frac{V(f)}{2D_0}
       \le T_{\rm bal}\le\max\{x_f,y_f\}.
\end{equation}
This observed interval always certifies a factor of two.
A variant of Example~\ref{ex:miss} below shows sharpness.

In the random model $q=\sqrt{\widehat D/(a\widehat R h)}$
and $\log(qh)/\log h\pto1/2$. Localizing $\widehat R,\widehat D$
in positive compact intervals in \eqref{eq:fee} yields
\[
 T_{\rm bal}\sim x_f\sim y_f\sim
           \frac{\log h}{\sqrt h}\sqrt{\frac{3}{8\widehat R\widehat D}} .
\]
Indeed the two ends of \eqref{eq:balance} have this equivalent.
Even for any other plan with $\max(x,y)/T_{\rm bal}\pto1$ we have
$x/T_{\rm bal},y/T_{\rm bal}\pto1$, since $x+y\ge x_f+y_f$. The automatic rule has
$x_f+y_f\le1$ by comparison with the ordinary repair, so both
fractions vanish in mean as well. This balance does not enforce
a fixed percentage budget on a particular array.

\subsection{Switching between policies}\label{sec:switch}
Let the implemented plan $A$ be the ordinary repair or any minimizer
at $f=D_0/R_0$. Switch to any $B$ minimizing the count under a fixed
allowance $\varepsilon D_0$, $\varepsilon>0$. Writing
$S_P=\{i:P(i)\ne\sigma(i)\}$, we have for all such $A,B$
\[
 |S_A\cap S_B|=\op(R_\varepsilon),\qquad
 \#\{i:A(i)\ne B(i)\}=R(A)+R_\varepsilon-\op(R_\varepsilon).
\]
The switch changes partners on $S_A\triangle S_B$ and nowhere
outside $S_A\cup S_B$, so the first formula implies the second.
It restores the original partners on all but $\op(R_\varepsilon)$
of the rows moved by $A$. Almost every row moved by $B$ was untouched by $A$.

Put $L=R_\varepsilon/k$. By \eqref{eq:budget} we can localize
$L/H^2$ to a positive compact interval at arbitrarily high confidence,
and $b(L)\sim\varepsilon D_0$. Thus $\Delta(L)\le E(B)\le\varepsilon D_0$
gives $E(B)\sim\Delta(L)$ by Theorem~\ref{thm:interior}.
Overlap of at least $\delta R_\varepsilon$, $0<\delta<1$ fixed,
leaves at most $(1-\delta)kL$ new rows. Under both caps the least
premium is asymptotic to $b(L)/(1-\delta)$, ruling this out with
high probability. For the ordinary repair this follows from
Theorem~\ref{thm:geometry}; for the automatic fee we check the
reference conditions of Theorem~\ref{thm:exterior}.

Indeed $L_f=R_f/k$ gives $E_f=\Delta(L_f)$ exactly: a cheaper
plan with no more changes would improve the priced objective.
By \eqref{eq:fee}, $L_f\sim\log(qh)/q$ with $q=\sqrt{2nf/3}$, so
\[
 w=\log(h/L_f)\sim\log(qh)\sim\tfrac12\log h,\qquad
 u=\log(h/L)\sim\log h .
\]
Thus $0\le w\le\rho u$ with high probability for any fixed
$1/2<\rho<1$.

\subsection{Finite search and the cycle certificate}
\head{Finding a supporting pair.}
At zero fee minimize real cost, then count. A fee above the full
cost range minimizes count, then real cost.
Stop if these settle the constraint (including an infeasible count
cap). Otherwise keep low- and high-fee plans $A,Z$ on opposite sides:
affordable versus unaffordable, or above versus within the cap.
Monotonicity gives $R_A>R_Z$. Test the crossing price
$f=(E_Z-E_A)/(R_A-R_Z)$, between the old fees. If the new
minimum lies strictly below the crossing, its count lies strictly
between the old counts: equality of counts at one end would
contradict optimality there. Replace the endpoint on its side.
Integer counts give termination in at most $n$ crossing tests.
At equality the endpoints are optimal at a \emph{common} fee,
irrespective of which minimizer was returned. At a positive price,
a plan attaining $E_f=b$ for the money test or $R_f=\lfloor M\rfloor$
for the cap test already certifies optimality by \eqref{eq:cert}.

For fixed $0<\delta<1$, \eqref{eq:priced} puts all optimizers at
$(1-\delta)f_*$ and $(1+\delta)f_*$ strictly on opposite sides of
either target with
high probability. By monotonicity the extremes bracket the target,
and any common supporting price straddling it lies between the test
fees. Its ratio to $f_*$ thus tends uniformly to one. Applying
\eqref{eq:priced} to both endpoints gives relative tightness of the
returned interval, not guaranteed by widely separated bracketing fees.

\head{One additional solve at fixed tolerance.}
For budget $b$ try $f=f_*/(1+\delta)^2$, $0<\delta<1$. With high
probability the optimizer is affordable. Its count and its unrounded
lower bound, divided by $M$, tend to $1+\delta$ and $1-\delta^2$.
For any requested ratio $1+\xi>1$ take $1/(1-\delta)<1+\xi$;
the \emph{observed} interval then certifies this ratio with high
probability. Check the real bill and lower bound; if either fails,
use the bracket or report the actual interval. At $f_*$ itself,
$E_{f_*}/b\pto1$ does not determine which side of the budget the plan falls on.

\begin{example}[A count missed by all fees]\label{ex:miss}
Take four rows, zero diagonal, zero costs $i\to i+1$ for $i<4$,
and return costs $4\to1$ of $1$, $2\to1$ of $1.06$, and $3\to1$
of $1.05$. All other costs are $10$. Ban the first diagonal.
The identity was uniquely optimal, and the only legal plans below
$10$ are prefix cycles. A five percent allowance on $D_0=1$
buys count three. But the point $(3,1.05)$ in count and real
cost lies above the chord between $(2,1.06)$ and $(4,1)$.
It is never selected at any fee, even at a tie. Raising its return
cost to $10$ leaves the entire priced minimum and its optimizers
unchanged while raising the affordable count to four.
\end{example}

For sharpness of the factor two in \eqref{eq:balance}, instead set
the two- and three-row return costs to $1.5+\eta$ and $10$,
$0<\eta<1/2$. The automatic fee $1/4$ selects four changes with
$\max\{x,y\}=1$, whereas two changes attain $T_{\rm bal}=1/2+\eta$.

\head{A stronger certificate from cycle costs.}
The priced matrix can reveal what $V$ misses. In
Example~\ref{ex:miss} the missing count between two and four is
\emph{odd}; no cycle changing the count by an even number can
supply it alone, however cheap.

\begin{proposition}[Cycle certificate]\label{prop:cyclecert}
At a common supporting price $f>0$ let $A,Z$ be priced optima
with $d=R_A-R_Z>0$. Use optimal dual slacks $s_{ij}$ in coordinates
where arc $i\to j$ assigns column $A(j)$ to row $i$. Ignore forbidden
arcs and give the remaining arcs labels
\[
  \ell_{ij}=\1_{\{A(j)\ne\sigma(i)\}}-\1_{\{A(i)\ne\sigma(i)\}}
             \pmod d .
\]
Let $g$ be the least total slack of a directed cycle with nonzero
label sum modulo $d$, or infinity if none exists. Then
\begin{align*}
 r(b)&\ge\min\{R_A,\lceil(V(f)+g-b)/f\rceil\}
      &&(E_A\le b<E_Z),\\
 \Delta(L)&\ge\min\{E_Z,V(f)+g-f\lfloor M\rfloor\}
      &&(R_Z\le\lfloor M\rfloor<R_A).
\end{align*}
No assumption on ties is required.
\end{proposition}
\begin{proof}
An affordable plan improving the count of $A$ must have $R>R_Z$,
since otherwise $E\ge V(f)-fR\ge E_Z$. A capped plan improving
the premium of $Z$ likewise has $R>R_Z$. Either improvement thus
has $R_Z<R<R_A$. Its permutation relative to $A$ decomposes into
cycles whose label sums add to $R-R_A\not\equiv0\pmod d$.
At least one such cycle has nonzero sum. The total slack is
$E+fR-V(f)$ by dual optimality, so it is at least $g$ by
nonnegativity. Rearrange and include the feasible endpoint.
If $g=\infty$ read both bounds as the endpoint itself.
\end{proof}

Equivalently $g$ is the gap from $V(f)$ to the best priced plan
whose count differs from $R_A$ modulo $d$: a single qualifying
cycle can be used on its own, keeping the other rows as in $A$.
This is an application of the shortest nonzero directed cycle
problem \cite[Theorem~3.4 and Appendix~A]{HIMOS}. Minimize over
starting vertices the cost of a closed walk returning with nonzero
residue. Such a walk splits into cycles, at least one of which
qualifies and costs no more.
For each start run Dijkstra's algorithm from residue zero, adding
the arc label to the residue at each step. It suffices to settle and
expand the first two distinct residues at each vertex. Indeed for
any walk prefix of cost $x$, its vertex settles either the prefix
residue or two distinct residues at costs at most $x$. This follows
by induction: expanding along the next edge preserves distinctness,
and the priority queue discards a proposed label only if the same
residue or two distinct ones have already been settled no dearer.
At the starting vertex at most one residue can be zero. This takes
at most two expansions per vertex per start; include every allowed
arc or certify the omitted slacks separately.

In Example~\ref{ex:miss}, $f=0.03$ gives $V=0.12$ and $d=2$.
Initially $g=0.02$; raising the three-row return to $10$ makes
every odd-count repair cost at least $10$. The certificate gives
the exact affordable counts three and four and the exact cap-three
premiums $0.05$ and $0.06$.
Even adding the cheap arc $1\to4$ at $0.061$ changes none of these
answers: the new two-cycle costs just $0.001$ above the priced
minimum but has zero residue. This refinement need not improve
every bound and is not used in the numerical table below.

\subsection{A finite comparison at five percent}\label{sec:finite}
In each of $32$ simulated instances with $n=16{,}384$ and $k=128$,
a certified lower count $L_i$ and an affordable count $U_i$ bound
the saving on the represented array:
\[
 1-\frac{U_i}{R_{0,i}}\le 1-\frac{R_{.05,i}}{R_{0,i}}
                         \le 1-\frac{L_i}{R_{0,i}} .
\]
We average these fractions, not the counts. The first row uses
the affordable supporting endpoint and \eqref{eq:cert} with rounding.
The next two add whole-cycle exchanges and then bounded branching
on whether to keep an old match. No case was replaced.

\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Method & Feasible saving & Upper bound on saving\\
\midrule
Supporting price & $29.48\%$ & $30.31\%$\\
With cycle exchanges & $29.88\%$ & $30.31\%$\\
With bounded branching & $30.00\%$ & $30.31\%$\\
\bottomrule
\end{tabular}
\end{center}

These are sample means, rounded to the nearest hundredth, not
confidence limits. The final feasible savings range from $24.62\%$
to $35.58\%$; their mean is $29.999451\ldots\%$, just below $30\%$.
Rounding hides a lower-count improvement from 1303 to 1304 on
instance 4206.

Here $h/H=1.93\ldots$, so the asymptotic separations are absent.
At the automatic fee the real bill exceeded the five percent budget
on all 32 inputs. The mean of $E_f/D_0$ was $14.28\%$, whereas
substituting the observed $\widehat R,\widehat D$ in the leading
term of Section~\ref{sec:automatic} gives $30.71\%$ on average.
The returned automatic plan moved at least $186$ \emph{fewer} rows
than any affordable repair on each input:
$\min_i(L_i-R_{f,i})=186$. This reverses the asymptotic ordering
of the two counts in Section~\ref{sec:switch}.

For the final affordable plan $B$, the mean of $|S_0\cap S_B|/R(B)$
was $87.71\%$. These are returned plans, not necessarily count
minimizers. In the two cases with matching count bounds, 4206 and
4207, the returned minimizers had overlaps $1122/1304$ and
$1212/1338$, respectively. They changed $10.19$ and $10.45$ rows
per failure, close to $h=11.31$ (rounded). Neither the automatic-fee
equivalent nor the vanishing overlap in Section~\ref{sec:switch}
is a finite-size prediction.
Appendix~\ref{app:computation} gives the protocol and replay.

\subsection{Scope and open questions}
The coefficient or limiting law of $R_0/\sqrt{nk}$ remains open.
Long-climb averaging in \eqref{eq:elig} does not justify extrapolation
to bounded $L/H$, nor do we resolve the response to fees at fixed
multiples of $k/n^2$. The certificates apply to deterministic assignments.
The probability results do not cover correlated costs, targeted
failures or repeated repair.

\head{AI-assistance disclosure.}
Under the author's direction, large language models contributed
substantially to the research, including original proof proposals,
computations, drafting, literature searches and adversarial review.
This preprint has not undergone independent human peer review.
\appendix
\section{The finite exponential chart}\label{app:chart}

We derive the finite joint law used in the path arguments. The rooted
coordinates follow Mordant \cite[Lemma~2.1]{Mordant} and their
exponential version in Atashbar \cite[\S18]{Atashbar}. For the
random-root representation we follow \cite{Kenter}; see also
\cite{Tharunekam} for overlapping Ferrers and endpoint laws.

\subsection{Coordinates and volume}
Write $Y$ for the independent rate-one square and $\sigma$ for its
minimizer. Ties lie on finitely many proper hyperplanes.
On each chamber of fixed $\sigma$, alignment $X_{ij}=Y_{i,\sigma(j)}$
is a column permutation onto the positive matrices with unique
optimum the identity. The density is invariant under column
permutations. Thus $\sigma$ is uniform and independent of $X$,
whose density on that set is $n!\exp(-\sum_{ij}X_{ij})$.
Choose an independent uniform physical row as root, called $o$
before and after relabelling.

In raw units let $d_i=X_{ii}$ and give arc $i\to j$, $i\ne j$,
length $X_{ij}-d_i$. Every directed simple cycle has strictly
positive length by comparison with the permutation rotating that
cycle. Thus shortest paths to $o$ exist and are simple; ties between
different simple paths with the same endpoints are null by their
distinct sets of off-diagonal coordinates. Every suffix is shortest,
so their first arcs form a tree $T$ directed into $o$, with parent
$T(i)$ at $i\ne o$. Put $q_i$ equal to minus the distance to $o$,
with $q_o=0$, and set
\[
 a_{ij}=d_i+q_j-q_i,\qquad b_{ij}=X_{ij}-a_{ij}.
\]
Then $b_{ii}=0$, and off the diagonal $b_{ij}\ge0$ by the
shortest-path inequality, with equality exactly on $T$: equality
gives a shortest walk via $j$, which cannot contain a cycle.
The sum of the $b$'s of a permutation is its raw excess by
cancellation of potentials.

For a fixed rooted tree the inverse map is
\[
 X_{ii}=d_i,\qquad X_{i,T(i)}=a_{i,T(i)},\qquad
 X_{ij}=a_{ij}+b_{ij}\quad(i\ne j,\ (i,j)\notin T).
\]
Its domain is exactly $d_i>0$, $a_{i,T(i)}>0$ on the tree and
$b_{ij}>(-a_{ij})_+$ on every other off-diagonal arc. Indeed
these conditions ensure positivity, every cycle pays a positive
$b$ somewhere, and the sole path from $i$ to $o$ of length $-q_i$
is the tree path. Order outputs as displayed and inputs as
$(d,q_{-o},b_{\rm off})$, where the last block excludes the diagonal
and the tree. The derivative is block lower triangular with identity
outer blocks. The middle block represents $q_{T(i)}-q_i$; in
increasing depth order it is triangular with diagonal $-1$.
Thus the absolute Jacobian is one. Translating $b_{ij}$ to
$e_{ij}=b_{ij}-(-a_{ij})_+$ at fixed $(d,q)$ also preserves
volume. With counting measure on $(o,T)$ and Lebesgue measure
in the remaining coordinates the density is
\begin{equation}\label{a:density}
 \frac{n!}{n}e^{-\Lambda(d,q)}
 \prod_i\ind_{\{d_i>0\}}
 \prod_{(i,j)\in T}\ind_{\{a_{ij}>0\}}
 \prod_{(i,j)\,\mathrm{off}}e^{-e_{ij}}\ind_{\{e_{ij}>0\}},
 \qquad \Lambda(d,q)=\sum_{ij}(a_{ij})_+ .
\end{equation}

Pass to $P_i=nd_i$ and $U_i=n(q_i-\bar q)$ with
$\bar q=n^{-1}\sum_iq_i$. On $\sum_i U_i=0$ use Lebesgue measure
in all but one coordinate; the transition between choices of
omitted coordinate has absolute determinant one. The derivative
from $q_{-o}$ to $U_{-o}$ is $nI-\mathbf1\mathbf1^\top$ in
dimension $n-1$, of determinant $n^{n-2}$. Including $P$, the
inverse volume factor is $n^{-(2n-2)}$, independent of $o$.
By absolute continuity we can rank by $U_1>\cdots>U_n$, moving
rows and aligned columns together. The $n!$ chambers contribute
equally since relabelling permutes roots, trees and residual
coordinates as well. The columns with $a_{ij}>0$ in row $i$ form
the prefix $[\kappa_i]$, where
$\kappa_i=\#\{j:U_j>U_i-P_i\}\ge i$.

\subsection{The tree factor and the joint law}
Fix the prefixes. A permitted map $f:[n]\to[n]$ has
$f(i)\le\kappa_i$ everywhere, with loops allowed. A permitted
rooted tree obeys the same restriction at every nonroot.
On any nonempty set $S$ the number of permitted permutations
of $S$ equals the number of orderings of $S$ in which all
consecutive arrows are permitted. Indeed write each cycle starting
with its minimum, order cycles by decreasing minima, and concatenate.
Every new join goes to a smaller label, hence is permitted.
Cut before successive record minima to invert: closing each block
to its minimum is permitted since $\kappa_i\ge i$.
This is the zero-drop Ferrers identity \cite[\S2]{BuhlerGraham}
and the cycle-to-path construction of R\'enyi and Joyal;
see \cite[\S2.2, Lemma~9]{Heilman}.

Apply this operation to the cyclic vertices $S$ of $f$, retaining
all arrows outside $S$. The path runs from a mark to a root
(the last vertex has no outgoing arrow), and all other vertices
lead into this path. Conversely the path from the mark to the root
of any permitted tree determines $S$ and the inverse operation
recovers $f$. This includes a one-vertex path. Consequently
\begin{equation}\label{a:ferrers}
 \#\{(o,T)\text{ permitted}\}=\frac1n\prod_i\kappa_i .
\end{equation}
Independent uniform choices in the prefixes yield a uniform
permitted tree-root pair and an independent uniform mark. Only
arrows at cyclic vertices can have changed.

\begin{proposition}[Finite chart law]\label{prop:chart}
For $n\ge2$ the following draws give the ranked chart, with
exponential laws parametrized by rate.
\begin{enumerate}
\item Draw independent gaps $S_r=U_r-U_{r+1}$ of laws
$\Exp(r(n-r)/n)$, $1\le r<n$, and center $U$.
\item Given $U$, draw the $P_i$ independently with survival,
for $t\ge0$,
\begin{equation}\label{a:payments}
 \Pp(P_i>t\mid U)=e^{-\rho_i(t)},\qquad
 \rho_i(t)=\frac1n\sum_j\big[(t+U_j-U_i)_+-(U_j-U_i)_+\big].
\end{equation}
Each conditional density is at most one. For $i\le v<n$,
$\Pp(\kappa_i>v\mid U)=\exp(-\sum_{r=i}^v rS_r/n)$.
\item Given $(U,P)$ draw a uniform permitted $(o,T)$, with mass
\eqref{eq:joint}.
\item Given $(o,T,U,P)$ draw independent $\xi_{ij}\sim\Exp(1/n)$
off the tree and diagonal. The scaled reduced costs
$n(X_{ij}-X_{ii})+U_i-U_j$ are zero on the diagonal and tree, and
$\xi_{ij}+[U_i-U_j-P_i]_+$ elsewhere.
\end{enumerate}
\end{proposition}

\begin{proof}
The residual statement follows from \eqref{a:density} with
$\xi_{ij}=ne_{ij}$. All permitted pairs have the same density,
so \eqref{a:ferrers} gives \eqref{eq:joint}. Adding and subtracting
the row contributions at payment zero yields
\[
 \Lambda=\frac1n\sum_{i<j}|U_i-U_j|+\sum_i\rho_i(P_i).
\]
After integrating the residuals and summing over trees and roots,
the density on the ranked chamber is therefore
\[
 n!\,\frac{(n-1)!}{n^{n-1}}
 \exp\!\left(-\frac1n\sum_{i<j}|U_i-U_j|\right)
 \prod_i \frac{\kappa_i}{n} e^{-\rho_i(P_i)}
 \qquad(P_i>0).
\]
The derivative of $\rho_i(t)$ off the breakpoints is the fraction
of columns with $U_j>U_i-t$. Thus each payment factor integrates
to one, since $\rho_i(0)=0$ and $\rho_i(\infty)=\infty$.
This proves \eqref{a:payments} and the density bound. Evaluating
at $t=U_i-U_{v+1}$ gives the prefix formula by integrating the
slope $r/n$ over each intervening gap.

Finally $U_i=\sum_{r\ge i}S_r-n^{-1}\sum_{r<n}rS_r$. The map
to $U_1,\ldots,U_{n-1}$ has determinant $1/n$: the upper triangular
matrix of ones on and above the diagonal has determinant one and
inverse sending $\mathbf1$ to the last basis vector, so the rank-one
subtraction multiplies its determinant by $1-(n-1)/n$.
Each gap occurs in $r(n-r)$ pair differences. The resulting density
is the asserted product, since $\prod_{r<n}r(n-r)=((n-1)!)^2$.
\end{proof}

The gap law is also the classical column-deletion spacing theorem
\cite[Theorem~2.4]{NPS}, \cite[Theorem~2]{Wastlund06}.
Indeed, after deleting physical row $o$, let $C_i$ be the optimum
omitting aligned column $i$. Relative to the identity with row $o$
removed, a matching omitting $i\ne o$ decomposes into a path
$i\to o$ and disjoint cycles, with fixed points allowed. Cycles
cannot improve it, so $C_i-C_o=-q_i$. Alignment merely permutes
the deletion costs of the independent rectangular array.
The root was chosen uniformly in physical coordinates,
not in rank coordinates: for example, if $n=2$ and $\kappa_1=1$,
the root must have rank one. A separate independent uniform sample
of physical rows remains uniform conditional on the chart.

\subsection{The comparison walk}

Use the fresh walk of Section~\ref{sec:selection}, with kernel $K$,
scores $s_i$ and weights $w_i$. Each step draws a new payment
and then a parent in its prefix, even on revisits.
The prefix survival formula gives
$\Pp(\kappa_i\ge j\mid U)=w_{\max(i,j)}/w_i$.
For $i\le j$, given $\kappa_i\ge j$ its conditional law is that
of $\kappa_j$, by division of the tails. The prefix lengths are
stochastically increasing in rank, so the scores decrease. Hence
\begin{equation}\label{a:kernel}
 K(i,j)=\frac{w_{\max(i,j)}}{w_i}s_{\max(i,j)},\qquad
 \frac{w_j}{n}\le K(i,j)\le\min(s_i,s_j),\qquad s_j\ge1/n .
\end{equation}
Thus $w_i K(i,j)=w_j K(j,i)$ and $\pi_i=w_i/(n\mu)$ is stationary.
Subtract the common mass $\mu\pi$ from each row. For $\mu<1$
the remainder divided by $1-\mu$ is stochastic, giving the
total variation contraction in Section~\ref{sec:selection}.
For $\mu=1$ all rows equal $\pi$.

Put $z_r=r(n-r)S_r/n$, independent unit exponentials. Then
$w_j=\exp(-\sum_{r<j}z_r/(n-r))$, so $w_2,\ldots,w_n$ are
distributed as decreasing order statistics of $n-1$ independent
uniforms. Indeed successive gaps of the increasing order statistics
of independent unit exponentials have rates equal to the remaining
sample sizes, by memorylessness; exponentiating their negatives
gives the assertion. Likewise
$L_i^*=\sum_{r=i}^{n-1}z_r/r$ are decreasing order statistics of
$n-1$ unit exponentials with a zero appended. Summation by parts
and $1-e^{-x}\le x$ give
\begin{align*}
 s_i&=\frac1n+\sum_{v=i}^{n-1}
       \frac{\Pp(\kappa_i\le v\mid U)}{v(v+1)}
 \le\frac1n+\sum_{r=i}^{n-1}\frac{z_r}{n-r}
                     \left(\frac1r-\frac1n\right)
 =\frac{1+L_i^*}{n}.
\end{align*}
In particular for all fixed $a,b\ge1$,
\begin{equation}\label{a:moments}
 \sup_{n\ge2}\E\left[\left(\frac1n\sum_i(ns_i)^a\right)^b
                  +\mu^{-b}\right]<\infty .
\end{equation}
For the scores use Jensen and the order statistics. For $n>b$,
the geometric mean gives $\mu^{-b}\le\exp((b/n)\sum_{r<n}z_r)$,
of expectation $(1-b/n)^{-(n-1)}$; for bounded $n$ use $\mu\ge1/n$.

For use after a change of measure we record a stronger tail estimate.
For fixed $\eta>0$, $h\to\infty$, $h\le\sqrt n$, and
$T_*=10\log(eh)$, outside probability $C_\eta e^{-c_\eta n/h}$
one has
\begin{equation}\label{a:good}
 \max_i|w_i-(1-i/n)|\le\eta,\qquad
 \sum_{ns_i>T_*}s_i\le h^{-1},\qquad
 \sum_{ns_i\le T_*}s_i^2\le C/n .
\end{equation}
For the first bound apply the binomial Hoeffding inequality at
the two proposed cutoffs for each uniform order statistic and
sum over ranks, at cost $O(n e^{-c_\eta n})$. For the other two,
the sorted domination above bounds the corresponding sums after
rescaling by sums of the increasing functions
$Z\ind_{\{Z>T_*\}}$ and $\min(Z,T_*)^2$ of $n$ independent copies
of $Z=1+\Exp(1)$ (replace the appended one by an extra sample).
Since $\E\exp(Z\ind_{\{Z>T_*\}}/2)\le1+C e^{-T_*/2}$,
the first sum exceeds $n/h$ with probability at most
$\exp(-n/(2h)+Cn e^{-T_*/2})$. For the second use Hoeffding
at a fixed margin above $\E Z^2$, giving $e^{-c n/T_*^4}$.
Both bounds suffice. For small fixed $\eta$, \eqref{a:good}
implies $\mu\ge1/3$ for large $n$.

\subsection{Single-pair quotes and a fresh assignment}

\begin{lemma}[Translation and tails]\label{lem:quote}
For an independent uniform physical row let $P$ be its scaled
winning payment and $G$ its scaled single-ban quote. For $x\ge0$,
\begin{align*}
 \Pp(G>x)&=e^{x/n}\Pp(P>x), &\Pp(G\le x)&\le x,\\
 \Pp(P>x)&\le 2e^{-x/2}, &\Pp(G>x)&\le 2e^{-x/4}\quad(n\ge4).
\end{align*}
If $\mathsf C_n$ denotes the raw minimum, then
$\E G=\E\mathsf C_n+O(1/n)=\sum_{j=1}^n j^{-2}+O(1/n)$.
\end{lemma}
\begin{proof}
Fix the physical row and work on each chamber of the original
optimizer. Raising its winning cell by $x/n$ preserves the winner
on $\{G>x\}$: competitors using the cell pay the same increase,
and all others were more than $x/n$ behind. The image is precisely
$\{P>x\}$ up to null ties, since lowering that cell back only
helps the winner. Translation multiplies the density by $e^{-x/n}$
and has unit Jacobian. The row minimum scaled by $n$ has law
$\Exp(1)$ and is at most $P$, giving the lower-tail bound for $G$.

For the other tail,
\[
 \rho_i(x)\ge x-\frac1n\sum_{j>i}(U_i-U_j)=x-L_i^* .
\]
Averaging over the uniform rank, the event $L_i^*>x/2$ has
probability at most $e^{-x/2}$ by the order statistics. Else
\eqref{a:payments} gives the same upper bound on the conditional
payment tail. Translation gives the quote bound. Finally
$\E P=\E\mathsf C_n$ by averaging payments; integration using
$e^{x/n}-1\le (x/n)e^{x/n}$ gives the stated error. The exact
mean is the exponential assignment formula \cite{NPS}.
\end{proof}

\begin{lemma}[Radial Gamma domination, Atashbar
{\cite[\S18, Proposition~18]{Atashbar}}]\label{lem:radial}
For a fresh $m\times m$ independent rate-one square,
$m\mathsf C_m$ is stochastically dominated by
$\mathrm{Gamma}(2m-1,1)$ (shape, rate). In particular
$\Pp(\mathsf C_m>3)\le e^{-0.18m}$.
\end{lemma}
\begin{proof}
For $m=1$ the domination is equality. Otherwise fix a physical
root and integrate out the residuals in \eqref{a:density} with
$n=m$. The density in $x=(d,q_{-o})$, $d>0$, is proportional to
$N(x)e^{-\Lambda(x)}$, where $N$ counts permitted trees at that
root. Positive scaling preserves $N$, and $\Lambda$ is homogeneous
of degree one with $\Lambda(x)\ge\sum_{ij}a_{ij}=m\sum_i d_i$.
Write $r=\sum_i d_i=\mathsf C_m$ and $\hat x=x/r$.
In coordinates $r,\hat d_1,\ldots,\hat d_{m-1},\hat q_{-o}$,
the absolute Jacobian is $r^{2m-2}$: factor $r$ from each shape
column and add the first $m-1$ payment rows to the last, leaving
there only a one in the radial column. Thus given the shape,
$r$ has Gamma law with shape $2m-1$ and rate
$\Lambda(\hat x)\ge m$. Mixing preserves the domination.
The exponential moment at $1/3$ gives the tail bound
$e^{-m}(3/2)^{2m-1}\le e^{-0.18m}$.
\end{proof}

\section{A supply of disjoint tree paths}\label{app:regions}

The following version of the path sampling argument of \cite{Kenter}
uses probes of a fixed maximum length. This lets us control collisions
by counting exposed labels, without tracking their scores.

Write $J=[\lfloor n/3\rfloor]$ and $J'=[\lfloor 2n/3\rfloor]\setminus J$.
Call a label an exit candidate if its prefix has length at least
$\lceil n/3\rceil$. Define the event of good potentials by
\[
 \mathcal D=\left\{\max_j |w_j-(1-j/n)|\le 1/20,\qquad
                         n\sum_j s_j^2\le 10\right\}.
\]
Then $\Pp(\mathcal D^c)=O(n^{-3})$. Indeed, the uniform order statistics
in Appendix~\ref{app:chart} give the first condition except with
probability $O(ne^{-cn})$, by binomial concentration at the two
thresholds for each rank. For the second, the sum of $(ns_j-1)^2$
is dominated by a sum of $n-1$ independent squared unit exponentials.
Truncate each square at $16\log^2 n$, at exceptional cost at most
$n^{-3}$. The truncated variables have means at most two and second
moments at most $24$, so Bernstein's inequality bounds the probability
that their sum exceeds $3n$ by $\exp(-cn/\log^2 n)$. Now use
$(ns_j)^2\le 2+2(ns_j-1)^2$.
On $\mathcal D$ we have $\sum_j s_j\le\sqrt{10}$,
$\sum_{j\in J}w_j,\sum_{j\in J'}w_j\ge cn$ and $\mu\ge c$.
In fact, for large $n$ a draw from any row of $K$ hits $J$ with
probability at least $1/6$, by the lower bound $K(i,j)\ge w_j/n$.
Each fresh row, whatever its index, is an exit candidate with
probability at least $w_{\lceil n/3\rceil}\ge1/2$.

\begin{lemma}[Disjoint regions]\label{lem:regions}
Let $s\ge64$ be a multiple of $16$ and $M=n/s^2$ be sufficiently large.
Conditionally on any $U$ in $\mathcal D$, except with probability
at most $C\exp(-cM)$, the tree contains at least $cM$ pairwise
vertex-disjoint regions. Each has at least $cs^2$ entrances in $J$
and at least $cs$ exits that are exit candidates. From every entrance
the tree leads to every exit of its region along a path inside that
region. The regions can be chosen before revealing any residual clocks.
\end{lemma}

\begin{proof}
Fix $U$ as stated. Initially work in the independent map of
Appendix~\ref{app:chart}, denoted by $f$. Reveal a row's prefix
and image together at its first query. An unrestricted walk instead
uses a fresh row packet even at a repeat. The two explorations agree
up to the first repeated or previously exposed label.

\paragraph{Walk bounds.}
For an unrestricted walk $(V_i)_{i\ge0}$ starting uniformly on $[n]$
or on $J$, uniformly in times $i<j$ and ranks $v$,
\begin{equation}\label{r:walk}
 \Pp(V_i=v)\le C/n,\qquad \Pp(V_i=V_j)\le C/n,\qquad
 \Pp(V_0,\ldots,V_{m-1}\text{ distinct})\le C e^{-cm^2/n}.
\end{equation}
Indeed $K(u,v)\le\min(s_u,s_v)$ gives the first-step bound from
$\sum_u s_u\le C$, and $(K^2)(u,v)\le\sum_a s_a^2\le C/n$
handles every subsequent step and every lag at least two.
At lag one average $K(u,u)\le s_u$ against the marginal.
For distinctness, except at cost $Ce^{-cm}$ the first half has at
least $cm$ visits to $J$ by the conditional binomial lower tail.
If distinct, these labels then have total weight at least $cm$,
so each remaining step hits them with probability at least $cm/n$.
This proves the last bound for $m\le n$; it is automatic for $m>n$.
The distinctness proof works even from an arbitrary starting law
by ignoring the first label in the visit count.
Here and below conditional binomial tails follow by iterating the
one-step exponential moment bound for indicators with conditional
success probabilities bounded below or above.

In particular, starting afresh with either uniform law, the chance of
visiting a given set of $a$ labels or repeating a label in at most
$s$ transitions is bounded by
\begin{equation}\label{r:collision}
 C(sa+s^2)/n.
\end{equation}
This holds also with the set fixed by the history before the walk.

\paragraph{Sampling paths.}
Fix a sufficiently small absolute $\delta>0$. Make
$N=\lfloor\delta M\rfloor$ attempts, each starting independently and
uniformly on $[n]$. Follow the map for $s$ vertices numbered
$0,\ldots,s-1$, stopping on any previously seen vertex, including
one seen in this attempt. Freeze all visited labels, even on failed
attempts and including unqueried terminals. Let $D$ denote the
resulting frozen set after all attempts. At each attempt the probability
of a collision is at most $C(\delta+1/M)$ by \eqref{r:collision},
since at most $Ns$ labels were previously frozen.

Keep a completed path if its first $s/2$ vertices, called targets,
include at least $s/48$ labels in $J$, and the vertices at indices
$s/2,\ldots,3s/4-1$ include at least $s/32$ exit candidates.
In the unrestricted walk the two shortages have combined probability
at most
\[
 \exp\{-9s/(32\cdot12)\}+\exp\{-9s/(32\cdot8)\}<1/2 .
\]
Indeed each count is tested at a quarter of its lower mean bound;
for the first test reveal packets jointly and for the second test
reveal the prefix before its image. These are separate estimates
before imposing collision avoidance. Thus the conditional probability
of keeping a path is at least $1/4$ for small $\delta$ and large $M$.
Except at cost $Ce^{-cM}$ we obtain at least $m=\lfloor N/8\rfloor$
kept paths. Use the first $m$. Each target set has total $w$-weight
at least $cs$.

\paragraph{Feeding the paths.}
The basin of a selected path is the set of starts in $J\setminus D$
whose first visit to $D$ under $f$ is in that path's target set.
These basins are disjoint. Given the sampling history, but not the
remaining map, launch $N$ further independent uniform starts in $J$.
Follow each for at most $s$ transitions, stopping on $D$, any label
visited by an earlier probe, or a repeat. Again count unqueried
terminals as visited. A hit counts only if the probe reaches a target
of a selected path not yet hit, directly from outside $D$.

Until $m/2$ paths have been hit, each probe has conditional probability
at least $c m s^2/n$ of a new hit. Indeed there are at most
$Ns+N(s+1)$ excluded labels at launch. By \eqref{r:collision}, reducing
$\delta$ if necessary, each of the $s$ transitions is attempted with
probability at least $1/2$ given the pre-launch history. Given the
history just before any attempted transition, its fresh row has
probability at least $cms/n$ of hitting the remaining targets.
Sum over the disjoint possible hit times. Since $m/M$ is bounded
below by a positive constant, the conditional binomial lower tail
(padding with successes after the stopping threshold) gives at least
$\beta M$ distinct paths hit except at cost $Ce^{-cM}$, for some
absolute $\beta>0$ chosen with $\beta M<m/2$.

Now condition instead on the whole map and the sampling history,
not on the probe outcomes. Call a basin small if it contains fewer
than $\epsilon s^2$ labels. The number of launches in small basins
is binomial with parameter at most $m\epsilon s^2/|J|\le C\epsilon$.
For sufficiently small fixed $\epsilon$ its probability of reaching
$\beta M/2$ is at most $Ce^{-cM}$. Each counted hit certifies basin
membership of its launch. Averaging this second bound and taking a
union bound with the first shows that at least $\beta M/2$ paths
have nonsmall basins, outside the stated errors. No conditional
independence of the basin sizes is needed.

\paragraph{Passing to the tree.}
Use the map-to-tree coupling at \eqref{a:ferrers}, which
cuts or changes one outgoing arrow per cycle and preserves the prefixes.
Discard a path if a changed arrow has tail at one of its indices
$0,\ldots,3s/4-1$, or is traversed from one of its basin starts
up to and including the step into $D$. In the first case the cycle
contains the remaining distinct vertices of the sampled path, and
in the second it reaches a target and then follows that path.
Thus in both cases its length is at least $s/4$. Each cut discards
at most one path: inside $D$ use disjointness, and outside $D$ use
uniqueness of the first visit to $D$ along the forward orbit.

We bound the number of such long cycles given $U$ alone, without
conditioning on either sampling stage. Put $B=\sum_j s_j$.
The expected number of cycles of length $\ell$ is at most
\[
 \frac B\ell\,\Pp_{s_\cdot/B}(V_0,\ldots,V_{\ell-1}
                         \text{ distinct})
 \le \frac C\ell e^{-c\ell^2/n}.
\]
Indeed, sum the transition products over ordered distinct labels,
bound the closing transition to $v$ by $s_v$, and divide by the
number of starting positions. The subscript denotes the initial
law of the unrestricted walk. Summing over $\ell\ge s/4$ gives
at most $C(1+\log M)$ by splitting at $\sqrt n$ and integrating
the decreasing tail. Distinct cycles in a map must be disjoint,
and specified disjoint cycles use independent rows. Consequently
the expected number of unordered collections of $q$ long cycles
is at most $[C(1+\log M)]^q/q!$, by dropping the disjointness
restriction in the sum of products. For $q=\lceil\beta M/4\rceil$
this is at most $Ce^{-cM}$. A union bound therefore leaves at least
$\beta M/4$ surviving paths with nonsmall basins.

Take the basin labels as entrances and the indicated exit candidates
as exits. Include in each region the routes up to the first visit to
$D$ and the sampled segment through its last exit. Two such routes
cannot meet outside $D$ for different paths, since they would share
their first frozen label. Inside $D$ the sampled segments are disjoint.
All required arrows survive, proving the claimed reachability.
The map, auxiliary starts and coupling can all be sampled before the
residuals; alternatively, once existence is established, choose the
first admissible collection in a fixed ordering from the tree and
prefixes alone.
\end{proof}

\head{Eligibility on actual tree paths.}
Here is a check on \eqref{eq:elig} that is not needed for the
selection argument. Start at a uniform rank, take $t$ tree steps
and try an independent uniform destination from the endpoint.
Count a path ending before step $t$ as a failure. Given the chart,
the success probability is
\[
 A_t=\frac1{n^2}\sum_{i:\,\operatorname{depth}_T(i)\ge t}
                         \kappa_{T^t(i)} .
\]
For deterministic $1\ll t\ll\sqrt n$, we have $A_t\pto 2/3$.
The uniform start matters; this is not a statement about a path
selected by an optimizer.

Indeed fix $U\in\mathcal D$. Couple a fresh walk to the independent
map up to its first repeat. A vertex among the first $t+1$ positions
can be cyclic only if the first repeat returns to one of those
positions. Put $M=(\sqrt n/(t+1))^{1/2}$. On this event either
there is no repeat in the first $\lceil M\sqrt n\rceil$ steps,
or two positions in that range agree, the earlier at most $t$.
By \eqref{r:walk} the sum of these probabilities is at most
$Ce^{-cM^2}+CM(t+1)/\sqrt n=o(1)$. Only cyclic vertices can have
their arrows changed or removed in the map-to-tree bijection.
Consequently, except with probability $o(1)$, the first $t$
steps and the endpoint prefix agree with the fresh experiment.
We bound the probability of disagreement, not the law of a
packet conditional on agreement.

For two independent starts in the same chart couple to two fresh
walks, independent given $U$, up to their first common label or
repeat through position $t$. The extra intersection probability is
$O((t+1)^2/n)$ by the marginal bound in \eqref{r:walk}. Apply the
cyclic-vertex estimate to each map path separately. Hence the first
two conditional moments of $A_t$ differ by $o(1)$ from the first
two powers of the fresh success probability. By \eqref{eq:walk}
this probability differs from the stationary mean in
\eqref{eq:elig} by at most $(1-\mu)^t$. That mean tends in
probability to $2/3$ by \eqref{a:good} with arbitrarily small
tolerance. Boundedness and $\Pp(\mathcal D^c)=o(1)$ give the claim.

\section{Discounts between failed labels}\label{app:discount}

All costs here are scaled by $n$. Use the independent uniform physical
root of Proposition~\ref{prop:chart}. Write
\[
 H_g(v)=G_g-d(v,g),\qquad
 \ell_g(v)=\text{number of edges of the shortest path from $v$ to $g$}.
\]
Use the empty path for $v=g$. Shortest simple paths are unique almost
surely: for fixed alignment the difference of two distinct path costs
with the same endpoints is a nonzero linear form in continuous entries.
Write $\operatorname{dep}(g)$ for the tree distance from $g$ to the root.

\begin{lemma}[Directional saving]\label{lem:direction}
For independent uniform labels $v,g$, independent also of the rooted
array, and $x>0$, for all sufficiently large $n$,
\begin{equation}\label{b:direction}
 \Pp\{H_g(v)>x\}\le
 \min\left\{1,\frac{C e^{-cx}}{n x\min(x,1)}\right\}.
\end{equation}
For $0<x\le1$, $a=1/x$ and $A\ge1$,
\begin{equation}\label{b:long}
 \Pp\{H_g(v)>x,\ \ell_g(v)>Aa,\ \operatorname{dep}(g)>Aa\}
 \le \frac{a^2}{n}\{\epsilon(A)+O(n^{-1/2})\},
 \qquad \epsilon(A)\longrightarrow0 .
\end{equation}
Both bounds apply with adjusted constants to a uniform distinct pair.
\end{lemma}

The idea is to raise one payment until the large discount becomes
visible on a tree path. A vertex deep inside that path is unlikely
to have a large quote: it can leave for free in one direction and
return cheaply through a branch on the other side. We prove the
path estimates first. The scale $a=1/\min(x,1)$ below is local to
this appendix.

\subsection{A uniform path and its branches}

Let $\mathcal P$ be the path from an independent uniform tip to the
root, in that order, and $Y_i=P_i e^{P_i/n}$. A position is specified
by its edge distance from either designated end. Missing positions
and the root contribute zero to all positioned payment tests.
Use the good potential event $\mathcal D$ of Lemma~\ref{lem:regions};
on it we use
\[
 \sum_i s_i\le C,\qquad \sum_i s_i^2\le C/n,\qquad
 \mu\ge c,\qquad \sum_{i\in J} w_i\ge cn
\]
for each of the first and middle thirds $J$ of the ranks. Its
exception has probability $O(n^{-3})$.

\begin{lemma}[Positioned payments]\label{b:position}
At any specified position $g$, $\E Y_g^q\le C_q$ for each fixed
$q\ge1$ and sufficiently large $n$. Test the position $d$ edges from
a designated end only if its distance from the other end is at least
$d$; denote this presence event, excluding the root, by $E_d$. Then
\begin{align}
 \Pp(\mathcal D,E_d,G_g\ge x/4)
   &\le C e^{-c\sqrt{d/a}},\label{b:interior}\\
 \E\big[\mathbf1_{\mathcal D\cap E_d}
   Y_g(Z+2P_g)\mathbf1_{\{P_g\ge x/2,\ G_g\ge x/4\}}\big]
   &\le C e^{-cx-c\sqrt{d/a}},\label{b:positionweight}
\end{align}
where $Z\ge0$ may be dependent and $\E Z^4\le C_0$, with constants
allowed to depend on $C_0$. In particular, without restricting potentials,
\begin{equation}\label{b:weighted}
 \E\sum_{g\in\mathcal P\setminus\{o\}}
 Y_g(Z+2P_g)\mathbf1_{\{P_g\ge x/2,\ G_g\ge x/4\}}
 \le C a e^{-cx}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Path measure.}
Given $U$, sum over paths of $m$ vertices by drawing a fresh $K$ walk
of that size from a uniform start. At each nonfinal position draw
the payment and parent jointly, resampling even on a repeat. Retain
only distinct paths, multiply by $n s_{\rm end}$, and require the
independent outside rows to form a forest leading into the path.
Indeed the factor at the root is $n/\kappa_o$ integrated against its
payment law; at other vertices the packet already includes the parent
probability. This computes the path marginal; if the root payment
is needed it has the corresponding tilted law.

Write $X_{\mathcal P}=\sum_{i\in\mathcal P}s_i$. Completion costs
at most $C X_{\mathcal P}$ in probability on $\mathcal D$. More
precisely, after exposing outside arrows, add to $X_{\mathcal P}$
only the scores of the exposed rows already leading into $\mathcal P$,
obtaining $X_*$. Then completion has probability at most $C X_*$.
Indeed discard exposed cycles and contract the forest, taking
the path end as the specified root. Its component consists precisely
of the path and the rows already attached to it. The probability
that the other terminals lead to that component is $\tau_a$ for
the specified root $a$, at most $X_*/\mu$ by \eqref{eq:regeneration}
in Lemma~\ref{lem:completion}. Here the root is fixed as the path end,
so neither the factor $n/m$ nor a sum over possible roots is used.
The root payment was integrated separately above.

By \eqref{r:walk}, on $\mathcal D$ fresh walk marginals are
bounded by $C/n$, and distinctness has probability at most
$C e^{-cm^2/n}$. Thus $n s_{\rm end}$ and $(n/m)X_{\mathcal P}$
(summing with multiplicity on unrestricted walks) have bounded
fixed moments after averaging over good $U$, by Jensen and
\eqref{a:moments}. A specified nonfinal payment has an exponential
tail under this same subprobability measure: the rank is chosen
before drawing its packet, so use the uniform rank average of
Lemma~\ref{lem:quote}. Consequently the mass at size $m$ on good potentials is at most
\begin{equation}\label{b:pathmass}
 C(m/n)e^{-cm^2/n}.
\end{equation}
By H\"older the same estimate with changed constants holds with
any fixed power of a positioned $Y_g$ for sufficiently large $n$;
a further walk test of probability $Ce^{-u}$ supplies another
factor $C e^{-c u}$. These bounds are summable in $m$; in particular
$\Pp(|\mathcal P|\le l,\mathcal D)\le C l^2/n$. On bad potentials
bound a positioned power by the sum over all $n$ labels and apply
Cauchy--Schwarz to each uniform-label average with the payment tail.
This adds $O_q(n^{-1/2})$ and proves the moment assertion.

\emph{A branch entering before the tested vertex.}
Put $z=d/a$. We may take $z$ larger than an absolute constant and
$m^2/n\le\delta\sqrt z$ for a small fixed $\delta>0$: other sizes
contribute at most $C e^{-c\delta\sqrt z}$ by \eqref{b:pathmass}.
Let $I$ be the $d$ vertices just before $g$. Their total $w$ is at
least $cd$, and among the $d$ vertices just after $g$ there are
at least $cd$ nonroot exits with $\kappa_i\ge\lceil n/3\rceil$,
except for walk error $C e^{-cd}$. Use conditional Chernoff for
each segment, testing middle-third ranks for exits and omitting
the root. Set
\[
 b_0=\lfloor d/\sqrt z\rfloor,\qquad
 N_0=\lfloor\delta n/b_0^2\rfloor .
\]
Then $mb_0/n\le\delta$, $b_0^2/n\le\delta/\sqrt z$.
We claim that at least $c d b_0$ first-third labels outside the path
first hit it in $I$, except at total cost $C e^{-c\sqrt z}$ in
probability.

Fix the path and use independent outside rows, not yet conditioned
to complete. Launch $N_0$ probes from independent uniform first-third
starts. Try up to $b_0$ fresh transitions, stopping on the path,
any earlier visited label, or a repeat. Freeze even unqueried
terminals of truncated misses. Count a success only on a direct
first hit into $I$ from outside the path. Before each launch the
excluded set has size at most $m+N_0(b_0+1)$. By \eqref{r:collision},
given the pre-launch history, the chance of stopping before any
specified step is at most $C[b_0(m+N_0(b_0+1))+b_0^2]/n<1/2$
for small $\delta$. Given the history just before a fresh step,
it hits $I$ with probability at least $cd/n$. Summing disjoint
first hits gives conditional success probability at least
$c b_0 d/n$ per launch. Thus fewer than $c N_0 b_0 d/n$ successes, reducing $c$,
costs $C e^{-cd/b_0}$ by the adapted binomial lower tail. Conversely,
given the entire map, successes are bounded by the number of independent
starts in its actual first-hit basin. For basin size below $c'd b_0$
with $c'$ small, the opposite tail to the same threshold costs
$C e^{-cd/b_0}$ by binomial Chernoff.

For the latter tail we may simply multiply by the original completion
bound $C X_{\mathcal P}$. For the former we need to retain this small
factor through the probes. Track $X_*$ as above, initially
$X_{\mathcal P}$. An increment can occur only by hitting the path
or an attached row; previously unattached chains end in frozen
terminals or cycles and cannot newly attach. Given the pre-probe
history $\mathcal H$, let $\Sigma_t$ be the score sum on the fresh
prefix through the tail of step $t$, zero if the probe stopped
earlier. It is known before the packet at that tail is opened.
At that point the conditional chance of attachment is at most
$X_*$. For $q=1,2$ the unrestricted walk bounds give
$\E[\Sigma_t^q\mid\mathcal H]\le C(t/n)^q$ by the marginal and score
bounds. Only a first attachment can contribute, so
\[
 \E[(\Delta X_*)^q\mid\mathcal H]
 \le X_*\sum_{t=1}^{b_0}\E[\Sigma_t^q\mid\mathcal H]
 \le C X_* b_0^{q+1}/n^q .
\]
Here and below an exposed cycle may simply be retained as a dead
component with zero completion probability. Since $X_*\ge m/n\ge b_0/n$,
the conditional second moment grows by a factor at most
$1+C b_0^2/n$ per probe. Thus the final second moment is at most
$C X_{\mathcal P}^2$. Cauchy--Schwarz and the refined completion
bound charge $C X_{\mathcal P}e^{-cd/b_0}$ for the low count.
Summing the path weights proves the claim.

\emph{Reaching many exits and returning.}
Start with $cd$ high-prefix exits ($\kappa_i\ge\lceil n/3\rceil$)
reachable by nonempty tree paths from $g$. Choose a multiple of 16,
$s_*\in[D_*a,2D_*a]$, with $D_*$ a large absolute constant. Let
$s_0$ be its largest dyadic multiple below $\sqrt{n/\sqrt z}$;
this exists for large $z$ since $n\ge d^2/(\delta\sqrt z)$.
At successive halvings from $s_0$ to $s_*$ use Lemma~\ref{lem:regions}:
at least $c_0n/s^2$ disjoint regions at scale $s$, each with
$c_0s^2$ first-third entrances leading by tree steps to each of
$c_0s$ high-prefix exits. The structural errors on $\mathcal D$
sum to at most $\sum_s Ce^{-cn/s^2}\le Ce^{-c\sqrt z}$,
since $n/s_0^2\ge\sqrt z$ and the exponent quadruples each step.
The list depends only on $n,d,a$; charge this exception without
conditioning on a selected path or its branches.

Given structure, split eligible residuals into minima of independent
exponentials with rates equal to fractions of $1/n$, including an
unused remainder. Coincidences and tree arrows are free. Reserve
fraction $\eta$ and price $\eta/a$ each for the initial and final
links. At each subsequent scale $s$ use fresh fraction
$\eta(a/s)^{1/4}$ and price $\eta a^{-1}(a/s)^{1/2}$.
Take $\eta$ small so the geometric sums including both reserved
links fit within one in fraction and $1/(8a)$ in price.

There are at least $cds_0^2$ eligible cells from the initial exits
to any one region at scale $s_0$. Its miss probability is at most
$\exp(-cds_0^2/(na))\le e^{-c\sqrt z}$. Markov's inequality on the
missed fraction gives half the regions except at cost
$2e^{-c\sqrt z}$, hence at least
$c_1n/s_0$ distinct reachable exits. At the next scale $s$ there
are at least $c_1n/(2s)$ exits to start from. The miss probability
per region is now at most $\exp(-c(s/a)^{1/4})$, below $1/8$
for large $D_*$. Given earlier pools, different regions use disjoint
cells. Failure to reach half costs $Ce^{-cn/s^2}$ by Chernoff,
summable to $Ce^{-c\sqrt z}$. Iteration gives $cn/a$ reachable
exits before the final pool. Linking these to the $cdb_0$ basin
labels misses all with probability at most $\exp(-cdb_0/a^2)$.
A hit gives a walk leaving $g$ along the tree and returning via $I$
for at most $1/(8a)<x/4$. Stop at first return and erase interior
loops to obtain a nontrivial cycle. No disjointness between scales
or from the original path is needed. This proves \eqref{b:interior}.

The path-mass argument also gives an exponential tail on $\mathcal D$
for a positioned payment by the further walk test $P_g\ge x/2$.
H\"older with the moments and \eqref{b:interior} gives
\eqref{b:positionweight}. At most two positions have smaller endpoint
distance $d$ and $\sum_{d\ge0}e^{-c\sqrt{d/a}}\le Ca$.
On bad potentials bound the sum by all labels. For a uniform
label $i$ apply H\"older with exponents $2,4,8,8$ to
$\mathbf1_{\mathcal D^c},Z+2P_i,Y_i,\mathbf1_{\{P_i\ge x/2\}}$.
The probability of bad potentials is $O(n^{-3})$, so multiplication
by $n$ gives $O(n^{-1/2}e^{-cx})$ for sufficiently large $n$.
This proves \eqref{b:weighted}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:direction}]
Coincidences $g=v$ or $g=o$ contribute $O(e^{-cx}/n)$ by
Lemma~\ref{lem:quote}, since the physical root is independent of the
quotes. Otherwise, on $H_g(v)>x$, raise the winning payment at $g$
by any $t\in[G_g-x/2,G_g-x/4]$. The optimum persists and the new
quote is $G_g-t\ge x/4$. In the old reduced coordinates the outgoing
off-diagonal costs at $g$ fall by $t$. The shortest $v$-to-$g$ path
followed by the free $g$-to-root path now costs $d(v,g)-t<0$;
paths avoiding $g$ cost at least zero. The concatenation is simple:
an overlap would have given an old nontrivial return at $g$ of cost
at most $d(v,g)<G_g$. It remains shortest among simple paths through
$g$, since all receive the same decrease. Recentring does not change
shortest routes. Thus in the image $g$ is on the new path with
endpoint distances exactly $\ell_g(v)$ and $\operatorname{dep}(g)$.

Keep physical labels fixed and rerank only after translating. Integrate
over $t$; for each fixed $t$ the map has unit Jacobian and is injective
because the image winner identifies the changed cell. The inverse
density factor is $e^{t/n}$, and in the image $x/2\le t\le P_g$.
Dropping inverse constraints and averaging the independent label $g$
therefore bounds the noncoincidence contribution by
\[
 \frac4{nx}\E\sum_{g\in\mathcal P\setminus\{o\}}
 Y_g\mathbf1_{\{P_g\ge x/2,\ G_g\ge x/4\}} .
\]
Use \eqref{b:weighted} with $Z=1$. For \eqref{b:long} there are
no coincidences, and only smaller endpoint distances $d>Aa$ occur.
The sum of \eqref{b:positionweight} there is at most $a\epsilon(A)$;
the bad-potential term is $O(n^{-1/2})$ before the prefactor.
Conditioning on distinctness costs at most a factor two.
\end{proof}

\subsection{Several tips in the same tree}

For the high-probability bound take $k\to\infty$, $x=b/h$, $a=1/x$
with $b\ge1$ fixed. Thus $a\to\infty$ and $a=o(\sqrt n)$. Fix
$r\ge1$ and $A\ge1$. Constants in the leading bounds below are
absolute, independent of $r,A,b$; errors may depend on these parameters.

\begin{lemma}\label{b:product}
For $r$ independent uniform tips $v_i$, write $g_i$ for the vertex
$d_i$ edges from $v_i$ on its path to the common root. Uniformly for
integers $0\le d_i\le Aa$, with the same zero convention as before,
\begin{equation}\label{b:producteq}
 \E\prod_{i=1}^r
 \left(Y_{g_i}\mathbf1_{\{G_{g_i}\ge1/(4a)\}}\right)
 \le C^r\exp\left(-c\sum_i d_i/a\right)+o_{r,A,b}(1).
\end{equation}
\end{lemma}

\begin{proof}
Set $m=\lfloor\sqrt{a\sqrt n}\rfloor$. Conditional on $U$ generate
the independent row map, drawing payments and parents jointly.
Couple it to the tree as in Proposition~\ref{prop:chart}, changing
arrows only at cyclic vertices. Generate residuals after conversion.
Draw the tips as uniform ranks independently of the entire chart.
With probability tending to one the first $m$ vertices from each tip
are disjoint, distinct and noncyclic. Indeed fresh independent walks
couple up to repeats, which cost $O_r(m^2/n)$ on $\mathcal D$ by
the marginal and lag estimates above. For a single tip the probability
of no repeat by $B\sqrt n$ steps is at most $Ce^{-cB^2}$ for fixed
$B$; a first repeat into its first $m$ vertices by then costs
$O(Bm/\sqrt n)$ by summing the lag bounds. Take $n$ first and then
$B\to\infty$. Thus the prefixes persist in the tree. Any event of
probability $o(1)$ costs $o(1)$ in \eqref{b:producteq} by H\"older
with the single-position $2r$-th moments.

For the leading term, on typical $U$ independent unrestricted prefixes
satisfy $\E[\prod_i Y_{g_i}\mid U]\le C^r$, where here payments
are from fresh packets. Indeed each rank marginal is at most $C/n$.
At rank $j$ the payment is dominated given $U$ by $L_j^*+\Exp(1)$
with $L_j^*=n^{-1}\sum_{t>j}(U_j-U_t)$ by Lemma~\ref{lem:quote}.
The $L_j^*$ are ordered unit exponentials with a zero appended, so
$\max L_j^*\le\log^2 n$ and $\sum L_j^*\le2n$ with probability
tending to one. On these events averaging $P_j e^{P_j/n}$ over
the packet and uniform ranks gives an absolute bound. Here $Aa<m/2$
eventually, so all tested packets are drawn within the prefixes.
We first intersect with successful coupling and then drop that
restriction, not condition on it.

Ignore indices with $d_i<a$ for the exponential factor, at cost
at most $e^{cr}$. For the others let $I_i$ be the $d_i$ vertices
preceding $g_i$ and $I$ their union. Put $D=\sum_{i:d_i\ge a}d_i$.
If $D=0$ the product bound suffices. Otherwise $\sum_{j\in I}w_j\ge cD$
except with probability $o(1)$ by conditional Chernoff. Each relevant
prefix also has at least $cm$ high-prefix exits in its second half
with the same qualification.

Expose disjoint prefixes without testing cyclic membership.
Repeat the independent-map probes from the proof of
Lemma~\ref{b:position}, targeting $I$ on the combined prefixes.
Use $\lfloor\delta n/a^2\rfloor$ launches of at most $\lfloor a\rfloor$
steps. With at most $rm$ path vertices the early-stop bound is
$C(\delta+arm/n+a^2/n)<1/2$ for small $\delta$ and large $n$.
The fresh hazard is at least $cD/n$. The same two binomial tails
(first for direct hits, then for starts given the map) give at least
$cDa$ first-third labels with first hit in $I$, except at conditional
cost $Ce^{-cD/a}$. No tree completion factor is needed. On successful
coupling these routes persist: a cyclic vertex cannot lead to a
noncyclic one. For the small-basin error drop the noncyclic
requirement \emph{before} using the conditional map bound, then
integrate against the independent prefix weights.

From each relevant $g_i$ walk for free to its second-half exits.
Apply the forward construction above with initial size parameter
$m$ in place of $d$ and $z=m/a\to\infty$; its size condition
$m^2/n\le\delta\sqrt z$ holds eventually. Supply and reach errors
are $o(1)$, uniformly over the positions. These $r$ searches may
reuse pools: take a union bound, not a product of their success
probabilities. Reserve the same fresh final pool for all of them.
Each has at least $cn/a$ reachable exits. For each basin label
entering $I_i$ test links to it from the exits reached from
\emph{that} $g_i$. Distinct target labels use disjoint cells.
A hit gives a return at $g_i$ of cost at most $1/(8a)$; hence all
tests must miss. Given structure and all previous pools this costs
at most $\exp(-cDa/a^2)$. Extract this bound before dropping the
coupling and other restrictions and integrating the prefix weights.
Together with the small-basin bound this proves \eqref{b:producteq}.
All vanishing errors are uniform: tested segments have length at
least $a$ and the forward scale list does not depend on the positions.
\end{proof}

\subsection{Simultaneous translation and matching}

Call an ordered list $(v_i,g_i)_{i=1}^r$ separated if its $2r$
labels are distinct, no $g_i=o$, and
\[
 H_{g_i}(v_i)>x,\qquad \ell_{g_i}(v_i)\le Aa,\qquad
 H_{g_i}(w)\le x/8\quad(w=v_j,g_j,\ j\ne i).
\]
For independent uniform labels, or uniform distinct labels,
\begin{equation}\label{b:separated}
 \Pp\{\text{separated}\}
 \le (a^2/n)^r\{C^r+o_{r,A,b}(1)\}.
\end{equation}
To prove this raise each winning payment at $g_i$ simultaneously
by $t_i\in[G_{g_i}-x/2,G_{g_i}-x/4]$. In old reduced coordinates
each selected outgoing off-diagonal arc loses its tail's raise.
A simple cycle visiting one target costs at least $x/4$ afterwards.
For several targets each segment from one target to the next costs
at least the \emph{next} target's raise plus $x/8$ before translation;
summing gives at least $x/4$ afterwards. Hence the optimum persists
and all new selected quotes are at least $x/4$.

The shortest $v_i$-to-$g_i$ path cannot visit another target:
its suffix would violate the cross test at $g_i$. The free suffix
from $g_i$ to the root cannot visit another target either, by the
cross test at that other target. As in the single translation, the
concatenation is simple and now costs less than $-x/2$. To compare
routes assign each raise to the segment \emph{entering} its target,
which preserves the total for routes to the root. Any first target
other than $g_i$ costs at least $x/8$ net; each further target
also costs at least $x/8$ net. With $g_i$ first the best initial
segment is the old shortest one, followed optimally by the old free
suffix. Thus the image path contains $g_i$ at position $\ell_{g_i}(v_i)$.

Integrate over the box of volume $(x/4)^r$. For fixed raises the
translation is injective as before, with inverse density ratio
$\exp(\sum_i t_i/n)$ and $0\le t_i\le P_{g_i}$ in the image.
Summing over uniform target labels and dropping distinctness gives
an upper bound of $(4/(nx))^r$ times the sum of \eqref{b:producteq}
over positions through $Aa$. The leading sum is bounded by $(Ca)^r$
by geometric summation; the error is $o_{r,A,b}(a^r)$. Conditioning
original labels to be distinct costs $1+o_r(1)$. This proves
\eqref{b:separated} without requiring independent quotes.

\begin{proposition}\label{prop:discount}
Let $W$ be the maximum total weight of a partial matching on two
copies of $F$ with weights $(H_g(v))_+$ for $v\ne g$, zero otherwise.
For $1\le k=o(n)$, $W=\Op(k/h)$. If $k\to\infty$, then for an
absolute $C$, $\Pp(W\le Ck/h)\to1$.
\end{proposition}

\begin{proof}
For the first assertion bound each sampled tail's largest weight
by integrating the union bound $\min(1,Ck/(nx^2))$ from
\eqref{b:direction}, giving mean $O(1/h)$.

For growing $k$ and fixed $b\ge1$ we claim that with probability
tending to one every matching contains at most $Ck/b^2$ edges of
weight above $x=b/h$. Discard heads of depth at most $Aa$.
These are $\op(k)$ among failures by \eqref{b:pathmass} and
$a^2/n=1/(kb^2)$. By \eqref{b:long} the expected number of
remaining ordered failed pairs failing the length test while above
threshold is at most $(k/b^2)(\epsilon(A)+o(1))$, adjusting constants.

Among distinct failed labels there are $\Op(k)$ ordered pairs with
$H_g(w)>x/8$ by \eqref{b:direction}. In any remaining matching of
size $M$, all but $\op(k^r)$ ordered tuples of $r$ distinct edges
are separated, uniformly over matchings. Indeed shared physical
labels spoil at most $O_r(k^{r-1})$ tuples by the two injectivities.
Each bad cross pair spoils at most $O_r(k^{r-2})$ tuples for $r\ge2$,
as it specifies the edge ending at $g$ and at most two possibilities
for the other edge incident to $w$. For $r=1$ there is no cross test.

The expected total number of separated tuples in the sample is
at most $k^{2r}(a^2/n)^r(C^r+o(1))$ by \eqref{b:separated}.
If $M>C_1 k/b^2$, the matching supplies at least
$(C_1 k/b^2)^r-\op(k^r)$ such tuples by the falling factorial count.
For $C_1>C$ Markov therefore gives limiting upper probability at
most $(C/C_1)^r$ (first allow arbitrarily small fixed relative
slack). Send $r$ to infinity after $n$ at fixed $A,b$, then let $A$
grow to make the probability of discarding more than $C_1 k/b^2$
edges tend to zero. This proves the claim with an absolute constant.

Charge $k/h$ below $1/h$. Up to $B/h$ for fixed dyadic $B$, apply
the claim for finitely many dyadic lower endpoints $b/h$ and charge
$2b/h$ per edge. The total is at most $C'k/h$ with high probability,
with $C'$ independent of $B$. Above $B/h$ sum over all distinct
ordered failed pairs: \eqref{b:direction}, integrated from $B/h$
and including the threshold times its exceedance probability, gives
expected total at most $Ck/(Bh)$. Apply Markov at $k/h$, then let
$B\to\infty$ after the matrix limit.
\end{proof}

\section{Insertion gains and cancellation of the two price sums}\label{app:poisson}

Work in scaled units. In each physical cell put an independent Poisson
process of prices on $(0,\infty)$ with intensity $\lambda\,dz/n$.
In this and the next appendix $\mu$ denotes the measure giving
$dz/n$ in each cell, not the minorization constant of the chart.
Write $\eta$ for the whole process and $C=C(\eta)$ for the minimum
assignment cost. At $\lambda=1$ the cell minima have the required law.
Deleting a winning \emph{atom} leaves the next price available;
deleting a winning \emph{cell} does not.

For an atom $x$ of price $z_x$ write $\eta+x$ for insertion and put
\[
 D_x Z=Z(\eta+x)-Z(\eta),\qquad q_x=-D_x C,\qquad
 J_{xy}=D_y q_x=D_x q_y.
\]
The two sums to be compared with the cost are
\[
 A=\sum_{x\in\eta}q_x(\eta-x),\qquad B=\int q_x(\eta)\,d\mu_x .
\]
Thus $A$ sums atom exclusion quotes and $B$ integrates insertion
gains; $B$ is not the joint bill $B_F$. Ties can be discarded almost
surely, also for almost every choice of insertion prices.

\begin{proposition}\label{prop:static}
For all sufficiently large $n$, uniformly for $1/2\le\lambda\le1$,
$\E A=\lambda\E B=\E C$ and $\E\int q_x^r\,d\mu_x=O_r(n)$
for each fixed $r\ge1$. For $b\ge n^{-1/2}$,
\begin{align}
 \E\iint |J_{xy}|\min(2b,|J_{xy}|)\,d\mu_xd\mu_y
   &\le C_* n\log(2+b\sqrt n),\label{c:clip}\\
 \E|A+\lambda B-2C|&\le C_*\sqrt n.\label{c:cancel}
\end{align}
Also, with $G_i$ the whole-cell quotes,
\[
 \Var C=O(n),\qquad \E\Big(\sum_i G_i-C\Big)^2=O(n\log(2n)).
\]
\end{proposition}

We prove the proposition in stages. It suffices to work at $\lambda=1$:
multiplying all prices by $\lambda$ restores unit intensity parameter.
Under this map $C,A,G_i,q_x,J_{xy}$ acquire a factor $\lambda$,
$B$ a factor $\lambda^2$ (one factor from the integration variable),
and the cutoff becomes $\lambda b\le b$, so monotonicity suffices in
\eqref{c:clip}.

\subsection{Exclusion quotes and a two-row identity}

We use the Mecke identity \cite{LastPenrose}: for intensity $\nu$,
\[
 \E\sum_{x\in\eta}u_x(\eta-x)=\E\int u_x(\eta)\,d\nu_x
\]
for nonnegative or integrable fields, with the iterated form for
ordered distinct atoms. Only winning atoms contribute to $A$.
Given the minima, the next gaps $\zeta_i$ in the winning cells are
independent exponentials of mean $n$. The quote of the winning atom
in row $i$ is $a_i=\min(G_i,\zeta_i)$. For a uniform row,
Lemma~\ref{lem:quote} gives
\[
 \Pp(a_i>t)=e^{-t/n}\Pp(G_i>t)=\Pp(P_i>t),\qquad t\ge0,
\]
and uniform exponential tails for $a_i,G_i,P_i$. Consequently
$\E A=\E C$, and Mecke gives
$\E\int q_x^r\,d\mu_x=\E\sum_i a_i^r=O_r(n)$, including
$\E B=\E A$.

\begin{lemma}[The two-row correction]\label{lem:pairarea}
Index the rows by their physical labels. For $i\ne j$ let $B_{ij}$
be the scaled cost increase on banning both winning \emph{cells}.
At $\lambda=1$,
\begin{equation}\label{c:pairarea}
 \E(A-C)^2=\E\sum_i P_i^2+
             \sum_{i<j}\E(a_i+a_j-B_{ij})_+^2 .
\end{equation}
In particular $\E(A-C)^2=O(n\log(2n))$.
\end{lemma}
\begin{proof}
Fix $i\ne j$. In the matrix of minima the safe raises $x,y\ge0$
at these two winners are precisely
\[
 x\le G_i,\qquad y\le G_j,\qquad x+y\le B_{ij}.
\]
For necessity, if a cheapest repair for $i$ alone keeps $j$, it
forces $x\le G_i$; if it also avoids $j$, it forces the stronger
$x+y\le G_i$. Argue symmetrically for $j$ and test the joint
repair. Conversely, classify competitors by which winners they avoid.
Intersect with $x\le\zeta_i,\ y\le\zeta_j$ and call the resulting
region $K$. It is the rectangle $[0,a_i]\times[0,a_j]$ with one
corner cut off. Since $B_{ij}\ge\max(G_i,G_j)$, the missing area
is exactly $(a_i+a_j-B_{ij})_+^2/2$.

For fixed $x,y$, first integrate out the next gaps. They supply
$e^{-(x+y)/n}$ independently of the minima. This is exactly the
density factor for translating the two minima by $x,y$ in scaled
units. The safe chambers map bijectively, up to null ties, onto
$\{P_i>x,P_j>y\}$: lowering those winning cells back can only
help the winner. Thus
\[
 \Pp((x,y)\in K)=\Pp(P_i>x,P_j>y),\qquad
 \E|K|=\E[P_iP_j].
\]
Here $|K|$ denotes area. Translating just row $i$ leaves $P_j$
unchanged and raises $P_i$ by $x$, giving
\[
 \Pp(a_i>x,P_j>y)=\Pp(P_i>x,P_j>y),\qquad
 \Pp(a_i>x,P_i>y)=\Pp(P_i>x+y).
\]
Integrating gives $\E[a_iP_j]=\E[P_iP_j]$ and
$\E[a_iP_i]=\E[P_i^2]/2$. Since $a_i$ and $P_i$ have the same
law, the diagonal terms in the square sum to $\sum_i\E P_i^2$.
Each off-diagonal product has expectation
$\E[(a_i-P_i)(a_j-P_j)]=\E[a_i a_j-|K|]$, the expected missing
area. Counting both orders proves \eqref{c:pairarea}.

Cut a cheapest two-ban repair at its failures as in \eqref{eq:lowerbill}.
Then $(a_i+a_j-B_{ij})_+$ is at most
$(G_j-d(i,j))_++(G_i-d(j,i))_+$. For a uniform distinct pair,
each summand has second moment $O(\log(2n)/n)$ by integrating
\eqref{b:direction} against $2x\,dx$, splitting at $n^{-1/2}$ and
$1$. Sum over pairs and use the uniform payment moments.
\end{proof}

To pass to whole-cell quotes, independence of the gaps from the
minima gives
\[
 \E\Big(\sum_i G_i-A\Big)^2
 \le n\sum_i\E[G_i^2\mathbf1_{\{\zeta_i<G_i\}}]
 \le \sum_i\E G_i^3=O(n).
\]
Together with \eqref{c:pairarea} this bounds the cell sum in
Proposition~\ref{prop:static}. For the variance of $C$,
the Efron--Stein inequality bounds it by the sum over cells of
the expected squared positive increments under independent
resampling, by exchangeability of old and new. Only a winning
cell can cause an increase, and it costs at most $G_i$. Thus
$\Var C\le\E\sum_iG_i^2=O(n)$.

\subsection{The two signs of the second difference}
We shall show that for $s>0$,
\begin{equation}\label{c:tail}
 \E\iint \mathbf1_{\{|J_{xy}|>s\}}\,d\mu_xd\mu_y
 \le C_* e^{-cs}\min(n^2,n/s^2).
\end{equation}
The two signs correspond to different experiments.

\paragraph{A gain increases.}
If $J_{xy}>s$, both insertions win in $\eta+x+y$, since
each has positive gain in the presence of the other. In that
configuration $J_{xy}$ equals the sum of their removal quotes minus
the joint removal cost increase. Double Mecke thus counts ordered
pairs of winners with discount above $s$. Align with this optimum
and draw an independent uniform physical root. If the two exclusions
are served in separate cycles (including a replacement in the same
cell as a one-row cycle), each cycle costs at least its own quote.
A common cycle through distinct rows $i,j$ costs at least
$d(i,j)+d(j,i)$. Hence one of $G_j-d(i,j),G_i-d(j,i)$ exceeds
$s/2$. Lemma~\ref{lem:direction} applied to the ordered pairs gives
the $n/s^2$ bound, decreasing $c$ for $s>1$. The $n^2$ bound
with exponential decay follows from the quote tails alone.

\paragraph{A gain decreases.}
Apply Mecke only in $x$. We now count losses above $s$ in existing
atom quotes after inserting $y$; only a winner can lose. Choose a
uniform winning row $j$ and write $y$ as price $z$ in row $v$ and
column $\sigma(w)$. Summing over the physical cells of $y$ lets us
take $j,v,w$ independent uniform row labels given the minima,
\emph{before} ranking. Root the chart at physical row $v$ and set
\[
 \alpha=P_v+U_w-U_v,\qquad r=z-\alpha .
\]
Since $w$ reaches $v$ for free, the optimum changes by $\min(0,r)$,
including when $w=v$. A plan using $y$ and avoiding the old winning
atom of $j$ costs at least
\[
 C+r+\min\{a_j,d(w,j)\}.
\]
Indeed, either its cycle using $y$ visits $j$ on the return from
$w$ to $v$, or a separate cycle pays for the exclusion. For $j=v$
the distance is zero. A plan avoiding both atoms costs at least
$C+a_j$. Subtracting the new optimum shows that the loss in quote
is at most $(a_j-d(w,j)-r_+)_+$. Thus $G_j-d(w,j)>s$ is necessary
and $z<\alpha_++G_j$. The negative-sign count is bounded by
\begin{equation}\label{c:negative}
 n^2\E\big[(\alpha_++G_j)\mathbf1_{\{G_j-d(w,j)>s\}}\big],
\end{equation}
since there are $n$ winners and total insertion intensity $n\,dz$.

Integrating the insertion test $q_y>t$ and applying Mecke gives
$\E(\alpha-t)_+=\Pp(a_j>t)$ for $t\ge0$. In particular $\alpha_+$
has a uniform exponential tail (test at $t-1$ for $t\ge1$).
Condition separately on $j=v$ and on $j=w$. Each leaves the marginal
laws of $\alpha_+$ and $G_j$ unchanged. Summing the two bounds costs
$O(n e^{-cs})$ in \eqref{c:negative} by Cauchy--Schwarz and $G_j>s$.
The same reasoning without the coincidences gives the crude
$O(n^2 e^{-cs})$ bound.

For the sharper estimate we must carry the weight through the
translation in the proof of Lemma~\ref{lem:direction}, with tip $w$,
target $j$, root $v$ and threshold $s$. For $j\notin\{v,w\}$ raise
$P_j$ by $t\in[G_j-s/2,G_j-s/4]$ in the \emph{matrix of minima};
the other atoms have already been eliminated. As there, the winner
persists, $j$ lies on the new shortest path from $w$ to $v$,
$G'_j\ge s/4$ and $P'_j\ge t\ge G_j/2$. Also $\alpha'\ge\alpha$:
the threshold is $P_v$ minus the shortest \emph{unreduced}
difference cost from $w$ to $v$, and no such arc cost increased.

Average over this interval of length $s/4$ and invert at fixed $t$
in physical labels, with density ratio $e^{t/n}$. Using $t\le P'_j$
and $G_j\le 2P'_j$, dropping primes and averaging the uniform $j$,
the off-coincidence expectation in \eqref{c:negative} before its
factor $n^2$ is at most
\[
 \frac4{ns}\E\sum_{j\in\mathrm{path}(w,v)\setminus\{v\}}
 P_j e^{P_j/n}(\alpha_++2P_j)
 \mathbf1_{\{P_j\ge s/2,\ G_j\ge s/4\}} .
\]
By \eqref{b:weighted} with $Z=\alpha_+$ the expected sum is
$O(e^{-cs}/\min(s,1))$; only the unconditional fourth moment of $Z$ is
needed. This proves \eqref{c:tail} after decreasing $c$ if necessary.

Integrate \eqref{c:tail} against the derivative of
$s\min(2b,s)$, namely $2s$ below $2b$ and $2b$ above it.
Splitting at $n^{-1/2}$ and $2b$ gives \eqref{c:clip}.

\subsection{Poisson duality and price thresholds}

For a Poisson process of intensity $\nu$ define
\[
 \delta u=\sum_{x\in\eta}u_x(\eta-x)-\int u_x(\eta)\,d\nu_x .
\]
Mecke gives the two identities
\begin{equation}\label{c:duality}
 \begin{aligned}
 \E[Z\delta u]&=\E\int u_xD_x Z\,d\nu_x,\\
 \E[\delta u\,\delta v]&=\E\int u_xv_x\,d\nu_x+
   \E\iint D_yu_x\,D_xv_y\,d\nu_xd\nu_y .
 \end{aligned}
\end{equation}
For the first, insert $x$ in $Z$ in the sum term. For the second,
equal atoms give the first integral; inserting both distinct atoms
in the product of sums and one atom in each mixed term gives the
expanded product of differences. Independent extra randomness may
be held fixed. All these applications are integrable: for fixed $n$
the largest third price over the cells bounds the cell minima even
after two removals and has all moments. An insertion above that
bound cannot help: replacing it with its cell minimum is cheaper.
The number of points below the bound also has
all moments, by splitting the bound into unit intervals and using
Cauchy--Schwarz with its exponential tail and Poisson count moments.

For aligned cell $(i,j)$ let $M_{ij}$ be the minimum cost of the
minor deleting row $i$ and column $j$. Put
\begin{equation}\label{c:threshold}
 R_{ij}=C-M_{ij},\qquad q_x=(R_{ij}-z_x)_+,\qquad
 j_x=z_x\mathbf1_{\{q_x>0\}} .
\end{equation}
The gain formula compares the old optimum with using $x$ and the
minor. Integrating on $0<z_x<(R_{ij})_+$ gives
$\int j_x\,d\mu_x=B$ and $\int j_x^2\,d\mu_x=\int q_x^2\,d\mu_x$.
The removal sum for $j$ equals $C$, whence at any intensity
$\nu=\lambda\mu$,
\begin{equation}\label{c:price}
 A-C=\delta(q-j).
\end{equation}

\subsection{Minor comparison and sharp cancellation}

Return to $\lambda=1$. The triangle inequality using
Lemma~\ref{lem:pairarea} alone would lose a square root of a
logarithm, too much for arbitrarily slow growth of $k$. We will
use its error only in a quadratic remainder. For the combined sum
$A+B-2C$, whose mean is zero, it suffices to bound the expected
positive part.
Use $\operatorname{av}$ for uniform finite averages and put
$\phi(t)=t_+^2/2$. By \eqref{c:threshold},
\[
 B/n=\operatorname{av}_{ij}\phi(R_{ij}).
\]
Write $m_i=\operatorname{av}_j R_{ij}$, $m=\operatorname{av}_i m_i$.
In any chart a minor consists of a path from $j$ to $i$ and
possibly cycles, which never improve it: the missing column gives
the start and the missing row the end. The empty path applies for
$i=j$. Telescoping gives
\[
 R_{ij}=P_i-U_i+U_j-d(j,i),\qquad
 m=\frac{C-\sum_iG_i}{n}+\operatorname{av}_{ij}(G_i-d(j,i)).
\]
With an auxiliary uniform root use the upper bound
\[
 m\le m'=\frac{C-\sum_iG_i}{n}+D_*,
 \qquad D_*=\operatorname{av}_{ij}(G_i-d(j,i))_+ .
\]
By Lemma~\ref{lem:direction}, $\E D_*=O(n^{-1/2})$ and
$\E D_*^2=O(\log(2n)/n)$: use Jensen for the second moment and
integrate the directional tail splitting at $n^{-1/2}$ and $1$.
Hence $\E[(m')^2]=O(\log(2n)/n)$ by the cell sum bound above.

Now root at $i$ instead. All $d(j,i)$ vanish, so
$R_{ij}=m_i+U_j^{(i)}$ with centered potentials in that chart.
Apply the same identity to the transpose rooted at column $\ell$:
$R_{i\ell}=\operatorname{av}_a R_{a\ell}+V_i^{(\ell)}$ with
centered row potentials $V^{(\ell)}$. Thus
$m_i=m+\operatorname{av}_\ell V_i^{(\ell)}$.
By monotonicity and convexity,
\begin{equation}\label{c:minor}
 B/n\le\operatorname{av}_{ij\ell}
  \phi\big(m'+V_i^{(\ell)}+U_j^{(i)}\big).
\end{equation}

\paragraph{Replacing ranked lists.}
We record the accuracy needed for this step. For a uniform physical
root the decreasing list of centered potentials has law
(Proposition~\ref{prop:chart})
\[
 U_{(r)}=\sum_{a=r}^{n-1}z_a/a-\sum_{a<r}z_a/(n-a)
\]
with independent rate-one exponentials $z_a$. Take $t$ independent
uniform on $(0,1)$, $r=\lceil nt\rceil$ and
$L=\log((1-t)/t)$, a standard logistic variable. Then
\begin{equation}\label{c:lists}
 \|U_{(r)}-L\|_{3/2}=O(n^{-1/2}),\qquad
 \|U_{(r)}-L\|_2=O\big(\sqrt{\log(2n)/n}\big),\qquad
 \|U_{(r)}\|_3=O(1).
\end{equation}
Indeed with $u=\min(r,n+1-r)$, the variance at rank $r$ is
$O(1/u)$ by summing squared coefficients. Its mean is
$\mathrm{har}(n-r)-\mathrm{har}(r-1)$, where
$\mathrm{har}(a)=\sum_{i=1}^a i^{-1}$.
Using $\mathrm{har}(a)=\log(a+1)+\gamma+O(1/(a+1))$ gives a difference
from $L$ of $O(1/u)$ in conditional second norm on that bucket:
on interior buckets compare the two logarithms at their endpoints;
on the outer buckets use $\int_0^1\log^2 x\,dx=2$ after rescaling.
Average $O(u^{-q/2})$ for $q=3/2,2$. The centered fluctuations
have uniformly bounded exponential moments at both signs of a
small fixed parameter, since the coefficients have modulus at most
one and bounded sum of squares (expand the log moment generating
function). The means have bounded average absolute third moment
by the same logarithm comparison, proving \eqref{c:lists}.

In \eqref{c:minor} the averaging indices $i,j,\ell$ are independent
uniforms conditional on the physical matrix and auxiliary root.
In particular the transpose root is the physical column
$\sigma(\ell)$, uniform under this conditioning. First average
over $j$ for fixed $i,\ell$ and matrix, using a fresh $t$ to index
the sorted $U^{(i)}$ list. Replace that entry by $L$. The dependence on $i$
inside the average is only through $V_i^{(\ell)}$. Use another
independent uniform variable to index that list, replacing the entry
by a logistic $L'$ independent of $L$ and the matrix. Each replacement
costs $O(n^{-1/2})$ in expected absolute error. Indeed, in
$|\phi(a)-\phi(b)|\le |a-b|(|a|+|b|)$, use H\"older with exponents
$3/2,3$ for every potential or logistic weight, and Cauchy--Schwarz
for $m'$, whose second norm is $O(\sqrt{\log(2n)/n})$. These bounds are on
the entire averaging space: $i$ is a uniform root for the first list,
$\ell$ for the second; $i$ also samples the second list uniformly
when bounding its third moment. Transposition merely permutes labels
after alignment. No two charts, nor their errors and weights, have
been assumed independent.

Write $W_{\rm mat}$ for the right side of \eqref{c:minor} and
$f(y)=\E_{L,L'}\phi(y+L+L')$. By Jensen applied to the two
successive conditional averages just described,
$\E|W_{\rm mat}-f(m')|=O(n^{-1/2})$. This absolute error bound
permits taking a positive part below. By symmetry $f(0)=\pi^2/6$,
since the logistic variance is $\pi^2/3$ (integrate the squared
log odds, or differentiate
$\E e^{tL}=\Gamma(1-t)\Gamma(1+t)=\pi t/\sin(\pi t)$ at zero).
For the logistic distribution function $F$,
\[
 f'(0)=\E(L-L')_+=\int_{\mathbb R}F(t)(1-F(t))\,dt=1,
\]
as $F'=F(1-F)$. Since $\phi'$ is $1$-Lipschitz,
$f(m')\le\pi^2/6+m'+(m')^2/2$. In particular the coefficient
of $m'$ is exactly what is needed to cancel the removal quotes.
Using $A\le\sum_iG_i$ in \eqref{c:minor} gives pointwise
\[
 A+B-2C\le n\pi^2/6-C+nD_*+\tfrac n2(m')^2+n|W_{\rm mat}-f(m')|.
\]
The quadratic term costs only $O(\log(2n))$ in expectation. Hence
\[
 \E(A+B-2C)_+
 \le \E(n\pi^2/6-C)_++n\E D_*+\tfrac n2\E[(m')^2]+O(\sqrt n)
 =O(\sqrt n).
\]
Here the classical finite mean formula \cite{NPS} gives
$\E C=n\sum_{i=1}^n i^{-2}=n\pi^2/6+O(1)$, and we used
$\Var C=O(n)$. Doubling the positive-part bound proves
\eqref{c:cancel} and completes Proposition~\ref{prop:static}.

\section{From expiring prices to forbidden cells}\label{app:dynamic}

We prove Proposition~\ref{prop:center}. All costs in this appendix are
multiplied by \(n\). The main task is to show that the joint bill
\(B_F=nD_0\) rarely exceeds the sum \(Q_F\) of the original cell quotes
by much. We first control a process in which individual \emph{prices}
expire. We then wait a short random time after the required number
of expiries to obtain a legal repair for the \emph{cell} bans.

\subsection{Coupled configurations and a clipped energy}

Use the notation of Proposition~\ref{prop:static}. Give each atom of the
initial process \(\eta_0\) of intensity \(\mu\) an independent rate-one
exponential lifetime. At deterministic time \(s\), write \(\eta_1\) for
the living process, \(\lambda=e^{-s}\), and use subscripts \(0,1\) on
\(C,A,B,q,J,j\) to indicate the configuration. In particular \(B_i\)
is an insertion integral, not a repair bill. The living atoms and the
expired atoms are independent Poisson processes with intensities
\(\lambda\mu\) and \((1-\lambda)\mu\). Let \(D^c,\delta_c\) be the
operators of \eqref{c:duality} on the living process, keeping the
expired process fixed: adding a living point adds it to \emph{both}
configurations. In contrast, an expiry removes a point from \(\eta_1\)
only. Throughout,
\[
  0\le s\le s_*=-\log(1-2p),\qquad
  \lambda\ge\tfrac12,\qquad s_*=O(p)
\]
for all sufficiently large \(n\).

Write \(b=k^2/\sqrt n\), \(\Lambda_k=\log(2k)\), and set
\[
 d_x=q_{1x}-q_{0x},\qquad g_x=\psi'(d_x),\qquad
 \psi(t)=\int_0^t\max(-b,\min(b,u))\,du .
\]
Here \(d_x\) is a difference of insertion gains, unrelated to reduced
distance. We claim that
\begin{equation}\label{d:energy}
 \mathcal E(s):=\E\int\psi(d_x)\,d\mu_x=O(k\Lambda_k).
\end{equation}
The point of clipping is that \eqref{c:clip} costs only
\(O(n\Lambda_k)\), since \(b\sqrt n=k^2\), even for very slow growth of
\(k\) or for \(k=1\).

At expiry of \(y\), the increment of \(d_x\) is
\(-J_{xy}(\eta_1-y)\), with \(\eta_1\) taken just before expiry.
The Taylor remainder for \(\psi\) at a step \(t\) is bounded by
\(|t|\min(2b,|t|)\), since its derivative is bounded by \(b\) and
is 1-Lipschitz. Summing the remainders at unit rate over living
points, applying Mecke in \(y\), then integrating in \(x\), costs
\(O(n\Lambda_k)\) in expectation per unit time by \eqref{c:clip}.

To justify differentiation, the maximum of the cell minima among
survivors at \(s_*\) bounds every cell minimum throughout the interval.
An offer above the current minimum of its own cell cannot improve
any assignment, and its expiry changes no cell minimum. Thus the
same bound applies to every insertion or expiry affecting the
integrated energy. It has all moments for fixed \(n\); conditional
on these final survivors, the number of
expiries below this bound is Poisson with mean at most \(n\) times the
bound. The energy itself is bounded by a polynomial in this bound
for fixed \(n,k\). Thus the absolute jump sum is integrable.
Mecke on the lifetime-marked process inserts one expiry at
\(e^{-s}\,ds\,d\mu_y\), in the initial and pre-expiry living
configurations alike. This gives absolute continuity of
\(\mathcal E\) and, by Mecke on the living process, its derivative
almost everywhere as the expected unit-rate sum of increments.
This argument uses the final survivors only for integrability.

Differencing the definition of \(A_1\) gives
\[
 \sum_{y\in\eta_1}\bigl(q_x(\eta_1-y)-q_{1x}\bigr)
   =q_{1x}-D_x^c A_1 :
\]
the added point contributes \(q_{1x}\) and each old point contributes
the opposite of the corresponding summand to \(D_x^c A_1\).
Since \(|g_x|\le q_{1x}+q_{0x}\), the integrated term with
\(g_xq_{1x}\) costs \(O(n)\) by the second moments. Hence
\begin{equation}\label{d:derivative}
 \begin{aligned}
 \mathcal E'(s)
 &=-\E\int g_xD_x^c A_1\,d\mu_x+O(n\Lambda_k)\\
 &=-\lambda^{-1}\E[A_1\delta_c g]+O(n\Lambda_k)
 \end{aligned}
\end{equation}
by \eqref{c:duality}.

\paragraph{The cross term.}
Use \(A_1=C_1+\delta_c(q_1-j_1)\) from \eqref{c:price}.
Pairing \(C_1\) with \(\delta_c g\) costs \(O(n)\), since
\(D_x^c C_1=-q_{1x}\). The diagonal term of the second identity in
\eqref{c:duality} costs \(O(n)\) as well, by the second moments and
\(\int j_1^2\,d\mu=\int q_1^2\,d\mu\). In its double integral use
\[
 |D_x^c g_y|\le\sum_{\ell=0,1}\min(2b,|J_{\ell,xy}|).
\]
For the factor \(D_y^c q_{1x}=J_{1,xy}\), \eqref{c:clip} applies:
for \(u,v,c\ge0\),
\(u\min(c,v)\le u\min(c,u)+v\min(c,v)\) by ordering \(u,v\).

The price test \(j\) is discontinuous, so we integrate in price
first. Fix the configurations, \(y\), and the physical cell of \(x\).
In configuration \(i\) take the positive part of the threshold
\eqref{c:threshold} for that cell before and after adding \(y\).
Let \(M_i\) be the larger of these values and \(a_i'\) their absolute
difference. For price \(z\) of \(x\), up to endpoints,
\[
 |J_{i,xy}|=\min(a_i',(M_i-z)_+),\qquad
 |D_y^c j_{ix}|=z\,\mathbf 1_{\{M_i-a_i'<z<M_i\}} .
\]
For \(\ell\in\{0,1\}\) set \(f(z)=|J_{1,xy}|\) and
\(w(z)=\min(2b,|J_{\ell,xy}|)\). Both are nonincreasing,
continuous piecewise linear functions of bounded support, and
\(|D_y^c j_{1x}|=-zf'(z)\) almost everywhere. Integration by
parts gives
\[
 \int_0^\infty |D_y^c j_{1x}|w\,dz
   =\int_0^\infty f(w+zw')\,dz\le\int_0^\infty fw\,dz .
\]
The same product bound as for \(q\) now applies. Restore \(1/n\),
sum over cells and integrate in \(y\) to get \(O(n\Lambda_k)\) in
expectation by \eqref{c:clip}.
Thus \(|\mathcal E'(s)|=O(n\Lambda_k)\) by \eqref{d:derivative}.
Since \(\mathcal E(0)=0\) and \(s_*=O(k/n)\), this proves
\eqref{d:energy}.

\subsection{Drift and a stopped absolute error}

From \(g_x^2\le2\psi(d_x)\) and
\(|d_x-g_x|\le\psi(d_x)/b\) we have
\begin{equation}\label{d:clip}
 \E\int g_x^2\,d\mu_x=O(k\Lambda_k),\qquad
 \E\int|d_x-g_x|\,d\mu_x=O(\sqrt n\,\Lambda_k/k).
\end{equation}
In \eqref{c:duality} for \(\E(\delta_c g)^2\), both differences
in the double integral are bounded by the same sum of clipped
\(|J|\)'s. Its square integrates in expectation to \(O(n\Lambda_k)\)
by \eqref{c:clip}. Mecke also gives
\(\E|\delta_c(d-g)|\le2\lambda\E\int|d_x-g_x|\,d\mu_x\).
It follows that \(\E|\delta_c d|=O(\sqrt{n\Lambda_k})\), using
\(\sqrt{\Lambda_k}/k=O(1)\).

Let \(L_s\) denote the sum over expired points of their
\emph{initial atom} removal quotes \(q_x(\eta_0-x)\).
Only initial winners contribute, so
\(\E L_s=(1-\lambda)\E A_0=O(k)\). Exactly,
\[
 \delta_c d=A_1-\lambda B_1-A_0+\lambda B_0+L_s .
\]
Indeed the living-point sum of initial quotes is \(A_0-L_s\).
Add to this identity the difference of the two static errors
\(A_1+\lambda B_1-2C_1\) and \(A_0+B_0-2C_0\). The sum is
\(2(A_1-A_0)-(1-\lambda)B_0+L_s-2(C_1-C_0)\).
By monotonicity and scaling,
\(\E|C_1-C_0|=(\lambda^{-1}-1)\E C_0=O(k)\), and
\((1-\lambda)\E B_0=O(k)\). Hence \eqref{c:cancel} yields
\begin{equation}\label{d:drift}
 \E|A_1-A_0|=O(\sqrt{n\Lambda_k}+k).
\end{equation}

Reveal all initial prices at time zero and lifetimes only as they
expire. Independent randomization at time zero is allowed. We claim
that for any stopping time \(\sigma\le s_*\) in this filtration,
with \(X_s=C(\eta_1)-C(\eta_0)-L_s\),
\begin{equation}\label{d:stop}
 \E|X_\sigma|=O\bigl(k\sqrt{\Lambda_k/n}+k^2/n\bigr).
\end{equation}
At the death of a living point \(x\), the jump \(v_x\) of \(X\)
is \(d_x\) on the two pre-event configurations \emph{both with
\(x\) removed}. Indeed the jump is the current removal quote
minus the initial one. Summing \(v_x\) over living points gives
\(A_1-A_0+L_{s-}\) at pre-event values.

We use the same clipping function a second time, now to approximate
absolute value. Write \(\psi_b=\psi\) to indicate its threshold,
put \(a=k\sqrt{\Lambda_k/n}\le b\), and set \(\chi_a=\psi_a/a\).
Then \(|u|\le \chi_a(u)+a/2\), \(|\chi_a'|\le1\) and
\[
 \chi_a(u+v)-\chi_a(u)\le \chi_a'(u)v+4\psi_b(v)/a .
\]
For \(|v|\le b\) the remainder is at most \(v^2/(2a)\) by the
Lipschitz bound on the derivative. Otherwise use \(2|v|\) and
\(\psi_b(v)\ge b|v|/2\).

Sum over deaths through \(\sigma\). In expectation a pre-event
charge at death equals its time integral while the point lives,
since the hazard is one. Indeed, fixing initial prices, initial
randomization and all other lifetimes, the charge at \(s\) and
\(\mathbf1_{\{s\le\sigma\}}\) are determined if the point survives
up to \(s\); both its death density and survival probability are
\(e^{-s}\). Absolute integrability follows from
\(\sum_{x\ {\rm living}}|v_x|\le A_1+A_0\) and the bounded slope.
Only finitely many deaths affect \(X\) on this interval almost
surely, by the final-survivor bound above and the \(n\) initial winners.

For the linear term use \eqref{d:drift}. For the nonnegative
remainder drop the stopping indicator \emph{before} applying
Mecke at deterministic times. Adding a living point inserts it
in both configurations, so removing it in \(v_x\) gives exactly
the energy in \eqref{d:energy}. Since \(X_0=0\),
\[
 \E|X_\sigma|\le a/2+O\bigl(p(\sqrt{n\Lambda_k}+k)\bigr)
       +\frac4a\int_0^{s_*}\lambda\mathcal E(s)\,ds
     =O(a+k^2/n).
\]
This proves \eqref{d:stop} without assuming a Poisson law at the
stopping time.

\subsection{A random delay for whole-cell exclusion}

Use fraction time \(t=1-e^{-s}\), so expiry marks are independent
uniforms on \([0,1]\), and the horizon is \(2p\). Write
\(C(t),L(t),X(t)\) for the corresponding processes. For deterministic
\(t\), let \(E_t\) be the event that some cell of the current optimum
contains a cheaper expired atom. Given the surviving processes, the
expired processes have intensity \(t\mu\) independently. Thus
\begin{equation}\label{d:reuse}
 \Pp(E_t)=\E[1-\exp(-t C(t)/n)]
 \le t\,\E C(t)/n=O(t),\qquad t\le2p,
\end{equation}
by scaling and the bounded mean raw optimum. This conditioning need
not hold at a time chosen from the deaths.

Let \(T_k\) be the \(k\)th expiry among the \(n\) original winning
atoms, and \(F\) the first \(k\) winning labels in expiry order.
Draw \(V\) uniformly on \([0,w]\) independently at time zero, where
\(w=p/h^{3/2}\). Define
\[
 S=\min(T_k+V,2p),\qquad \mathcal A=\{T_k+V\le2p\}.
\]
Then \(S\) is a stopping time in fraction time: before the cap, the event
\(S\le t\) asks whether \(T_k\le t-V\), with \(V\) already known.
Thus \eqref{d:stop} applies to \(-\log(1-S)\).
Condition instead on the entire marked point process except \(V\).
The length of delays giving \(\mathcal A\cap E_S\) is at most the
total length of bad times in \([0,2p]\). By \eqref{d:reuse},
\begin{equation}\label{d:delay}
 \Pp(\mathcal A\cap E_S)\le
 w^{-1}\int_0^{2p}\Pp(E_t)\,dt=O(p^2/w)=O(h^{-1/2}).
\end{equation}
The atom of the capped stop on \(\mathcal A^c\) is not included.

On \(\mathcal A\), let \(Q_{\rm extra}\) sum the original whole-cell
quotes of the original winners expiring in \((T_k,S]\), and put it
equal to zero otherwise. Given the initial prices, \(T_k=u\le2p\)
and the first \(k\) identities, the remaining original winning
marks are independent uniforms on \((u,1)\). Each contributes with
probability at most \(w/(1-2p)\). Hence Lemma~\ref{lem:quote} gives
\[
 \E Q_{\rm extra}\le \frac{w}{1-2p}\E\sum_i G_i
     =O(nw)=O(k/h^{3/2}).
\]
No minimum number of extra expiries is necessary.

On \(\mathcal A\setminus E_S\), the current optimum avoids all
the banned cells: any reuse would have a cheaper expired initial
winner in that cell. Evaluating this permutation at initial minima
only reduces its cost. Since atom quotes are at most cell quotes,
\[
 B_F-Q_F\le C(S)-C_0-Q_F\le |X(S)|+Q_{\rm extra}.
\]
Conditional on the initial prices, the order of the winning labels
is uniform and independent of the ordered mark values, whose law
does not depend on the prices. Consequently \(F\) has the required
law, and \(\mathcal A\) is independent of \(B_F-Q_F\), though not
necessarily of the upper bound. Eventually \(\mathcal A\) contains
\(\{T_k\le 3p/2\}\), of probability at least \(1-e^{-k/12}\) by the
binomial lower-tail bound with mean \(3k/2\). In particular its
probability stays bounded away from zero even at \(k=1\).
For \(z>0\), Markov's inequality, \eqref{d:stop} and \eqref{d:delay}
now give an absolute constant \(c_*\) such that
\[
 \Pp(B_F-Q_F>zk/h)\Pp(\mathcal A)
 \le c_* h^{-1/2}
   +\frac{c_*}{z}\left(\sqrt{\frac{\Lambda_k}{k}}+\sqrt p+h^{-1/2}\right).
\]
Thus \((B_F-Q_F)_+=\Op(k/h)\), and it is \(\op(k/h)\) when
\(k\to\infty\). The delay gives a probability comparison, not a
first-moment estimate on the exceptional event.

\subsection{Completing the bill comparison}

By \eqref{eq:lowerbill} applied to the ordinary repair, \(B_F\ge Q_F-W\).
Proposition~\ref{prop:discount} and the preceding upper bound give
\[
 |B_F-Q_F|=\Op(k/h),\qquad
 W+(B_F-Q_F)_+=\Op(k/h),
\]
and for growing \(k\) fixed multiples of \(k/h\) bound both
left sides with probability tending to one.

By Lemma~\ref{lem:quote}, \(\E Q_F=O(k)\). For \(k\to\infty\),
conditional sampling without replacement gives
\[
 \E\left(\frac{Q_F}{k}-\frac1n\sum_iG_i\right)^2
 \le \frac{1}{kn}\E\sum_iG_i^2=O(1/k).
\]
Proposition~\ref{prop:static} gives
\(\E(\sum_iG_i-C_0)^2=O(n\log(2n))\) and \(\Var C_0=O(n)\);
the exponential assignment formula \cite[Theorem~1.1]{LW} gives
\(\E C_0/n=\sum_{j=1}^n j^{-2}\).
Thus \(Q_F/k\) converges in probability to \(\pi^2/6\), giving
the fixed upper constant for \(Q_F\) as well, and
\(\widehat D=D_0/p=B_F/k\) has the same limit.

Finally, for arbitrary sparse sequences \(\widehat D-Q_F/k=\op(1)\), so
\(\widehat D\) is tight. If \(Q_F/k\le x\), at least half the sampled
quotes are at most \(2x\). By the one-quote lower-tail bound of
Lemma~\ref{lem:quote} and Markov's inequality on their fraction,
\(\Pp(Q_F/k\le x)\le4x\). Hence
\(\limsup_n\Pp(\widehat D\le x)\le8x\) for fixed \(x>0\).
Letting \(x\downarrow0\) proves tightness of \(1/\widehat D\) and completes
Proposition~\ref{prop:center}.

\section{How many repairs meet both constraints?}\label{app:many}

At four times the least \emph{premium} under the cap, the log count
is asymptotic to $2k\log(h/L)$ whether we count permutations or
record only which previously untouched rows they recruit. With
one failure and $L=\sqrt h$ this gives $n^{1/2+o_{\Pp}(1)}$
choices, a statement about the exponent only.

\begin{theorem}[Number of repairs]\label{thm:many}
For fixed $c>1$ recall $N_c^{\rm ext}(L)$ from Theorem~\ref{thm:geometry}.
Let $N_c(L)$ count the same repairs as permutations rather than by
their distinct exterior sets $X(\tau)$ outside $S_0$.
For every sparse sequence, uniformly on the windows of
Theorem~\ref{thm:interior}, with $u=\log(h/L)$,
\begin{equation}\label{eq:many}
 \frac{\log(1+N)}{ku}\ \pto\ 2(\sqrt c-1)
 \qquad (N=N_c^{\rm ext}(L)\ \text{or}\ N_c(L)).
\end{equation}
The count of distinct full moved sets lies between them and has
the same rate. All three rates persist at allowance $c\,\Delta(L)$
instead of $c\,b(L)$.
\end{theorem}

For the lower bound, independently delete possible helpers.
Each large exterior set rarely survives, yet we can still build
routes long enough to nearly fill the cap without exceeding it.
This forces many choices, even well-separated ones
(Section~\ref{sec:packing}).

\subsection{Upper bound}

Localize as in Sections~\ref{sec:count}--\ref{sec:build} and translate
with width $1/L$. For $b_1>3c/2$ each counted plan eventually has
scaled image cost at most $b_1ku^2/L$. Fix an integer $d_0\ge1$.
If at least $d_0$ legal plans meet this bound and the cap, average
\eqref{eq:root} over the first $d_0$ in physical order, chosen
before rooting. The average
has conditional mean one and is at most $h^2$, so we pay the spacing
error only once. On $\good$ bound the average by the total weight of all
qualifying plans divided by $d_0$, using the first moment in the
proof of Lemma~\ref{lem:two}.

With $a>2/3$ and $\theta=\sqrt{ab_1}\,u/L$ in \eqref{eq:lap},
the probability of $\mathcal A_C\cap\{N_c(L)\ge d_0\}$ in the
original array is at most
\[
 d_0^{-1}\exp\{(2\sqrt{ab_1}-2)ku+O(k)\}
       + h^2 e^{-\Omega(n/h)}.
\]
The spacing exponent absorbs the translation factor. For fixed
$\xi>0$ and $d_0\ge\exp\{[2(\sqrt c-1)+\xi]ku\}$, taking $a,b_1$
near their lower endpoints makes the first term $e^{-\Omega(ku)}$.

\subsection{From survival to a lower bound}

Fix $0<\omega<2(\sqrt c-1)$ and $0<\delta<1$. Given the physical
array and $F$, draw independent live marks of probability
$\exp(-\omega/r)$, $r=\lfloor L/u\rfloor$, on \emph{all} rows.
Exemption of $S_0$ means only that its marks do not affect survival.
Let $s_0$ be the conditional probability of \emph{survival}: some
repair $\tau$ counted by $N_c(L)$ has $|X(\tau)|\ge(1-\delta)kL$ and all
of $X(\tau)$ live. These sets are fixed before marking, and plans
with the same set survive together. Thus a union bound over sets
gives, on $N_c^{\rm ext}(L)\le e^{zku}$ with $z<\omega(1-\delta)$,
\begin{equation}\label{eq:survive}
 s_0
 \le e^{zku-\omega(1-\delta)kL/r}
 \le e^{-(\omega(1-\delta)-z)ku}.
\end{equation}
Since $u\to\infty$, it suffices to bound the localized probability of
\begin{equation}\label{eq:survivesmall}
                         s_0<\tfrac12 e^{-3\omega k}
\end{equation}
by \eqref{eq:uppererr}. We need neither independent plans nor
high-probability survival.

For a candidate $\tau$ with moved set $S$, let $s(\tau)$ be the
survival probability for competing legal repairs under the cap.
Use fresh marks, exempt $S$ in place of $S_0$, and require at least
$(1-\delta)kL$ changes outside $S$, all live. The scaled price
ceiling is the candidate's \emph{actual} scaled price plus
$(3c/2)ku^2/L$. As in Section~\ref{sec:build},
localize to $\mathcal A_C$ and $c_*kh\le R_0\le C_0kh$ (so
$R_0>kL$ eventually) and translate at width $1/h$. The ordinary
repair and all legal price differences are unchanged. Thus
\eqref{eq:survivesmall} implies the existence in the image of a
candidate satisfying \eqref{eq:candidate}, every moved cycle
meeting $F$, with $s(\tau)<\tfrac12 e^{-3\omega k}$. This test
uses the probability, not a realization of the marks.

\subsection{Growth with missing helpers}

In the construction of Proposition~\ref{prop:reconnect} choose
small $\zeta>0$ and $\alpha<1$ close to one with
\[
 (1-2\zeta)(1-\zeta)(\alpha-\zeta)>1-\delta .
\]
Take an integer $q_0>1+2/\zeta$ in Section~\ref{sec:lists}, then
$\tau$ small so that $\alpha+2q_0\tau<1$. Choose $\beta<3c/2$
near $3c/2$ and $\rho,\eta$ small enough that, for
$\gamma=(1-\rho)(2/3-2\eta)$,
\begin{equation}\label{eq:growthmargin}
                    2\sqrt{\gamma\alpha\beta}-\omega\alpha>2 .
\end{equation}
The strict bound on $\omega$ allows both tests with $\alpha$ near
one. Keep the rank cutoff and spacing tolerance as before. Source
and terminal block tests involve only the exempt code.

\head{Batch mean.}
Keep the batch budgets $\alpha Jr,\beta J/r$ but require at least
$(\alpha-\zeta)Jr$ edges and use $D_J=\lfloor J\sqrt{\gamma\alpha\beta}\rfloor$
jumps instead of $J$. Mark each new occurrence independently in the
unfolded experiment. Departure at $t$ needs $t-1$ live free heads
and one live jump head, so \eqref{eq:onejump} becomes
$e^{-\omega t/r}M_t$. A dead head kills only routes using it;
shared prefixes do not affect this expectation.

In \eqref{eq:batchmean} count compositions into $D_J$ parts with
total in the stated interval and integrate prices on their simplex.
Using $e^{-\omega\alpha J}$ for survival, the mean lower bound
as $r\to\infty$ at fixed $J$ tends to
\[
 e^{-\omega\alpha J}\frac{(\gamma\alpha\beta J^2)^{D_J}}{(D_J!)^2}
          \left[1-\left(1-\frac{\zeta}{\alpha}\right)^{D_J}\right].
\]
The length count is the difference of two cumulative binomials
with the same burn-in per jump, rounding the lower cutoff down
strictly. The log of the display divided by $J$ tends to the left side of
\eqref{eq:growthmargin}. Before taking the matrix limit fix $J$
so the display exceeds $4g$, where $g=\lceil e^{2J}\rceil$.

As in Lemma~\ref{lem:batch}, truncate total proposals at large fixed
$K_*$; the unrestricted finite-depth experiment still bounds the
second moment. Generate the unmarked batch, freezing all draws and
aborting on collision. Only then test marks on new heads, once per
label, discarding routes with a dead head. Do not test the initial
seed. Coupling to independent occurrence marks fails only on
collision, costing at most $K_*$ times its probability in mean.
Thus the conditional mean still exceeds $2g$.

\head{Deferred marks.}
Launches, exit walks, basins and closing ignore marks. Success means
passing the sufficient price and size tests of Section~\ref{sec:build}
with the new budgets, including at least $(1-\delta)kL$ exterior
rows from growth. For a valid candidate fix the structure, clocks
(including dummy offers), order and all randomness except marks.
On success all retained growth heads are live.
The only other exterior rows are at most one launch head, $r-1$
further exit-walk vertices and $b'$ feeder vertices per open list.
None of these marks has been read: launches and exit walks use
fresh rows, all growth draws stay frozen, and feeders avoid the
entire frozen set before landing. A seed reached by growth is
already counted as a growth head. Fixing a successful transcript
specifies the tested marks and the list of remaining rows needed,
but imposes no condition on their marks. The latter retain their
product law. Since $b'\le r$, this gives
\[
             s(\tau)\ \ge\ e^{-3\omega k}
                    \Pp_{\rm marks}(\text{success}).
\]
Indeed the fixed clocks determine the true prices, and any successful
output with the remaining marks live witnesses the physical event.

Thus for each order a bad candidate forces failure with probability
at least $1/2$ over the marks. Before extracting the internal clocks,
bound its indicator by twice this failure probability times the
indicators of structural validity and the internal residual cutoff
in Section~\ref{sec:build}. The sufficient tests read no internal
clocks. Now integrate, using the original conditional laws with
marks as auxiliary randomness in Lemma~\ref{lem:completion}. We
have not conditioned the search on the candidate being bad.

\head{Why late restarts matter.}
Flag a source if a frontier shortage occurs in a transition from
$t\ge t_0'=\lceil\zeta b_*\rceil$ or its final walks fall short.
A flag costs at least $\min(e^{2Jt_0'},d)$ units in the restart
accounting of Section~\ref{sec:build}. Since $Jb_*/u\to1$, this
divided by $u$ diverges. Thus on finishing within budget there
are $o(k)$ flagged sources, eventually none for bounded $k$.

By \eqref{eq:openlists} more than $(1-\zeta)k$ lists open.
On success, every exit used from an unflagged source descends
through at least $b_*-t_0'$ full batches since its last direct
launch. Each traversed edge in those batches contributes its head
as a distinct live exterior vertex; only one branch per source is
used. The total number of such vertices is at least
\[
 (1-2\zeta)k(b_*-t_0')(\alpha-\zeta)Jr
        \ \ge\ (1-\delta)kL
\]
eventually, since $Jb_*/u\to1$ and $ru/L\to1$. This argument is
independent of which exits the closing assignment selects.

The row upper bound is unchanged. The growth bill is at most
$(\beta+o(1))ku^2/L$; split the fixed slack $3c/2-\beta$ between
rounding, launches and closing. The last tail bound still holds
because the square has size greater than $k/2$. All discovery
bounds and probe comparisons are unchanged. The stopped comparison
and summation in Section~\ref{sec:sum}, with the extra factor two,
give \eqref{eq:uppererr} for the localized event
\eqref{eq:survivesmall}.

\subsection{Uniformity}
For any $z<2(\sqrt c-1)$ choose $\omega,\delta$ with
$z<\omega(1-\delta)$ and use \eqref{eq:survive}. This proves the
lower estimate at one cap. To pass to real caps, fix nearby
$1<c_-<c<c_+$. For neighboring geometric grid points
$L_-\le L\le L_+$,
\[
 N^{\rm ext}_{c_-}(L_-)\le N^{\rm ext}_c(L)\le N_c(L)
       \le N_{c_+}(L_+)
\]
when the mesh is sufficiently fine: the ratio $b(L_-)/b(L_+)$ is
eventually less than $\min(c/c_-,c_+/c)$ by the last estimate of
Section~\ref{sec:sum}. The set $S_0$ is the same at all caps.
This handles the opposite movements of the two constraints
without assuming that either count is monotone in $L$.
The values of $u$ differ by a bounded amount. Sum the exponential
errors as geometric tails in $u$, localizing only once. Take $c_\pm$
arbitrarily close to $c$ and remove the localization error.
Finally, with high probability
$c_- b(L)\le c\,\Delta(L)\le c_+ b(L)$ simultaneously throughout
the window by Theorem~\ref{thm:interior}. At a fixed cap both
counts are nondecreasing in the premium allowance, giving the
assertion for the realized minimum by the same squeeze.
This proves Theorem~\ref{thm:many}.

\subsection{Repairs with different helpers}\label{sec:packing}

The survival test rules out what the count alone would allow:
every pair of exterior sets differing on $o(kL)$ rows.

\begin{corollary}[Avoiding lists and separating repairs]\label{cor:packing}
Fix $c>1$, $0<\theta<1$ and put
\[
 M=kL,\qquad \Lambda_L=k\log(h/L),\qquad \nu=2(\sqrt c-1),\qquad
 0<z<\nu(1-\theta+\theta\log\theta).
\]
For each fixed $\varepsilon>0$, with high probability uniformly
on the same windows the following holds. Given \emph{any} list of
at most $e^{z\Lambda_L}$ sets of at most $M$ rows each, there are at least
$e^{(\nu-\varepsilon)\Lambda_L}$ distinct exterior sets $A$ of qualifying
repairs with
\[
       |A|\ge(1-\varepsilon)M,\qquad
       |A\setminus B|\ge\theta M\quad\text{for every listed }B.
\]
In particular one can choose at least $e^{z\Lambda_L}$ repairs such that
for each pair of exterior sets $A,B$ both $|A\setminus B|$ and
$|B\setminus A|$ are at least $\theta M$. Both assertions hold
at allowance $c\,b(L)$ or $c\,\Delta(L)$.
\end{corollary}

\begin{proof}
At a single cap suppose the list assertion fails. Before marking
choose a witnessing list measurably and pad its sets to
$\lfloor M\rfloor$ rows. Padding can only reduce the number of
sets escaping the list. For $0<\delta<\varepsilon$ consider
only exterior sets with $|A|\ge(1-\delta)M$. Assign each one
not escaping to one obstructing $B$. Then
$|B\setminus A|\le(\theta+\delta)M$.

Write $I(t,a)=a-t+t\log(t/a)$ and take $\theta+\delta<t<1$.
Count dead marks even on exempt rows of a listed set.
On $aM+O(1)$ fixed labels the number dead is binomial of mean
$(\omega a+o(1))\Lambda_L$ since $M/r\sim \Lambda_L$. Its tail at $\omega t \Lambda_L$
in the direction away from the mean is bounded by
$\exp\{[-\omega I(t,a)+o(1)]\Lambda_L\}$ by the exponential moment
at $\log(t/a)$.

If $A$ survives, it escapes the list, or its assigned $B$ has
at most $\omega t\Lambda_L$ dead labels, or $A$ is live and $B\setminus A$
has more than $\omega t\Lambda_L$ dead labels. The last two conditions
in the third case use disjoint labels. Thus if also
$N_c(L)\le e^{(\nu+\xi)\Lambda_L}$, a union bound gives
\begin{align*}
 \Pp(\text{survival}\mid\text{array},F)
 &\le e^{[\nu-\varepsilon-\omega(1-\delta)]\Lambda_L}
       +e^{[z-\omega I(t,1)+o(1)]\Lambda_L}\\
 &\quad+e^{[\nu+\xi-\omega(1-\delta)-\omega I(t,\theta+\delta)+o(1)]\Lambda_L}.
\end{align*}
The three unions are over escaping sets, listed sets and assigned
sets, respectively. There is no union over possible lists.

Choose $t>\theta$ so close to $\theta$ that $\nu I(t,1)>z$.
Since $I(t,\theta)>0$, all three exponents are negative for
$\omega<\nu$ close enough to $\nu$ and then $\delta,\xi>0$
small enough. Hence the displayed probability is below
$\tfrac12 e^{-3\omega k}$ eventually. The upper count estimate and
\eqref{eq:survivesmall} give the same summable errors.

At a lower grid point use a slightly smaller $c$ and $\varepsilon$
and a slightly larger $\theta$, preserving the strict rate margins.
Truncating each listed set to the lower cap loses at most
$k(L_+-L_-)+1$ rows in the escape guarantee when restoring it.
A sufficiently fine fixed mesh absorbs this loss and the change
in required size. The lower point has larger $\Lambda_L$, and the price
comparison and passage to $c\,\Delta(L)$ are as before.

Finally use the sets already chosen as the next list. With the
escape fraction increased slightly and the size tolerance smaller
than this increase, the reverse difference also exceeds $\theta M$
since all sizes are within the tolerance of $M$. Iterate until
$\lceil e^{z\Lambda_L}\rceil$ sets have been chosen.
\end{proof}

\section{Which rows must change?}\label{app:exterior}

Take two repairs that nearly minimize the premium, one under a tight
cap and one under a much looser cap. Almost all the rows changed
by the first are left alone by the second. This holds even if we
choose the second plan after seeing the first.

For any repair $A$ write $S_A$ for its moved set. Use $A$ as a
reference and write $R^{\rm out}_A(B)=|S_B\setminus S_A|$. For
$0<x\le1$ put
\[
 \Delta_{A,x}(L)=\min\{E(B): B\text{ legal},\ R(B)\le kL,\
                                     R^{\rm out}_A(B)\le xkL\}.
\]
These are two simultaneous caps. An exterior cap alone would
permit the ordinary repair itself when used as reference.

Fix $a_0\ge0$, $0<\rho<1$ and deterministic $\epsilon_n\downarrow0$.
Write $u=\log(h/L)$. Allow as references all legal $A$ with
$E(A)\le a_0p^{3/2}$, and also those with
\begin{equation}\label{eq:looser}
 R(A)\le kL_A,\qquad E(A)\le(1+\epsilon_n)\Delta(L_A),
 \qquad 0\le w=\log(h/L_A)\le\rho u
\end{equation}
for \emph{some} $L_A$. Thus $L_A/L\ge(h/L)^{1-\rho}$. We make no
claim for a fixed ratio of the two caps.

\begin{theorem}[Price of reusing rows]\label{thm:exterior}
Fix $0<x\le1$. Uniformly on the interior windows of
Theorem~\ref{thm:interior} and over all the references above,
\begin{equation}\label{eq:outside}
                 \Delta_{A,x}(L)\sim b(L)/x .
\end{equation}
Thus for fixed $\epsilon>0$ and $z<1/(1+\epsilon)$, with high
probability every repair under the total cap with premium at most
$(1+\epsilon)\Delta(L)$ changes more than $zkL$ rows outside
every such $S_A$. In particular a plan attaining
$(1+o_{\Pp}(1))\Delta(L)$ under the cap uses $(1-o_{\Pp}(1))kL$
exterior rows and at most $o_{\Pp}(kL)$ rows of any such reference.

For fixed $c>0$ let $N_{c,x}(L)$ count legal $B$ with $E(B)\le c\,b(L)$
meeting both caps for \emph{at least one} such reference. Then
uniformly on the same windows,
\begin{equation}\label{eq:outcount}
 \frac{\log(1+N_{c,x}(L))}{k\log(h/L)}
            \ \pto\ 2(\sqrt{cx}-1)_+ .
\end{equation}
The rate is unchanged if the caps must hold for \emph{every}
reference, even counting only the largest family whose projections
$S_B\setminus S_A$ are pairwise distinct for every such $A$.
\end{theorem}

Section~\ref{sec:switch} applies the overlap bound to a switch
from the ordinary repair or the automatic fee to a fixed budget.

\head{Typical choices.}
For $c>1$ and $0<\eta<1$, \eqref{eq:outcount} has strictly smaller
rate at $1-\eta$ than at $1$. Thus with high probability all but
an exponentially small fraction of the plans in Appendix~\ref{app:many}
use more than $(1-\eta)kL$ exterior rows for \emph{every} reference.

Only the positive lower rate in \eqref{eq:outcount} needs
Appendix~\ref{app:many}. For the converse we count both permutations
jointly, without conditioning on either winner. There are many
possible references. Two costs offset this freedom: having to cover
all the failures in the shared rows and having to reconnect almost
as many shared pieces as there are failures.

\subsection{Runs of shared edges}
Fix $b_0>3/2$, $b_1>3c/2$. Localize once to $\mathcal A_C$.
At arbitrarily high fixed confidence, for some large fixed $w_*$,
\[
 (1+\epsilon_n)\Delta(L_A)\le b'_0 p w^2/L_A
 \quad (vH\le L_A\le he^{-w_*}),\qquad 3/2<b'_0<b_0 .
\]
Indeed if this failed for arbitrarily large $w_*$ along subsequences,
a diagonal choice $w_*\to\infty$ would contradict
Theorem~\ref{thm:interior}. For $w<w_*$ use monotonicity at $he^{-w_*}$
to bound the reference premium by a fixed multiple of $p^{3/2}$.
By \eqref{eq:band} localize all such references and the original
band to $R(A)\le C_0kh$ with $C_0\ge1$.

Fix $L$ and a reference cap $L_A$ with $w_*\le w\le\rho u$; cover the
localized band by one additional test at $L_A=C_0h$, $w=-\log C_0$.
Use translation width $1/L_A$. All qualifying pairs in the test
have image bounds
\[
 m=|S_A|\le kL_A,\qquad nD'_A\le b_0 k(w+C_*)^2/L_A,\qquad
 nD'_B\le b_1ku^2/L
\]
eventually, by \eqref{eq:imagebill}, taking $C_*$ sufficiently
large with $w+C_*\ge1$. If at least $D_*$ plans pass this test, the
physical image test asks for $D_*$ distinct plans $B$, each
with a witness $A$ satisfying these relaxed bounds and the two
caps. Select $D_*$ such pairs before rooting; references may repeat.
Average \eqref{eq:root} over their \emph{references}, so the
conditional mean is one and we pay the spacing exception once.
On good spacings split this average according to whether the
placement of marks on $A$ is exceptional, using one independent
random order of the marks. A single exceptional reference occurs
at most $D_*$ times, so charge its weight just once. For the
nonexceptional pairs sum over all $(A,B)$ and divide by $D_*$.
Neither sum retains the selection rule.

Fix the positional code of $A$ with $j$ jumps, hence at most $j$
cycles. Flag a mark if on a cycle of size at most
$t=\lfloor\sqrt{L_A L}\rfloor$ or within cyclic distance $t$ in
either direction of an earlier mark. Take $0<\delta<1/4$.
Including coverage, the probability of the exception of at least
$l=\lceil\delta k\rceil$ flags is at most
\[
 \binom kl \frac{((j+2k)t)^l(kL_A)^{k-l}}{(n)_k}
 \ \le\ (kL_A/n)^k\exp\{C_\xi k+\xi j-\delta k(u-w)/2\}
\]
for any fixed $\xi>0$, where $(n)_k=n(n-1)\cdots(n-k+1)$.
Prescribe $l$ flagged draws in the ordered sample. Each has at
most $(j+2k)t$ choices; the rest need only fall in $S_A$. Use
$(1+j/k)^k\le e^{C_\xi k+\xi j}$. This positional bound will
be summed below.

On $S_A\cap S_B$ keep the directed edges common to the two
permutations. The components are whole common cycles and $d$
runs, that is, paths including isolated vertices. All marks must
occur on these components. An unflagged mark is on a cycle longer
than $t$ and unflagged marks are pairwise more than $t$ apart
on each cycle. Thus a run of $l$ vertices contains at most $1+l/t$
of them and a whole common cycle at most $l/t$, even with a single
mark. Off the exception $m>t$ and, since $u-w\to\infty$,
\[
                  d\ge (1-\delta)k-kL/t\ge(1-2\delta)k .
\]
Each run end connects to a run start through zero or more vertices
outside $S_A$. The remaining cycles of $B$ lie entirely outside
$S_A$. For a fixed choice of whole cycles and runs, the new coverage
factor is at most $(kL/n)^k$, since their union contains at most
$kL$ positions. This \emph{replaces} $(m/n)^k$; do not condition
on passing the flag test.

\subsection{Summing connections without conditioning on the reference}
Fix $a>2/3$, set $\theta=\sqrt{ab_1/x}\,u/L$, $\lambda=a/\theta$
and $q=e^{-\theta}$. For $B$ pay
\begin{equation}\label{eq:outtilt}
   \exp(\theta xkL+\lambda b_1ku^2/L)=\exp(2\sqrt{ab_1x}\,ku)
\end{equation}
to give each exterior vertex weight $q$ and each new edge of
$B$ the exponential weight of minus $\lambda$ times its reduced
price. Ignore prices on shared edges in this test. For $A$ take
\[
 \phi=\sqrt{ab_0}\,(w+C_*)/L_A,\qquad \lambda_A=a/\phi .
\]
Pay $\exp(2\sqrt{ab_0}\,k(w+C_*))$ for weight $e^{-\phi}$ per
vertex and tilt $\lambda_A$ on its entire bill, including shared
edges. Both $\phi$ and $\theta$ tend uniformly to zero.

\begin{lemma}[Completion for two repairs]\label{lem:union}
Fix $U$, the labels of both permutations and which of their
moved edges are free. Put $V=S_A\cup S_B$, $m=|S_A|$ and let
$\mathcal E_A$ be the $j$ jump tails of $A$. Charge each shared
edge only to $A$. At a run end omit the eligibility penalties
on \emph{both} outgoing edges, keeping every residual charge.
After extracting the residual factors, the retained mean eligibility
factors and the packet probabilities $K(i,v)$ of the distinct
free arrows, the remaining mass with root weight \eqref{eq:root}
for $A$ is at most
\begin{equation}\label{eq:union}
 \frac1{m\mu}\left(\sum_{i\in\mathcal E_A}y_i\right)
               \left(\sum_{v\in V}y_v\right),\qquad y_v=ns_v .
\end{equation}
\end{lemma}
\begin{proof}
Two different successors at a shared row occur exactly at a run
end. At most one can be free. In particular a free first edge
of a connection requires an $A$ jump there. Even two paid edges
there share a payment, which is why we omit both penalties.
Elsewhere each used row has one outgoing edge in the union.
Thus retained tilts use distinct rows with no prescribed arrow:
they are the $A$ jumps away from run ends (parameter $\lambda_A$)
and the $B$ jumps with exterior tails (parameter $\lambda$).
The residuals are independent across distinct paid cells. Extract
their factors on genuine jumps before dropping the restrictions
that these cells are off the tree.

Normalize each retained payment tilt as in
Section~\ref{sec:count}. Prescribed rows are untilted, giving
exactly the indicated $K$ factors. A prescribed cycle has zero
mass. Otherwise contract the free arrows, with terminal set $\mathcal D_*$
and components $C_b$, $b\in\mathcal D_*$, including unused singletons.
The terminal kernels $\widetilde K$ may have different tilts,
but every row still lies between $w_v/n$ and $s_v$ at $v$,
and the integrated root factor is at most $ns_i$ at $i$.
For $\bar K(i,b)=\sum_{v\in C_b}\widetilde K(i,v)$ the common
mass is therefore still at least $\mu$. The argument of
\eqref{eq:regeneration} gives
$\tau_i\le\mu^{-1}\sum_{v\in C_i}s_v$ for the probability of
completion to $i$. Only $i\in\mathcal D_*\cap\mathcal E_A$ can be the
weighted root. Its component is contained in $V$, though it may
include several climbs of $A$. The remaining mass is at most
\[
 \frac nm\sum_{i\in\mathcal D_*\cap\mathcal E_A}ns_i\,\tau_i
 \le \frac{1}{m\mu}\sum_{i\in\mathcal D_*\cap\mathcal E_A}
                           y_i\sum_{v\in C_i} y_v .
\]
Enlarging each component sum to all of $V$ proves \eqref{eq:union}.
\end{proof}

We may now sum over unrestricted paths, retaining distinctness
at run starts.

\head{Path sums.}
All matrices below are conditional on good spacings. With $a_{iv}$
from Section~\ref{sec:count} put
\[
 \mathsf{J}(i,v)=a_{iv}/n,\qquad \mathsf{P}=K+\mathsf{J}/\lambda,\qquad
 \mathsf{G}_0=\sum_{t\ge0}q^t K^t,\qquad \mathsf{G}=\sum_{t\ge0}q^t \mathsf{P}^t .
\]
Thus $\mathsf{P}$ adds the weights for a free and a paid step. With the
maximum row-sum norm,
\[
 \|q\mathsf{G}_0\mathsf{J}/\lambda\|_\infty
 \le \frac q\lambda
     \left(\frac{b_*}{1-q}+\frac1\mu\right)<1-c_a,
 \qquad b_*=\frac1n\sum_{i,v}\pi_i a_{iv}.
\]
Indeed by \eqref{eq:walk} each row sum of $K^t\mathsf{J}$ differs
from $b_*$ by at most $(1-\mu)^t$, and
$b_*=2/3+O(\eta_0+n^{-1}+\lambda^{-1})$ by \eqref{eq:elig}.
Thus each row sum of $q\mathsf{G}_0\mathsf{J}/\lambda$ is
$2/(3a)+O_a(\eta_0+n^{-1}+\theta)$. This explains the threshold:
for fixed $0<a<2/3$ the minimum row sum would exceed one, forcing
divergence of the comparison series below. We use $a>2/3$,
taking the tolerance small, then $n$ large.
Expanding by successive paid steps gives
$\mathsf{G}=\sum_{j'\ge0}(q\mathsf{G}_0\mathsf{J}/\lambda)^{j'}\mathsf{G}_0$, so
$\|\mathsf{G}\|_\infty=O_a(1/\theta)$.

For a run end $i$ use the first-edge row
\[
 \mathsf{F}_i(v)=\frac1{n\lambda}+\1_{\{i\in\mathcal E_A\}}K(i,v),
 \qquad w'_i=1+\1_{\{i\in\mathcal E_A\}}/\theta .
\]
The total connection weight to a specified start $v$ is bounded by
$(\mathsf{F}_i\mathsf{G})_v$, including a direct edge: the number of steps after
the first equals the number of exterior vertices. Since
$\mathsf{P}(z,v)\le 2s_v$ and $\mathsf{G}=I+q\mathsf{G}\mathsf{P}$, we have
\[
 (\mathsf{G}\mathsf{P})_{zv}\le C s_v/\theta,\qquad (\mathsf{F}_i\mathsf{G})_v\le C w'_i s_v.
\]
To insert the sum of the interior scores in \eqref{eq:union},
split at the scored position. As $\mathsf{P}\mathsf{G}=\mathsf{G}\mathsf{P}$, the weighted sum is at most
\[
 q\sum_z(\mathsf{F}_i\mathsf{G})_z y_z(\mathsf{P}\mathsf{G})_{zv}
   \le C w'_i s_v H_2/\theta,\qquad H_2=n^{-1}\sum_z y_z^2 .
\]

An entirely exterior moved cycle has a jump. Start there, ignore
its eligibility penalty and use the same connection back to its
tail $i$ with first row $1/(n\lambda)$, paying an extra $q$ for $i$.
Summing over $i$ costs at most $C\sum_i s_i=O(1)$ by \eqref{a:good}.
With one score inserted it costs $O(H_2/\theta)$, including the
starting score since $\sum_i y_i s_i=H_2$. For $l$ such cycles
divide by $l!$ for their orders before relaxing distinctness;
choosing a first jump only overcounts. Summing the exponential
series costs $O(1)$, or $O(H_2/\theta)$ with one marked position.

\head{Averaging the scores.}
Fix the $j$ climb lengths $\ell_r$ and wiring of $A$. Put
$B_l=2/3+\eta+(2/3)^{l-1}$ with $\eta>0$ small. We need only
$d\ge1$, by the unflagged-mark bound. Fix $d$ end positions $I$,
$d$ start positions $U_0$ and one bijection $I\to U_0$. We sum
over the $d!$ bijections in the next subsection. The total factor
from connections, exterior cycles, completion and the retained
eligibility factors of $A$, averaged on $\good$, is at most
\begin{equation}\label{eq:connection}
 C^{d+1}j\left(1+\frac{d}{m\theta}\right)n^{-d}
                      \prod_{i\in I}w'_i\prod_{r=1}^j B_{\ell_r}.
\end{equation}
Here $w'_i$ depends only on whether the position is a jump tail.
To see this, let $Y_t$ be the score at position $t$ on the
unrestricted comparison climbs of $A$. In \eqref{eq:union} a score
on $A$ contributes to $\sum_{t=1}^mY_t$. A score outside $A$ lies
in one of $d$ links or on a separate cycle. The insertion bounds
above therefore give at most $C(d+1)H_2/\theta$ in place of
that sum. Each link also contributes $C w'_i/n$ times the score
of its destination. Thus, apart from retained eligibility factors
and $C^{d+1}n^{-d}\prod_{i\in I}w'_i$, we must average the product
\[
 \1_{\{\text{distinct labels on }U_0\}}\prod_{t\in U_0} Y_t,
 \qquad
 \frac{\sum_{t\in\mathcal E_A}Y_t}{m}
    \left(\sum_{t=1}^m Y_t+\frac{d+1}{\theta} H_2\right)
\]
on good spacings. Here $\mathcal E_A$ denotes the corresponding
positions. Expand the second factor into terms. In each, set aside
the climbs containing positions in $U_0$ and the at most two
other scored positions. Drop every remaining eligibility factor
incident to a set-aside climb, at most $2d+4$ more omissions.
Conditional on spacings the remaining factors involve only
independent comparison climbs disjoint from the scores. As in
Lemma~\ref{lem:two}, mix at each end given its start, then
average the distinct destination positions. Each retained factor
costs at most $B_{\ell_r}$ by \eqref{eq:elig} for sufficiently
small spacing tolerance and large $n$. There were also at most
$d$ original omissions at run ends of $A$. Restoring all omissions
costs at most $(3/2)^{3d+4}$ since $B_l\ge2/3$.

Recombine the score terms. Each $Y_t$ has bounded fourth norm by
the draw estimate in Lemma~\ref{lem:completion}, and so does $H_2$
by \eqref{a:moments}. Minkowski followed by H\"older bounds the
second factor in $L^2$ by
$C(j/m)(m+(d+1)/\theta)\le C'j(1+d/(m\theta))$.
For the first factor the distinctness restriction is crucial:
its second moment is at most
\[
 n^{-d}\E\sum_{v_1,\ldots,v_d\ {\rm distinct}}\prod_i y_{v_i}^3
        \le \frac{(n)_d}{n^d}\,16^d .
\]
Indeed, in generation order each specified position has conditional
label mass at most $s_v$ at $v$, even on skipping other positions.
The sum over distinct indices is symmetric and increasing, so use
the sorted domination in Appendix~\ref{app:chart} and then unsort
the independent exponentials. In this \emph{unsorted} sum there are
$(n)_d$ terms of mean $(\E[(1+\mathrm{Exp}(1))^3])^d=16^d$.
Cauchy--Schwarz proves
\eqref{eq:connection}. No moment of growing order of an empirical
average was used.

\subsection{The two costs of overlap}
Each cycle of the wiring of $A$ can be either taken whole or
not. Averaged over the $j!$ wirings, the factor
$2^{\#\text{cycles}}$ is just $j+1$: color the cycles in two
colors and sum $\binom jr r!(j-r)!$ over the size $r$ of the
first color. This averaging matters when $j$ is large. Summed over
$d$ unordered end positions, $\prod_{i\in I}w'_i$ costs at most
$(m+j/\theta)^d/d!$. In a fixed order of these ends choose the
positive lengths of the runs backwards along $A$, with sum at
most $\lfloor kL\rfloor$. There are at most $(kL)^d/d!$ choices.
This determines their starts. There are $d!$ wirings; impossible
choices contribute nothing. Off the flag exception,
$m\theta>t\theta\to\infty$. Thus apart from the climb factors
$\prod B_{\ell_r}$, \eqref{eq:connection} costs at most
\[
 Cj(j+1)\!\!\sum_{d\ge(1-2\delta)k}
 (1+d)\frac{[C kL(kL_A+j/\theta)/n]^d}{d!}
 \le \exp\{O_\xi(k)+\xi j-(1-2\delta)k(u+w)\}
\]
for any fixed $\xi>0$, eventually. Indeed the bracket is
$Ce^{-u-w}(k+j/(L_A\theta))$, with $L_A\theta\to\infty$.
Extract the indicated power of $e^{-u-w}$, then sum the
exponential series.

\head{Reference cost.}
The exceptional test uses only $A$, so the fixed-length estimate
in Lemma~\ref{lem:two} gives the same $\prod B_{\ell_r}$ up to
a constant. In both tests the residual factor per jump of $A$
after summing starting labels is at most $1/\lambda_A$. The
positional factors above are uniform in the lengths. Now extend
the length sums to infinity. As in Section~\ref{sec:count},
\[
 \frac{e^\xi}{\lambda_A}\sum_{l\ge1}e^{-\phi l} B_l
       =\frac{e^\xi}a(2/3+\eta+O(\phi))<1-c_a
\]
for $\xi,\eta$ small given $a$. Thus the remaining series over
$j$ is bounded, including the factor $e^{\xi j}$.

Write $\alpha=\sqrt{ab_0}-1$ for the reference tilt excess.
For the flag exception, translation times coverage costs
$(C'L_A)^k(kL_A/n)^k=(C')^k e^{-2kw}$.
For the other pairs it costs $(C'L_A)^k(kL/n)^k=(C')^k e^{-k(u+w)}$.
Reconnecting the runs costs nearly as much again.

\head{Exponents in the four tests.}
The table gives upper bounds for the log contributions on good
spacings, divided by $k$, up to additive $O(1)$. Add the two
columns. In the first row $A$ denotes the error exponent in
\eqref{eq:uppererr}; in the second we count all plans as in
Appendix~\ref{app:many}, before division by a target count.
\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Test & Translation and coverage & Remaining terms\\
\midrule
Failed construction (\S\ref{sec:build}) & $0$ &
 $-Au/2+k^{-1}\log(1+h/r)$\\
One cap (\ref{app:many}) & $-2u$ & $2\sqrt{ab_1}\,u$\\
Flagged reference & $-2w$ & $2(1+\alpha)w-\delta(u-w)/2$\\
Other pairs & $-(u+w)$ & $2(1+\alpha)w+2\sqrt{ab_1x}\,u$\\
& & $\quad -(1-2\delta)(u+w)-k^{-1}\log D_*$\\
\bottomrule
\end{tabular}
\end{center}
Thus the flag exponent per failure is $2\alpha w-\delta(u-w)/2$;
for the other pairs it is
\[
 [2\sqrt{ab_1x}-2]u+2\alpha w+2\delta(u+w)-k^{-1}\log D_* .
\]
There is also a spacing error $h^2e^{-\Omega(n/h)}$ as in
Section~\ref{sec:selection}, since $L_A\le C_0h$.

For $cx<1$ take $D_*=1$; for the upper rate at any $cx$ take
$D_*=\lceil\exp\{[2(\sqrt{cx}-1)_++\zeta]ku\}\rceil$ with
arbitrary $\zeta>0$. Fix $\rho<\rho'<1$ and allow $w\le\rho'u$.
Choose $\delta$ small for the second exponent, then $a,b_0,b_1$
sufficiently close to $2/3,3/2,3c/2$ from above. In particular
$2\alpha<\delta(1-\rho')/4$. Both errors are $e^{-\Omega(ku)}$.
At $cx=1$ the upper rate does not assert existence. The assumption
$\epsilon_n\to0$ in \eqref{eq:looser} permits $b_0\downarrow3/2$.
With a fixed slack $\epsilon>0$ we would need
$b_0>(1+\epsilon)3/2$; the loss $2\alpha kw$ could then be of
leading order when $w$ is proportional to $u$.

\head{Uniformity.}
Round both $L,L_A$ upwards on fine geometric grids, leaving the
extra band test unchanged. All three row caps relax. It is the
smooth price envelope that we round, not the optimizer or the
staircase $\Delta$. Use a little of the slack in $b_1$ and between
$b'_0$ and $b_0$ as in Section~\ref{sec:sum}. We can take $w_*$
large and include $he^{-w_*}$ as the last regular grid point.
The rounded logarithms still satisfy $w\le\rho'u$. For each $L$
there are $O(1+u)$ tests in $L_A$; sum their counts for the union
over references. The extra logarithm is $o(ku)$, and the errors
sum to $o(1)$ as geometric tails times $O(1+u)$, even at $k=1$.
Remove the common localization error. This proves the upper rate
and, by taking $c\uparrow1/x$, the lower price bound. For the
reverse price bound all repairs at total cap $kxL$ meet both caps,
and $\Delta(xL)\sim b(xL)\sim b(L)/x$ by Theorem~\ref{thm:interior}.

\head{A common family.}
First take $x=1$, $c>1$, and put $M=kL$, $\Lambda_L=ku$ and
$\nu=2(\sqrt c-1)$. Fix $0<z<\nu$. Choose $\theta>0$ so small that
$z<\nu(1-\theta+\theta\log\theta)$, then $0<\eta<\theta$.
By the upper rate just proved, for some $\gamma>0$ the plans
having at most $(1-\eta)M$ exterior rows for \emph{some} reference
number at most $e^{(\nu-\gamma)\Lambda_L}$ with high probability, uniformly.
Discard them. Corollary~\ref{cor:packing} still allows us to choose
$\lceil e^{z\Lambda_L}\rceil$ plans successively. Indeed, list the full
moved sets of those already chosen. At each step the corollary
supplies at least $e^{(\nu-\gamma/2)\Lambda_L}$ distinct choices of exterior
set relative to the ordinary repair, escaping this list. Discarding
cannot eliminate them all. Each new plan differs from each earlier
one in at least $\theta M$ new rows, and at most $\eta M$ of these
are lost on removing \emph{any} $S_A$. The exterior sets are
therefore simultaneously distinct.

For $cx>1$ use this argument at $xL$ with any $1<c'<cx$ in place
of $c$. Eventually $c'b(xL)\le c\,b(L)$ and $\log(h/(xL))\sim u$.
The reference class can only grow on passing from $L$ to $xL$.
All these plans meet both caps at $L$ for every reference there.
Let $c'$ increase to $cx$ and take the rates up to the limit. This proves
Theorem~\ref{thm:exterior}.

\head{Fixed slack in the reference.}
If $\epsilon_n$ in \eqref{eq:looser} is replaced by a fixed
$\epsilon>0$, the same conclusions hold on the narrower range
$0\le w\le\rho_n u$ for deterministic $\rho_n\downarrow0$.
Indeed choose $b_0>b'_0>(1+\epsilon)3/2$ fixed. Now
$2\alpha kw=o(ku)$ uniformly, also after rounding since
$w\le\rho_n u+O(1)$. The flag loss is still of order $ku$,
the reference length sum is unchanged, and passing to $xL$
still enlarges the reference class. No such removal of the loss
is claimed for fixed $\rho>0$.

\section{Computational details}\label{app:computation}

This appendix describes the 32 instances in Section~\ref{sec:finite}
and the bounds computed on each. The calculations use the represented
finite costs and do not enter the probability proofs.

\head{Instances.}
For $n=16{,}384$ and $k=128$ use \texttt{mt19937\_64} with GNU
libstdc++ 13, with seed $73154350991+1000003n+i$ for instance
$i=4200,\ldots,4231$. In each row generate rate-one Poisson arrivals
up to time $45$ in units of $n$ times cost. Mark each arrival with an
independent uniform column, retaining the first arrival per column.
For each row start at zero, draw a waiting time with
\texttt{exponential\_distribution<double>} and add it to the clock.
If the clock has reached 45, end the row. Otherwise draw a column
in $[0,n-1]$ with \texttt{uniform\_int\_distribution<int>} and repeat,
including after a duplicate. Both distributions use the same engine.
Splitting gives the exponential model up to the cutoff. After the
last row, apply \texttt{std::shuffle} to $0,\ldots,n-1$ with that engine and
ban the winning cells of the rows ranked below $k$. There is no
group surcharge (group 0).

\head{Arithmetic and omitted cells.}
Each retained binary64 arrival time was checked to be an exact
integer multiple of $2^{-82}$ and stored in these units. The original
matching uses only stored cells. The solver checks dual feasibility
also on omitted cells using the scaled lower bound $45$, without
assigning them that value. Each omitted cell incurs the change fee
in a priced repair.

Write $D^{\rm I}=2^{82}nD$ and $D_0^{\rm I}=2^{82}nD_0$.
Minimizing $(n+1)D^{\rm I}+R$ breaks ordinary cost ties toward
fewer changes. The integer premium budget is
$\lfloor D_0^{\rm I}/20\rfloor$, so the exact affordability test
is $20D^{\rm I}\le21D_0^{\rm I}$.

\head{Search and certificates.}
The initial trial fees, in units of $n$ times cost per changed row,
are $nD_0/(20R_0)$, $nD_0/(4R_0)$, $nD_0/R_0$ and $6k/n$.
Multiply by $2^{82}$ for the solver's units. The supporting
search gives a lower count by \eqref{eq:cert} and an affordable
endpoint. To improve the feasible count, use whole alternating
cycles between pairs of plans, including the trial plans.
After each cycle keep the cheapest partial choice at each count.
This recombination does not use Proposition~\ref{prop:cyclecert}.

For branching, let $U$ be the best affordable count found so far.
In raw units at fee $f$, a plan with $E\le b=D_0/20$ and $R<U$
has total slack against an optimal dual of at most
\[
                  b+f(U-1)-V(f).
\]
A cell with larger slack cannot participate. If this test cannot
exclude the omitted cells, retain the root lower bound rather than
branch on a restricted graph. Otherwise branch on keeping or
changing an original match and retain lower bounds on unfinished
branches. Allow at most 40 additional solves per instance. Skip
branching if the interval already decides whether a $25\%$ saving
is possible and has width at most half a percentage point.
The reported means use the original runs without substitutions.
For the overlap calculation use the ordinary and final permutations
from each such run, counting failed rows in both moved sets.
The bounds hold for every completion above the cutoff with the
stored costs fixed. Indeed the floor is itself on the integer grid,
so the lower bounds and tie break hold even at the floor. Increasing
omitted costs cannot improve a competitor and changes none of the
displayed plans. This argument does not replace the retained
binary64 costs by ideal real-valued draws.

\head{Reproducibility.}
The accompanying \texttt{reproducibility.zip} contains the 32 records,
the generator and solver, and a separate integer certificate checker.
Run \mbox{\texttt{python3 -B verify.py}} in the extracted directory to
recompute the table from the records. Add \texttt{--full} to regenerate
the instances and check the plans and bounds. See \texttt{README.md}
for software requirements.
\begin{center}
\small Archive SHA-256: \texttt{9b340dd7d4de9c164928d0aa50e5d0dc507e4cda8b2935851b7cef3337077eef}
\end{center}

\end{document}